\documentclass[11pt]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{smaleproblem}{Smale's Problem 10 {\normalfont\cite{Smale}}}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathbb K}
\DeclareMathOperator{\Per}{Per}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\intr}{int}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\supp}{supp}
\newcommand{\cO}{\mathcal O}
\newcommand{\cV}{\mathcal V}
\newcommand{\cK}{\mathcal K}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}
\newcommand{\cM}{\mathcal M}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cF}{\mathcal F}
\newcommand{\cE}{\mathcal E}
\newcommand{\cR}{\mathcal R}
\newcommand{\cT}{\mathcal T}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}

\newcommand{\sL}{\mathsf L}
\newcommand{\sR}{\mathsf R}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fl}{\mathfrak l}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fh}{\mathfrak h}
\newcommand{\fu}{\mathfrak u}
\newcommand{\fv}{\mathfrak v}
\newcommand{\ba}{\mathbf a}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf t}
\newcommand{\eps}{\epsilon}
\newcommand{\Gph}{G_{\rm ph}}

\begin{document}

\title[A counterexample to the $C^2$ closing lemma]{A counterexample to the $C^2$ closing lemma}

\author{Dong Chen}
\address{Department of Mathematical Sciences, Indiana University Indianapolis, 402 N.~Blackford St., LD~270, Indianapolis, IN 46202, USA}
\email{dc45@iu.edu}


\begin{abstract}
We construct a smooth diffeomorphism $f$ of $S^3\times S^{25}$ with a recurrent point $x_*$ and a neighborhood $\cO$ of $x_*$ such that no diffeomorphism which is $C^2$ close to $f$ has a periodic point in $\cO$. Thus the closing lemma fails in the $C^s$ topology for every $s\ge2$. The map $f$ also has an ergodic invariant probability measure $\nu$ with exactly 1 zero Lyapunov exponent such that, for $\nu$-almost every $x$, there are no diffeomorphisms $g_i\to f$ in $C^2$ with periodic points $p_i\to x$. So the $C^2$ analogue of Ma\~n\'e's ergodic closing lemma fails as well. The map has 2 saddles, and the returns to $\cO$ follow the addition of $1$ in base $4$. Finite orbit segments of $f$ spend more than $3/14$ of their time in a compact set, which gives the recurrent point. For a periodic orbit of a nearby map, the carries of the addition would force the number of returns to be divisible by every power of 4. The errors of a perturbed transition are controlled by a limit at the first depth at which a bound fails. The quadratic transition between the saddles is given by 12 quadrics. To detect the linear part of a perturbation of this transition, we separate the contacts of the quadrics on a complex conic, and we compare the coefficients of polynomials of degree at most $3$. The proof does not use a computer.

The author is checking the details of the proof and preparing a more
accessible version.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\noindent\textit{Note to the reader.}
Theorem~\ref{thm:main} and Corollary~\ref{cor:ergodic} have been
formalized in Lean. The author is still verifying the details of the
written proof and is preparing a more accessible exposition.

\subsection{The result}
Let $M$ be a closed manifold and $f\colon M\to M$ a diffeomorphism. A point $x\in M$ is called \emph{recurrent} if $f^{n_i}(x)\to x$ for some sequence $n_i\to+\infty$, and \emph{periodic} if $f^n(x)=x$ for some $n\ge1$. Denote by $\Per(f)$ the set of periodic points of $f$, and by $\Diff^s(M)$ the group of $C^s$ diffeomorphisms of $M$ with the $C^s$ topology. A recurrent point is nonwandering, since for each neighborhood $U$ of $x$ we have $f^{n_i}(U)\cap U\ne\varnothing$ for large $i$.

Interest in the closing problem dates back to a conjecture of Poincar\'e from 1892 on periodic approximation for a class of Hamiltonian systems \cite[Chapter~III, \S36, p.~82]{P1892}. Poincar\'e kept the Hamiltonian fixed. Smale later relaxed this condition, and allowed arbitrarily small $C^s$ perturbations of the dynamics.

\begin{smaleproblem}
Let $s$ be a positive integer or $\infty$, and let $f$ be a $C^s$ diffeomorphism of a compact manifold $M$. If $x$ is a nonwandering point of $f$, does every $C^s$ neighborhood of $f$ in $\Diff^s(M)$ contain a diffeomorphism $g$ such that $g^n(x)=x$ for some integer $n\ge1$?
\end{smaleproblem}

The closing lemma of Pugh \cite{P67,PR} gives an affirmative answer for $s=1$. In this paper we give a negative answer for every $s\ge2$.

\begin{theorem}\label{thm:main}
On $M=S^3\times S^{25}$ there are a $C^\infty$ diffeomorphism $f$, a recurrent point $x_*$ of $f$, an open neighborhood $\cO$ of $x_*$ and a neighborhood $\cV$ of $f$ in $\Diff^2(M)$ such that
\[
 \Per(g)\cap\cO=\varnothing\qquad\text{for every }g\in\cV .
\]
\end{theorem}

Theorem~\ref{thm:main} gives a negative answer to Smale's Problem~10 for every $s\ge2$. Indeed, the recurrent point $x_*$ is nonwandering, and every sufficiently small $C^s$ perturbation of $f$ belongs to $\cV$, since the $C^s$ topology is finer than the $C^2$ topology. The perturbation $g$ may differ from $f$ anywhere on $M$. Even if we allow the point to move, there are no $g_i\to f$ in $C^2$ and $p_i\in\Per(g_i)$ with $p_i\to x_*$.

The map $f$ has 2 hyperbolic fixed points outside $\cO$, and it preserves no smooth volume (Remark~\ref{rem:volume}). We require recurrence in $\cO$ only for $f$. So Theorem~\ref{thm:main} leaves open whether the periodic points are dense in the nonwandering set for $C^s$ generic diffeomorphisms when $s\ge2$.

There is also a closing lemma for invariant measures. The ergodic closing lemma of Ma\~n\'e \cite{Mane} implies that for every invariant probability measure of a $C^1$ diffeomorphism, almost every point can be made periodic by an arbitrarily small $C^1$ perturbation. The following corollary shows that the analogue in the $C^2$ topology is false, even if we allow the point to move.

\begin{corollary}\label{cor:ergodic}
The diffeomorphism $f$ in Theorem~\ref{thm:main} has an ergodic invariant Borel probability measure $\nu$ with $\nu(\cO)\ge3/14$. For $\nu$-almost every $x\in M$ there are no diffeomorphisms $g_i$ and points $p_i\in\Per(g_i)$ such that $g_i\to f$ in $\Diff^2(M)$ and $p_i\to x$. Counted with multiplicity, $\nu$ has 13 negative, 1 zero and 14 positive Lyapunov exponents.
\end{corollary}

At least 1 zero exponent is necessary here. Indeed, Katok proved in \cite[Theorem~4.1]{Katok} that if an invariant probability measure of a $C^\infty$ diffeomorphism has no zero Lyapunov exponent, then its support is contained in the closure of the periodic points. For $\nu$ this is impossible, since the open set $\cO$ has positive measure and contains no periodic point of $f$. In Section~\ref{subsec:exponents} we compute the exponents of $\nu$ directly from the construction, without the theorem of Katok. The proof of Corollary~\ref{cor:ergodic} is completed in Section~\ref{subsec:finalproof}.

\subsection{Related results}
Gan and Shi \cite{GanShi} proved a $C^r$ closing lemma for partially hyperbolic diffeomorphisms whose center has dimension $1$.

Asaoka and Irie \cite{AsaokaIrie} showed that a Hamiltonian diffeomorphism of a closed surface admits arbitrarily small $C^\infty$ Hamiltonian perturbations with a periodic orbit which meets any prescribed nonempty open set. For area preserving diffeomorphisms, Qu and Xia \cite{QuXia} treated the identity component on the torus $T^2$, and Cristofaro-Gardiner, Prasad and Zhang \cite{CGPZ} proved the smooth closing lemma on all closed oriented surfaces. See also Edtmair and Hutchings \cite{EH} for quantitative bounds in certain Hamiltonian isotopy classes.

Irie \cite{Irie} proved a $C^\infty$ closing lemma for Reeb flows on closed manifolds of dimension $3$. For geodesic flows one perturbs the metric. Rifford \cite{Rifford} proved a closing lemma for $C^1$ small changes of Riemannian metrics on closed manifolds. Liu and Ures \cite[Theorem~A]{LiuUres} showed that on a closed connected Riemannian surface an arbitrarily small $C^\infty$ change of the Riemannian metric can make a prescribed unit tangent vector periodic, while its length is preserved.

Several obstructions are also known. Pugh \cite{P} constructed a flow with 2 prolongationally recurrent points such that no small $C^2$ perturbation puts both points in the closure of the periodic points. Guti\'errez \cite[Theorem~A]{G} obtained an obstruction for vector fields on a punctured manifold in the Whitney topology, where the allowed error can decrease towards the puncture. Carroll \cite{Carroll} gave an example on the torus $T^2$ in which small twists along a transversal fail to close an orbit.

In the example of Herman \cite{Herman}, the periodic orbits of all sufficiently nearby smooth Hamiltonians on a symplectic torus miss a fixed nonempty open set. In Theorem~\ref{thm:main} the open set contains a recurrent point of $f$, and we allow arbitrary $C^2$ perturbations in the full space of diffeomorphisms.

\subsection{Visits and the addition of 1 in base 4}
The map $f$ has 2 saddles. We call them $P$ and $Q$, and we use the same letters for the steps of $f$ near them. There are 2 transitions between the saddles: the \emph{switch} $S$ from $P$ to $Q$, and the \emph{mark} $M_0$ from $Q$ back to $P$. Reading words in chronological order, a \emph{visit} has the form
\[
 P^n\,S\,Q^m\,M_0 .
\]
It consists of $n$ steps near $P$, the switch, $m$ steps near $Q$, and the mark. A \emph{marked position} is a point just before a step $M_0$. In Section~\ref{sec:model} we construct $f$ so that every periodic orbit of a nearby map through $\cO$ consists only of such visits with $n,m\ge1$, even when the perturbation couples all coordinates.

The symbolic model for successive visits is the odometer in base 4, see \cite[\S3.1]{DOP}. It adds $1$ to an infinite string of digits in base 4, starting with the least significant digit. If the string starts with $j$ digits $3$ followed by a digit less than $3$, the addition changes that digit and sets the preceding $j$ digits to zero. In the model, the corresponding visit has $n=m=j+1$. We call this number the \emph{depth} of the visit. For instance, starting at zero, the first 16 depths are
\[
 1,1,1,2,\quad1,1,1,2,\quad1,1,1,2,\quad1,1,1,3 .
\]
If we remove the visits of depth $1$ and subtract $1$ from the remaining depths, we get $1,1,1,2$ again. In general, keeping only the additions which carry and deleting the first digit gives the same rule. This is the self-induction of the odometer. We use only the finite rules for the digits, and we do not assume that the return map is conjugate to the odometer. Thus for a cyclic list of visits which follows this rule, the number of visits is divisible by $4^k$ for every $k$. This is impossible for a nonempty finite list. This restriction on the possible periods is the obstruction in Theorem~\ref{thm:main}. The main difficulty is to prove that the visits of a periodic orbit follow this rule at all depths, for one fixed size of the perturbation and for all periods.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.79cm,y=1cm,>=Stealth,font=\small]
\foreach \j in {0,1,2,3}{
  \draw[semithick,rounded corners=2pt] (4*\j-.61,-.25) rectangle (4*\j+.61,.25);
  \node at (4*\j,0) {$I_{\j}$};
  \node[below] at (4*\j,-.30) {\footnotesize link $\j$};
}
\foreach \j/\n in {0/1,1/2,2/3}{
  \draw[->,semithick] (4*\j+.65,0)-- node[above] {$P^k S Q^k$}
    node[below] {\footnotesize $\j\to\n$} (4*\n-.65,0);
}
\draw[->,semithick] (-2,0)--(-.65,0);
\draw[->,semithick] (12.65,0)--(14,0);
\node[above] at (-1.6,.06) {\footnotesize high exit};
\node[above] at (13.95,.06) {\footnotesize high entrance};
\draw (-.61,-.88)--(-.61,-1)--(12.61,-1)--(12.61,-.88);
\node[below] at (6,-1) {one link of level $k+1$, of type $e$};
\end{tikzpicture}
\caption{A round. Between 2 successive carries at level $k$, the first digit runs from $0$ to $3$. The second digit $e$ is the same in the 4 links and in the 3 passages between them.}
\label{fig:round}
\end{figure}

\subsection{Outline of the proof}
We first describe the coordinates of a visit (Figure~\ref{fig:visit}). The model has $28$ coordinates, and 3 of them serve as clocks (Figure~\ref{fig:clocks}). The \emph{scalar clock} $h\in\R$ is multiplied by $-b$ at each step near $P$, where $0<b<1$ is small, and the mark brings it back to $1$, up to a small error. So $h=(-b)^n$ at the switch. The \emph{plane clock} $z\in\R^2$ is rotated by a fixed angle and divided by $b$ at each step near $Q$, and at the mark it has to arrive at a fixed unit vector $e_*$. So $|z|=b^m$ at the switch. Thus the 2 clocks record the lengths $n$ and $m$ of the visit.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.93cm,y=0.93cm,>=Stealth,font=\small]
\foreach \cx/\name in {0/P,6.4/Q}{
  \begin{scope}[shift={(\cx,0)}]
    \clip (-2,-2) rectangle (2,2);
    \foreach \c in {0.1,0.45,1.05,1.95}{
      \draw[black!38,very thin,domain=\c/2:2,samples=30] plot (\x,{\c/\x});
      \draw[black!38,very thin,domain=\c/2:2,samples=30] plot (\x,{-\c/\x});
      \draw[black!38,very thin,domain=\c/2:2,samples=30] plot (-\x,{\c/\x});
      \draw[black!38,very thin,domain=\c/2:2,samples=30] plot (-\x,{-\c/\x});
    }
  \end{scope}
  \draw[semithick] (\cx-2,-2) rectangle (\cx+2,2);
  \draw[thin] (\cx-2,0)--(\cx+2,0) (\cx,-2)--(\cx,2);
  \fill (\cx,0) circle (2.4pt);
  \node[draw,fill=white,inner sep=2.5pt,anchor=north west] at (\cx-1.88,1.88) {$\name$};
}
\foreach \s in {-1,1}{
  \draw[-{Stealth[length=4.5pt]},thin] (0,1.55*\s)--(0,1.05*\s);
  \draw[-{Stealth[length=4.5pt]},thin] (1.05*\s,0)--(1.55*\s,0);
  \draw[-{Stealth[length=4.5pt]},thin] (6.4+1.55*\s,0)--(6.4+1.05*\s,0);
}
\draw[-{Stealth[length=4.5pt]},thin] (6.4,1.05)--(6.4,1.55);
\draw[-{Stealth[length=4.5pt]},thin] (6.4,-0.72)--(6.4,-1.2);   
\coordinate (p0) at (0.150,-1.850);
\coordinate (p1) at (0.353,-0.787);
\coordinate (p2) at (0.828,-0.335);
\coordinate (p3) at (1.947,-0.143);
\coordinate (q0) at (4.453,-0.143);
\coordinate (q1) at (5.572,-0.335);
\coordinate (q2) at (6.047,-0.787);
\coordinate (q3) at (6.250,-1.850);
\foreach \a/\b in {p0/p1,p1/p2,p2/p3,q0/q1,q1/q2,q2/q3}
  \draw[-{Stealth[length=4pt]},shorten >=2pt,shorten <=2pt] (\a) to[bend right=28] (\b);
\draw[->,very thick,shorten >=2.5pt,shorten <=2.5pt] (p3) to[out=58,in=122] node[above] {switch $S$} (q0);
\draw[->,very thick,shorten >=2.5pt,shorten <=2.5pt] (q3) to[out=-152,in=-28] node[below] {mark $M_0$} (p0);
\foreach \p in {p0,p1,p2,p3,q0,q1,q2,q3} \draw[fill=white] (\p) circle (2.2pt);
\draw[densely dashed,semithick] (q3) circle (0.5);
\fill (q3) circle (2.7pt);
\node[fill=white,inner sep=1.2pt,anchor=west] at (6.88,-1.52) {$x_*$};
\node[fill=white,inner sep=1.2pt,anchor=west] at (6.80,-2.42) {$\cO$};
\node[above] at (0,2.05) {$n$ steps};
\node[above] at (6.4,2.05) {$m$ steps};
\node[fill=white,inner sep=1.2pt,anchor=west] at (0.14,1.66) {\footnotesize $h,\,l$};
\node[fill=white,inner sep=1.2pt,anchor=west] at (-1.92,0.27) {\footnotesize $z,\,t,\,W$};
\node[fill=white,inner sep=1.2pt,anchor=west] at (6.54,1.66) {\footnotesize $z,\,W$};
\node[fill=white,inner sep=1.2pt,anchor=east] at (8.32,0.27) {\footnotesize $h,\,v,\,l$};
\node at (3.2,-4.0) {$P\colon\ (h,z,t,W,l)\longmapsto\bigl(-bh,\ A_0z/\sigma,\ -at,\ W/\lambda,\ \lambda J_0l\bigr)$};
\node at (3.2,-4.7) {$Q\colon\ (h,z,v,W,l)\longmapsto\bigl(\sigma h,\ R_\theta z/b,\ -v/a,\ W/\lambda,\ \lambda J_0l\bigr)$};
\end{tikzpicture}
\caption{A visit $P^n\,S\,Q^m\,M_0$. It consists of $n$ steps near the saddle $P$, the switch $S$, $m$ steps near the saddle $Q$, and the mark $M_0$. The black point is the recurrent point $x_*$ of Theorem~\ref{thm:main}, which is a marked position, and the dashed circle is its neighborhood $\cO$. In each chart we mark the coordinates which the step contracts, on the axis with the arrows toward the saddle, and the coordinates which it expands, on the other axis. The formulas for $P$ and $Q$ are those of \eqref{eq:PQ}, where $0<\lambda<\sigma$ are small numbers. In the model the steps $P$ and $Q$ are linear and the mark $M_0$ is affine. The switch $S$ is the only nonlinear map.}
\label{fig:visit}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\begin{scope}[x=0.9cm,y=1.45cm]
  \draw[semithick] (-0.9,-1.8) rectangle (5.2,1.8);
  \node[draw,fill=white,inner sep=2.5pt,anchor=north west] at (-0.78,1.72) {$h$ near $P$};
  \draw[->,thin] (-0.6,0)--(4.95,0);
  \draw[densely dashed,thin] (0,1)--(4.2,1);
  \foreach \x/\v in {0/1,1/-0.6,2/0.36,3/-0.216}{
    \draw[line width=1.5pt] (\x,0)--(\x,\v);
  }
  \draw[line width=1.5pt] (4.2,0)--(4.2,1);
  \draw[->,thin,shorten >=3pt,shorten <=3pt] (0,1) to[bend left=14] (1,-0.6);
  \draw[->,thin,shorten >=3pt,shorten <=3pt] (1,-0.6) to[bend left=14] (2,0.36);
  \draw[->,thin,shorten >=5.5pt,shorten <=3pt] (2,0.36) to[bend left=14] (3,-0.216);
  \foreach \x/\v in {0/1,1/-0.6,2/0.36,3/-0.216} \fill (\x,\v) circle (2.2pt);
  \draw[fill=white] (4.2,1) circle (2.4pt);
  \draw (3,-0.216) circle (5pt);
  \node[right] at (0.62,0.62) {$\times(-b)$};
  \node[below] at (1,-0.66) {$-b$};
  \node[above] at (4.2,1.04) {$1$};
  \draw[|-|,thin] (0,-1.18)--(3,-1.18);
  \node[below] at (1.5,-1.22) {$n$ steps};
  \node[below] at (4.2,-1.22) {mark};
\end{scope}
\begin{scope}[shift={(7.85cm,0cm)},x=1.9cm,y=1.9cm]
  \draw[semithick] (-1.42,-1.374) rectangle (1.58,1.374);
  \node[draw,fill=white,inner sep=2.5pt,anchor=north west] at (-1.36,1.312) {$z$ near $Q$};
  \draw[thin] (-1.22,0)--(1.22,0) (0,-1.1)--(0,1.1);
  \draw[densely dashed,thin] (0,0) circle (1);
  \foreach \j in {0,1,2}
    \draw[-{Stealth[length=4pt]},shorten >=2.5pt,domain=\j:\j+1,samples=24,variable=\s]
      plot ({0.216*exp(0.5108256*\s)*cos(-380.61+126.87*\s)},{0.216*exp(0.5108256*\s)*sin(-380.61+126.87*\s)});
  \draw[line width=1.2pt] (0,0)--(0.2022,-0.0760);
  \fill (0.2022,-0.0760) circle (2.2pt);
  \fill (-0.1008,0.3456) circle (2.2pt);
  \fill (-0.3600,-0.4800) circle (2.2pt);
  \draw[fill=white] (1,0) circle (2.4pt);
  \draw (0.2022,-0.0760) circle (5pt);
  \node[above right] at (1.01,0.02) {$e_*$};
  \node at (0.78,-1.19) {\footnotesize unit circle};
  \node[align=left,anchor=west] at (0.13,0.46) {\footnotesize rotate,\\[-2pt]\footnotesize stretch};
\end{scope}
\end{tikzpicture}
\caption{The 2 clocks, drawn with $b=0.6$ and $n=m=3$. The scalar clock $h$ is multiplied by $-b$ at each step near $P$, and the mark brings it back to $1$. The plane clock $z$ is rotated and divided by $b$ at each step near $Q$, until it reaches the unit vector $e_*$ at the mark. The 2 circled values are the values at the switch, where $h=(-b)^n$ and $|z|=b^m$.}
\label{fig:clocks}
\end{figure}

The digits are carried by one more coordinate, which we call the \emph{weak scalar} (Figure~\ref{fig:weak}). We denote it by $t$ near $P$ and by $v$ near $Q$. Each step near $P$ multiplies $t$ by $-a$, and each step near $Q$ divides $v$ by $-a$, where $a$ is large. The mark sends $v$ to
\[
 t=r(1-\xi)-(1+\zeta)v,\qquad r:=\frac ba ,
\]
where $\xi,\zeta$ are 2 small parameters. The number $r$ is very small.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.9cm,y=0.82cm,>=Stealth,font=\small]
\draw[semithick] (-1.0,-1.0) rectangle (11.2,5.2);
\draw[->,thin] (0,0)--(10.9,0);
\draw[->,thin] (0,0)--(0,4.75);
\node[rotate=90,anchor=south] at (-0.12,2.35) {size (logarithmic scale)};
\draw[densely dashed,thin] (4.75,0)--(4.75,4.45);
\node[above] at (4.75,4.42) {switch};
\foreach \x/\v in {0.7/1,1.75/2,2.8/3,3.85/4,5.65/4,6.7/3,7.75/2,8.8/1,10.2/1}
  \draw[line width=1.5pt] (\x,0)--(\x,\v);
\foreach \a/\b/\c/\d in {0.7/1/1.75/2,1.75/2/2.8/3,2.8/3/3.85/4,5.65/4/6.7/3,6.7/3/7.75/2,7.75/2/8.8/1}
  \draw[->,thin,shorten >=3pt,shorten <=3pt] (\a,\b) to[bend left=24] (\c,\d);
\draw[->,very thick,shorten >=3.5pt,shorten <=3.5pt] (8.8,1) to[bend left=50] node[above=1pt] {mark} (10.2,1);
\foreach \x/\v in {0.7/1,1.75/2,2.8/3,3.85/4,5.65/4,6.7/3,7.75/2,8.8/1,10.2/1} \fill (\x,\v) circle (2.2pt);
\node[above] at (3.85,4.08) {$t$};
\node[above] at (5.65,4.08) {$v$};
\node[right] at (10.22,1.25) {$t$};
\node at (1.55,2.75) {$\times\,a$};
\node at (7.75,3.1) {$\times\,1/a$};
\node[below] at (2.27,-0.12) {near $P$};
\node[below] at (7.22,-0.12) {near $Q$};
\end{tikzpicture}
\caption{The weak scalar during a visit. Its absolute value is multiplied by $a$ at each step near $P$ and divided by $a$ at each step near $Q$. The mark turns the last $v$ into the next $t=r(1-\xi)-(1+\zeta)v$, where $\xi,\zeta$ are small and $r=b/a$ is very small.}
\label{fig:weak}
\end{figure}

The remaining $24$ coordinates are $W\in\R^{12}$ and $l\in\R^{12}$. Each step expands $W$ and contracts $l$, at much stronger rates (Figure~\ref{fig:strong}). After a long stay near $P$ the contracted coordinates $l$ are almost $0$. Before a long stay near $Q$ the expanded coordinates $W$ have to be almost $0$, since the orbit stays in a bounded set. The switch replaces $W$ by
\[
 G(h,z,t,W)-l ,
\]
where $G$ is a system of 12 quadratic forms. Hence, up to a small error, the values of $h$, $z$, $t$ and $W$ at the switch satisfy
\[
 G(h,z,t,W)=0 .
\]
So these values are determined by 12 quadratic equations. In Proposition~\ref{prop:quadrics} we choose $G$ so that, for $h=1$ and $|z|=1$, the solutions $(t,W)$ form 12 closed curves. In Sections~\ref{sec:digits} and~\ref{sec:model} the scalar clock is denoted by $y$, and this system is denoted by $\Gph$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.93cm,y=1cm,>=Stealth,font=\small]
\draw[semithick] (-5.45,-2.3) rectangle (5.45,2.35);
\draw[->,thin] (-5.15,0)--(5.25,0);
\foreach \i in {1,...,6}{
  \draw[domain=-4.95:-0.33,samples=36,variable=\x] plot (\x,{0.26*\i*exp(-0.95*(\x+4.95))});
  \draw[domain=-4.95:-0.33,samples=36,variable=\x] plot (\x,{-0.26*\i*exp(-0.95*(\x+4.95))});
  \draw[domain=0.33:4.95,samples=36,variable=\x] plot (\x,{0.26*\i*exp(-0.95*(4.95-\x))});
  \draw[domain=0.33:4.95,samples=36,variable=\x] plot (\x,{-0.26*\i*exp(-0.95*(4.95-\x))});
}
\draw[densely dashed,thin] (0,-1.5)--(0,1.0);
\draw[semithick,rounded corners=3pt] (-0.33,-0.5) rectangle (0.33,0.5);
\node[above] at (0,1.0) {almost $0$};
\node[below] at (0,-1.5) {switch};
\node at (-3.0,1.95) {stay near $P$};
\node at (3.0,1.95) {stay near $Q$};
\node at (-3.25,-1.9) {$l$: 12 contracted};
\node at (3.25,-1.9) {$W$: 12 expanded};
\end{tikzpicture}
\caption{The strong coordinates. Each step near $P$ or $Q$ maps $W$ to $W/\lambda$ and $l$ to $\lambda J_0l$, where $0<\lambda<1$, and $J_0$ only changes the sign of the first component of $l$. Hence after a long stay near $P$ the 12 contracted coordinates $l$ are almost $0$, and before a long stay near $Q$ the 12 expanded coordinates $W$ have to be almost $0$. At the switch these 2 facts give the 12 quadratic equations $G(h,z,t,W)=0$.}
\label{fig:strong}
\end{figure}

A \emph{link} records the part of an orbit between 2 retained visits. A link of level $1$ is a single mark. A link of level $k+1$ consists of 4 links of level $k$, joined by 3 passages $P^kSQ^k$ (Figure~\ref{fig:round}). To join links we prescribe the contracting coordinates at one end and the expanding coordinates at the other end, and we keep both ends free. Thus each step composes a fixed number of maps, whatever the length of the orbit segment is. Sections~\ref{sec:passages} and~\ref{sec:links} give the estimates for this boundary value problem.

The proof of Theorem~\ref{thm:main} has 2 parts, which use the same local equations in opposite directions.

\emph{Recurrence.} For the map $f$ itself we choose the 2 parameters of the mark so that links exist at all levels (Section~\ref{sec:recurrence}). We find them as a zero of one continuous map from a rectangle to the plane, which is given by a convergent series. Unfolding one link gives an orbit segment of $f$ with $4^n$ marked positions in
\[
 N_n=\frac{14\cdot4^n-2}3
\]
iterates, and all these marked positions lie in one compact set $\cK$. So the segment spends more than $3/14$ of its time in $\cK$. By Lemma~\ref{lem:segments}, a limit of the averages along these segments is an invariant measure which gives $\cK$ mass at least $3/14$, and the Poincar\'e recurrence theorem gives a recurrent point $x_*\in\cK$. This is the averaging argument of Krylov and Bogolyubov with varying initial points, as in \cite[Theorem~6.9]{Walters}. For the recurrence theorem see \cite[\S8, pp.~69--72]{P1890} for the original argument and \cite[Chapter~1]{Walters} for the form in measure theory. We do not construct the orbit of $x_*$ explicitly.

The measure $\nu$ of Corollary~\ref{cor:ergodic} is an ergodic component of this invariant measure. To compute its Lyapunov exponents, we vary only the scalar input of a link and keep the 2 free ends fixed. Then the tangent vectors at the marks of the link can neither grow at the rate of the expanded coordinates nor decay at the rate of the contracted coordinates. Their lengths change at most like a power of the time, since at all levels the scalar output of a link has a derivative close to $1$. This gives the zero exponent (Sections~\ref{subsec:tangent} and~\ref{subsec:exponents}).

\emph{Exclusion of periodic orbits.} Let $g$ be $C^2$ close to $f$ and suppose that $g$ has a periodic orbit through a small neighborhood $\cO$ of $\cK$. Its list of visits is unknown. At level $k$ we have to show that a visit with $\min(n,m)=k$ has $n=m=k$ and advances a digit $d$ to $d+1$ for $d=0,1,2$, and that a visit with both lengths larger than $k$ carries from $3$ to $0$. Then the list of visits with $n,m\ge k+1$ is 4 times shorter than the list of visits with $n,m\ge k$. In particular all 4 values of the next digit occur in the periodic orbit. This gives 4 observations of the same perturbed switch, one for each type of a round (Figure~\ref{fig:round}), and we use them to control the errors which could destroy the rule at the next level (Sections~\ref{sec:switch} and~\ref{sec:exclusion}).

\subsection{The role of the second derivative}
Recall that the scalar clock records $n$ by the factor $(-b)^n$, and that the plane clock, read backwards from the mark, records $m$ by its norm $b^m$. The plane clock also records a direction. The system $G$ at the switch consists of 12 homogeneous quadrics in the 3 clock coordinates and 13 further coordinates (Proposition~\ref{prop:quadrics}). At every real zero of $G$ the 2 clock norms are comparable. Since successive powers of $b$ are far apart, this separates equal lengths from unequal ones. The 12 contracted coordinates make the switch invertible, which gives the dimension $3+13+12=28$.

For a map $g$ near $f$ we use coordinates at each saddle in which the invariant manifolds of $g$ are linear subspaces. Denote by $\widetilde G$ the left side of the equation of the switch in these coordinates, with the strongly contracted and the strongly expanded components set to zero. For $f$ we have $\widetilde G=G$. After a common change of origin $X_*$ in the last 13 variables, we write
\[
 \widetilde G(X_*+X)=\mu_*+J_*X+G(X)+R(X),\qquad R(0)=0,\quad DR(0)=0 .
\]
Since $D^2G$ is constant, on fixed coordinate boxes we have $\|D^2R\|\le\eps$, where $\eps$ is small if $g$ is $C^2$ close to $f$. Let $\beta$ be the modulus of the scalar clock of $g$ and put $h_k:=(-\beta)^k$. At $X=h_kA$, division by $h_k^2$ gives
\[
 G(A)+h_k^{-2}\mu_*+h_k^{-1}J_*A+h_k^{-2}R(h_kA).
\]
Integrating the bound on $D^2R$ once for $DR$ and twice for $R$, we see that the last term has $C^2$ norm at most $C\eps$ on each bounded set of $A$, uniformly in $k$.

First derivatives alone do not give this estimate. Indeed, let $\varphi$ be a nonzero smooth function supported in a compact set away from zero, and put $R_h(X):=h^2\varphi(X/h)$. Then $\|R_h\|_{C^1}=O(|h|)$, but $h^{-2}R_h(hA)=\varphi(A)$. So an error which is small in $C^1$ can change the whole rescaled equation at a deep level.

Even with 2 derivatives the constant term $h_k^{-2}\mu_*$ and the linear term $h_k^{-1}J_*$ can grow without bound. Their coefficients $\mu_*$, $J_*$ are the same at all levels. At each level the 4 rounds of Figure~\ref{fig:round}, one for each digit $e$, give 4 displacements. We show that the old links contribute an affine function of the digit, and that a contact of order 4 of the unperturbed switch contributes a nonnegative multiple of one more fixed vector. One linear combination of the 4 displacements removes these 3 terms and reads the error of the switch. Another linear combination gives a sign. In Section~\ref{sec:firstfailure} we pass to a limit at the first level at which the bounds on the errors fail. Moving backwards from this level, the constant term, the linear term and the relative difference of the 2 clocks decay at different rates, while the direction of the plane clock runs through a dense subset of the circle. This separates the errors and shows that all of them vanish in the limit, a contradiction.

The properties of the quadrics which are used here are proved in Sections~\ref{sec:real} and~\ref{sec:detection}, independently of the dynamics. The main point is that the 4 observations detect every linear error $J_*$ of the switch except a translation, which can be removed by the choice of the origin $X_*$. To prove this, we let the direction of the plane clock take complex values. Then the response of each of the 12 contacts to the error is a rational function on a complex conic. For a generic choice of the coefficients of $G$, the poles of 2 different contacts are never at the same point, so they cannot cancel each other in the weighted sum which we observe (Figure~\ref{fig:conic}). Hence there are no poles. This gives one translation at each contact, and then we show that these 12 translations agree.

\subsection{Organization of the paper and conventions}
Section~\ref{sec:digits} fixes the digits and states the properties of the 12 quadrics. Section~\ref{sec:model} constructs the map and proves that periodic orbits through the marked region consist of visits. Sections~\ref{sec:passages} and~\ref{sec:links} contain the estimates for passages and links. Section~\ref{sec:recurrence} gives the recurrent point and the Lyapunov exponents of the measures which we get from the orbit segments. Sections~\ref{sec:switch} and~\ref{sec:exclusion} exclude periodic orbits. Section~\ref{sec:real} constructs the quadrics and determines their real zeros. In Section~\ref{sec:detection} we prove that they detect the errors of a perturbed switch, we collect the order of the choices, and we prove Theorem~\ref{thm:main} and Corollary~\ref{cor:ergodic}. No step of the proof uses a computer.

Constants called $C$ and $c$ are positive and may change from line to line. They never depend on the lengths $n,m$ of the passages, on the level $k$, on the period of an orbit, or on the perturbation $g$ in the neighborhood under consideration. From Section~\ref{sec:links} on they also do not depend on the small parameter $r$, unless we say so. We write $O_{C^j}(\cdot)$ for a function whose derivatives of order at most $j$ satisfy the stated bound. On $\R^2$ we use the Euclidean norm $|\cdot|$, and on products of coordinate blocks the maximum of the norms of the blocks. We write $R_\phi$ for the rotation of the plane by the angle $\phi$, and $e_*=(1,0)$.

\section{The 4 digits and the 12 quadrics}\label{sec:digits}

In this section we fix the 4 digits, and we state the properties of the quadratic system which is used at the switch (Proposition~\ref{prop:quadrics}). Its proof is given in Sections~\ref{sec:real} and~\ref{sec:detection}. Then we introduce the coordinates and the clocks which are used at the 2 saddles.

\subsection{The digits}
We distinguish a digit $e\in\{0,1,2,3\}$ from the point $c_e$ which represents it on the real line. We choose 3 real numbers $C_0,C_1,C_2$ close to $-13/32,-9/32,3/32$ and a real number $\lambda_0$ close to $101/102$, and we put
\begin{equation}\label{eq:digits}
\begin{gathered}
 C_3:=-(C_0+C_1+C_2),\qquad\mathsf w:=C_3-C_0,\qquad c_e:=\frac{C_e-C_0}{\mathsf w},\\
 \ell=(\ell_0,\ell_1,\ell_2,\ell_3):=(1,\ell_*,\ell_*,1),\qquad\ell_*:=\frac1{\lambda_0} .
\end{gathered}
\end{equation}
So $c_0=0$ and $c_3=1$, and $c=(c_0,c_1,c_2,c_3)$ is close to $(0,1/8,1/2,1)$. Let $m_0$ be the mean of the numbers $c_e$. Since $\sum_eC_e=0$, we have
\begin{equation}\label{eq:mean}
 C_e=\mathsf w\,(c_e-m_0),\qquad 0\le e\le3 .
\end{equation}
The numbers $\ell_e$ are called \emph{lengths}. They determine the widths of 4 small intervals around the points $c_e$. Put
\[
 \psi_e:=1+C_e^2,\qquad \varkappa_e:=\frac1{C_e\psi_e^2},\qquad N_0:=\spn\{\one,c,\varkappa\}\subset\R^4 ,
\]
where $\one=(1,1,1,1)$. If the 4 parameters are equal to $-13/32,-9/32,3/32,101/102$, then $C_3=19/32$, $\mathsf w=1$, $c=(0,1/8,1/2,1)$, $\ell_*=102/101$, and $\varkappa$ is close to $(-1.81,-3.05,10.48,0.92)$. So we can take the parameters so close to these values that
\begin{equation}\label{eq:digitbounds}
 c_{e+1}-c_e>\frac1{10}\quad(0\le e\le2),\qquad1<\ell_*\le1+\frac1{80},\qquad\varkappa_1<\varkappa_0<0<\varkappa_3<\varkappa_2 .
\end{equation}

Moreover, we choose the 4 parameters algebraically independent over $\Q$. This is possible, since the algebraic closure of a field which is generated by finitely many numbers is countable. So in every interval there is a number outside the algebraic closure of the field generated by the parameters which are already chosen. We use this kind of choice several times. It allows us to satisfy strict inequalities, and at the same time to avoid the zeros of every rational function of the parameters which has rational coefficients and is not identically zero.

In Sections~\ref{sec:model}--\ref{sec:exclusion} we use only $c_0=0$, $c_3=1$, $\ell_0=\ell_3=1$, the inequalities \eqref{eq:digitbounds} and the following lemma. At the next scale the 4 observed displacements will be close to a vector of weighted differences of digits. The lemma shows that the only such vector in $N_0$ is zero.

\begin{lemma}[Digit differences]\label{lem:digits}
The subspace $N_0$ has codimension $1$ in $\R^4$ and contains no coordinate vector. It is the kernel of a row $\alpha=(\alpha_0,\alpha_1,\alpha_2,\alpha_3)$ with 4 nonzero entries. Moreover, let $D_e=c_{i_e}-c_{j_e}$ with $i_e,j_e\in\{0,1,2,3\}$ chosen independently for each $e$. If $(\ell_eD_e)_{e=0}^3\in N_0$, then $D=0$.
\end{lemma}

\begin{proof}
Let $v$ be a coordinate vector, or a vector $(\ell_eD_e)_{e=0}^3$ where $i_e\ne j_e$ for at least one $e$. We show that
\begin{equation}\label{eq:digitdet}
 \det(\one,c,v,\varkappa)\ne0 .
\end{equation}
This proves the lemma. Indeed, then $\one,c,\varkappa$ are linearly independent, so $N_0$ has codimension $1$ and $N_0=\ker\alpha$ for some row $\alpha\ne0$. Moreover $v\notin N_0$. For the coordinate vectors this means that all entries of $\alpha$ are nonzero, and for the vectors $(\ell_eD_e)_e$ it is the last statement.

There are only finitely many such vectors $v$, and for each of them the determinant in \eqref{eq:digitdet} is a rational function of $C_0,C_1,C_2,\lambda_0$ with rational coefficients. Since these parameters are algebraically independent, it suffices to show that this function is not identically zero. By \eqref{eq:mean} we may use the variables $c_1,c_2,\mathsf w,\lambda_0$ in place of $C_0,C_1,C_2,\lambda_0$. Then $c$ and $v$ do not depend on $\mathsf w$. We firstly choose $c_1,c_2,\lambda_0$, and then $\mathsf w$.

\emph{The vector $v$ is not affine in $c$.} We claim that $\one,c,v$ are linearly independent, if $0,c_1,c_2,1$ are different and $\lambda_0$ is different from one number, which depends on $c_1,c_2$ and $v$. If $v$ is a coordinate vector, this is clear, since an affine function which vanishes at 3 different points is zero. Now let $v=(D_0,\ell_*D_1,\ell_*D_2,D_3)$, and suppose that $v=s\one+s'c$ for some numbers $s,s'$. Since $c_0=0$ and $c_3=1$, we have $s=D_0$ and $s+s'=D_3$. Hence
\[
 \ell_*D_1=D_0+(D_3-D_0)c_1,\qquad\ell_*D_2=D_0+(D_3-D_0)c_2 .
\]
If $D_1\ne0$ or $D_2\ne0$, one of these equations determines $\ell_*=1/\lambda_0$, so we only have to avoid one value of $\lambda_0$. If $D_1=D_2=0$, then the affine function $s+s'c$ vanishes at the 2 points $c_1,c_2$, so it is zero, and $D=0$. This is impossible, since the $c_e$ are different and $i_e\ne j_e$ for some $e$. This proves the claim.

\emph{The choice of $\mathsf w$.} Fix such $c_1,c_2,\lambda_0$, where moreover the 4 numbers $q_e:=c_e-m_0$ are nonzero and have different absolute values. This is true near the values $(0,1/8,1/2,1)$. By \eqref{eq:mean},
\[
 \mathsf w\,\varkappa_e=\frac1{q_e(1+\mathsf w^2q_e^2)^2} .
\]
These are 4 rational functions of $\mathsf w^2$ with double poles at the 4 different points $-1/q_e^2$, so they are linearly independent. Hence the vectors $\varkappa$, for varying $\mathsf w$, span $\R^4$, and for some $\mathsf w$ the vector $\varkappa$ is not in the subspace spanned by $\one,c,v$. For this choice the determinant in \eqref{eq:digitdet} is not zero.
\end{proof}

\subsection{The quadratic system}
The system below has 3 tasks. It compares the lengths of the 2 passages of a visit, it specifies the increment of a digit, and it detects perturbations of the switch. For a map $G$ of the variables $(h,z,U)$ we write $G_h,G_z,G_U$ for its partial derivatives.

\begin{proposition}[The 12 quadrics]\label{prop:quadrics}
For every $\Delta>0$ there are 12 homogeneous quadratic forms $G=(G_1,\dots,G_{12})$ with real coefficients in the variables
\[
 \cA=(h,z,U)\in\R\times\R^2\times\R^{13},
\]
and 4 linear forms $X_0,Y_0,X_1,Y_1$ in $(h,U)$, with the following properties.
\begin{enumerate}
\item[(1)] At every real zero of $G$ we have $|U|\le C|h|$ and $\bigl||z|^2-h^2\bigr|\le h^2/10$.
\item[(2)] For $h=1$ and each fixed $z$ with $|z|=1$, the zeros of $G$ in $U$ form 12 disjoint regular closed curves, indexed by $d\in\{0,1,2\}$ and $e\in\{0,1,2,3\}$, and $G_U$ has rank 12 on them. We call them \emph{ovals}. On the oval with indices $d,e$ we have
\[
 X_0=c_d,\qquad Y_0=c_{d+1},\qquad X_1=\ell_dE,\qquad Y_1=\ell_{d+1}E+H ,
\]
where $(E,H)$ runs once through a closed curve in the plane which does not depend on $z$ and satisfies $|E-c_e|+|H|<\Delta$. The parts of $X_0$ and $Y_0$ which depend on $U$ are linearly independent. On this curve $H$ has the sign of $C_e$, except at its unique zero $(E,H)=(c_e,0)$. Near this point $E$ is a regular coordinate on the curve, and
\begin{equation}\label{eq:quartic}
 H=\gamma_d\kappa_e(E-c_e)^4+O(|E-c_e|^5),\qquad \gamma_d>0,\qquad\kappa_e=\varkappa_e/\tau ,
\end{equation}
for a common $\tau>0$. In particular $|E-c_e|^4\le C|H|$ on the whole curve.
\item[(3)] Denote by $\cA_{dez}$ the point of the oval with indices $d,e$ and clock direction $z$ at which $H=0$. We call it a \emph{contact}. There is a unique row $L_{dez}\in\R^{12}$ with
\[
 L_{dez}\,G_U(\cA_{dez})=\partial_U\Bigl(\frac{Y_0}{\ell_{d+1}}-\frac{X_0}{\ell_d}\Bigr).
\]
For a linear map $J\colon\R^{16}\to\R^{12}$ put
\[
 \cR_z(J):=\sum_{e=0}^3\alpha_e\sum_{d=0}^2L_{dez}\,J\cA_{dez},
\]
where $\alpha$ is the row of Lemma~\ref{lem:digits}. Then:
\begin{enumerate}
\item[(a)] The function $z\mapsto\cR_z(J)$ is constant on the unit circle if and only if $J\cA=G_U(\cA)c'$ for some $c'\in\R^{13}$. In this case the constant is zero.
\item[(b)] If $\mu\in\R^{12}$ and $\sum_e\alpha_e\sum_dL_{dez}\,\mu=0$ for all $z$ on the unit circle, then $\mu=0$.
\item[(c)] The function $z\mapsto\sum_e\alpha_e\sum_dL_{dez}\,G_z(\cA_{dez})z$ is not identically zero on the unit circle.
\end{enumerate}
\end{enumerate}
\end{proposition}

A linear map of the form $J\cA=G_U(\cA)c'$ is called a \emph{translation}. It is the first variation of $G(h,z,U+c')$ in the parameter $c'$. Such an error can be removed by moving the origin of $U$. This move also changes the 2 observed coordinates, and we keep these changes explicitly in Section~\ref{sec:switch}.

\subsection{The coordinates at the switch}\label{subsec:coordinates}
We use the forms of Proposition~\ref{prop:quadrics}, with $\Delta$ as specified in Section~\ref{subsec:parameters}. For small $r>0$ put
\[
 \mathsf X:=(1-r)(X_0+rX_1),\qquad \mathsf Y:=(1-r)(Y_0+rY_1),
\]
and define the coordinates $(y,z,t,W)\in\R\times\R^2\times\R\times\R^{12}$ by
\begin{equation}\label{eq:physical}
 y=h,\qquad z=z,\qquad t=h-\mathsf X,\qquad W_1=\mathsf Y,\qquad W_j=\xi_j(U)\quad(2\le j\le12).
\end{equation}
Here $\xi_2,\dots,\xi_{12}$ are the 11 coordinate projections of $U$ other than the first 2 entries $hx,hy$ in \eqref{eq:lift}. The forms $X_0,Y_0$ depend on $U$ only through these 2 entries, with the coefficients $(c_1,c_2)$ and $(c_2-c_1,1-c_1)$, see Section~\ref{subsec:seven}. Their determinant $c_1(1-c_1)-c_2(c_2-c_1)$ is close to $-5/64$, so it is not zero. So the parts of $X_0,Y_0$ which depend on $U$, together with $\xi_2,\dots,\xi_{12}$, form a basis of the dual of $\R^{13}$. Hence \eqref{eq:physical} is an invertible linear map for small $r$, and this map and its inverse are bounded uniformly as $r\to0$. For the rest of the paper we write
\[
 \Gph(y,z,t,W):=G(h,z,U),
\]
where $(h,z,U)$ is given by the inverse of \eqref{eq:physical}. We call $(y,z,t,W)$ the \emph{physical coordinates}.

\begin{lemma}\label{lem:coercive}
There are constants $c,C>0$, independent of small $r$, such that
\begin{equation}\label{eq:coercive}
 |\Gph(y,z,t,W)|\ge c\,|(t,W)|^2-C(|y|^2+|z|^2).
\end{equation}
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:quadrics}(1) the only real zero of $G(0,0,\cdot)$ is $U=0$. Hence $|G(0,0,U)|\ge c|U|^2$, where $c>0$ is the minimum of $|G(0,0,U)|$ on the unit sphere. Since $G$ is quadratic, we have
\[
 |G(h,z,U)-G(0,0,U)|\le C(|h|+|z|)(|h|+|z|+|U|).
\]
A fixed fraction of $c|U|^2$ absorbs the mixed terms, so $|G(h,z,U)|\ge\frac c2|U|^2-C(|h|^2+|z|^2)$. Since $(t,W)$ is a linear function of $(h,U)$ which is bounded uniformly in $r$, we have $|(t,W)|\le C(|U|+|h|)$, and \eqref{eq:coercive} follows.
\end{proof}

At $y=1$ and $|z|=1$, the points of the oval with indices $d,e$ have the observations
\begin{equation}\label{eq:observations}
\begin{aligned}
 1-t&=(1-r)c_d+(1-r)r\ell_dE,\\
 W_1&=(1-r)c_{d+1}+(1-r)r(\ell_{d+1}E+H).
\end{aligned}
\end{equation}
Near the contact, the first line determines $E$ from $t$, and the equation of the oval determines $H$ as a smooth function of $E$. We write
\[
 H=H_d(E)
\]
for this function on the branch through $(c_e,0)$. It is defined on disjoint small neighborhoods of the 4 digits. All the remaining coordinates of the point are given by the formulas of Section~\ref{sec:real}. Thus on these arcs the whole vector $W$ is a smooth function of $t$ and $z$, with uniform bounds for fixed $r>0$.

\subsection{The clocks}\label{subsec:clocks}
The rates and the rotation of the 2 clocks are
\begin{equation}\label{eq:clockrates}
 O:=R_\omega=\frac15\begin{pmatrix}3&-4\\4&3\end{pmatrix},\qquad\theta:=\pi-\omega,\qquad 0<b<\frac1{100},\qquad a:=\frac br\ge2 .
\end{equation}
The step near $Q$ rotates the plane clock by $\theta$ and divides its norm by $b$ in forward time. So one step backwards, divided by the factor $-b$ of the scalar clock, acts on the direction of the plane clock by
\[
 -R_{-\theta}=R_{\pi-\theta}=O .
\]
The rotation $O$ has infinite order. Indeed, if $O^N=I$ for some $N\ge1$, then $2\cos\omega=6/5$ is a sum of 2 roots of unity, hence an algebraic integer. But a rational algebraic integer is an integer. In particular every orbit of $O^{-1}$ on the unit circle is dense.

\section{The 2 saddles and the quadratic transition}\label{sec:model}

In this section we construct the map $f$ of Theorem~\ref{thm:main}, up to the choice of 2 parameters of the mark. The main goal is Proposition~\ref{prop:filter}: a periodic orbit of a nearby map which meets a small marked region can only use the prescribed transitions. The base of the construction restricts the order of the transitions. There are 2 sets in the fiber, one invariant in forward time and one in backward time, which keep the whole orbit in a bounded coordinate chart. Both restrictions persist when a perturbation couples the base and the fiber.

\subsection{The local formulas}\label{subsec:formulas}
We give a compactly supported model on $\R^3\times S^{25}$. The base $\R^3$ contains the clocks $y\in\R$ and $z\in\R^2$, in 2 charts called $P$ and $Q$. The fiber has dimension $25$. In the fiber of the chart $P$ we use a scalar $t$ and $W,l\in\R^{12}$, and in the fiber of the chart $Q$ a scalar $v$ and $W,l\in\R^{12}$. We use the maximum norm on these fiber blocks and their products. Let $0<\lambda<\sigma$ be small numbers, which we call the \emph{strong rates}. Let
\[
 A_0:=\diag(-1,1),
\]
and let $J_0$ be the linear map of $\R^{12}$ which changes the sign of the first component of $l$ and fixes the others. In the order $(y,z,t,W,l)$, respectively $(y,z,v,W,l)$, the 2 local steps are
\begin{equation}\label{eq:PQ}
 P\colon\ \Bigl(-by,\ \frac{A_0z}\sigma,\ -at,\ \frac W\lambda,\ \lambda J_0l\Bigr),\qquad
 Q\colon\ \Bigl(\sigma y,\ \frac{R_\theta z}b,\ -\frac va,\ \frac W\lambda,\ \lambda J_0l\Bigr).
\end{equation}
So near $P$ the coordinates $y,l$ are contracted and $z,t,W$ are expanded, and near $Q$ the coordinates $y,v,l$ are contracted and $z,W$ are expanded. The switch from $P$ to $Q$ is
\begin{equation}\label{eq:S}
 S\colon\ \bigl(-6-y,\ z',\ W_1,\ \Gph(y,z',t,W)-l,\ (t,W_2,\dots,W_{12})\bigr),\qquad z':=A_0(z-16e_*).
\end{equation}
Thus $W_1$ becomes the scalar $v$, and $(t,W_2,\dots,W_{12})$ becomes the new $l$. The offsets $6$ and $16e_*$ separate the 2 possible routes through each chart. The term $-l$ in the new $W$ allows us to recover the old $l$, so the switch is invertible even at a zero of the differential of $\Gph$. The mark from $Q$ to $P$ is
\begin{equation}\label{eq:M}
 M_0\colon\ \Bigl(1+\sigma y,\ \frac{z-e_*}\sigma,\ r(1-\xi)-(1+\zeta)v,\ \frac W\lambda,\ \lambda l\Bigr),
\end{equation}
where $\xi,\zeta$ are 2 small parameters. Thus the map of a visit is $M_0\circ Q^m\circ S\circ P^n$. We call $P^nSQ^m$ the \emph{passage} of this visit. A link from one visit to the next includes the final mark of the first visit, so that each step is counted exactly once.

Recall that a marked position is a point immediately before the step $M_0$. Once the rates are fixed, we use a compact set $\cK$ in the interior of the set where $M_0$ is applied, in the fiber chart of $Q$ with
\[
 \max\bigl(|W|,|(v,l)|\bigr)<R .
\]
Here $R$ is a large constant which is fixed in Section~\ref{subsec:fiber}, and the part of the base where $M_0$ is applied is defined in Section~\ref{subsec:base}. We may include in $\cK$ the segment
\[
 y=0,\qquad z=e_*,\qquad|v|\le2r,\qquad W=l=0
\]
of the chart $Q$. Indeed the mark sends its base point to $(y,z)=(1,0)$, which is in the interior of the corresponding box of the chart $P$. Section~\ref{sec:recurrence} will place all the required marked positions in one such compact set.

\begin{proposition}\label{prop:filter}
The formulas \eqref{eq:PQ}, \eqref{eq:S}, \eqref{eq:M} on the prescribed transition boxes are the restrictions of a $C^\infty$ diffeomorphism $f$ of $\R^3\times S^{25}$, which is compactly supported and smoothly isotopic to the identity. Given $\cK$ as above, every periodic orbit of a diffeomorphism which is sufficiently $C^2$ close to $f$, and which meets a sufficiently small neighborhood of $\cK$, consists of visits $P^nSQ^mM_0$ with $n,m\ge1$, in fixed compact coordinate sets.

The perturbation may couple all coordinates. For fixed $b$ and the rotation of Section~\ref{subsec:clocks}, the charts and the bounds on the orbits can be chosen uniformly for small $r$, with $a=b/r$, and for small strong rates. The widths of the collars of the transition boxes and the size of the allowed perturbation may depend on the rates. For fixed rates the construction and this size are uniform on a small closed box of the parameters $(\xi,\zeta)$.
\end{proposition}

We prove Proposition~\ref{prop:filter} in Sections~\ref{subsec:base}--\ref{subsec:positive}.

\subsection{The inverse map on the base}\label{subsec:base}
The inverse of the base map folds 2 strips across a box, as in the construction of the horseshoe \cite[Fig.~1]{Smale67}. We also need control in the gaps, where the inverse map traps every orbit which enters one of 3 specified intervals. Denote the closed base box by
\[
 \cD:=[-3,19]\times[-1,1]^2 ,
\]
with coordinates $(s,u)$, $u=(u_1,u_2)$. We construct the inverse $\Gamma$ of the base map in these coordinates. The 2 charts are the strips
\[
 D_P:=\{0\le s\le3\}:\ \ y=2-s,\ \ z=32A_0u,\qquad D_Q:=\{4\le s\le16\}:\ \ y=s-14,\ \ z=2u ,
\]
and we use the same formulas on collars of the strips. Let $b<1/100$ and $\sigma<1/200$, and write $(s',u')$ for the image of $(s,u)$. In these coordinates the inverses of the 4 steps \eqref{eq:PQ}--\eqref{eq:M} are as follows.
\begin{equation}\label{eq:inversetable}
\begin{array}{c|c|c|cc}
 T&\text{charts}&\text{interval of }s&s'&u'\\ \hline
 M_0&P\to Q&[1-2\sigma,\,1+10\sigma]&14+(1-s)/\sigma&e_*/2+16\sigma A_0u\\
 P&P\to P&[2-b,\,2+2b]&2+(2-s)/b&\sigma A_0u\\
 S&Q\to P&[6,\,9]&s-6&-e_*/2+u/16\\
 Q&Q\to Q&[14-10\sigma,\,14+2\sigma]&14+(s-14)/\sigma&bR_{-\theta}u
\end{array}
\end{equation}
For example, the inverse of $S$ sends $y$ to $-6-y$ and $z$ to $16e_*+A_0z$. With $y=s-14$, $z=2u$ in the chart $Q$ and $y=2-s'$, $z=32A_0u'$ in the chart $P$ we get $s'=s-6$ and $u'=A_0e_*/2+u/16=-e_*/2+u/16$.

The interval in each row consists of all $s$ for which the image lies in the target strip. These 4 intervals are disjoint and lie in the interiors of their source strips. On the first 2 of them $s'$ is a decreasing function of $s$, and on the last 2 an increasing function. For a forward step $T\in\{M_0,P,S,Q\}$ let $K_T\subset\cD$ be the interval in the row $T$ times $[-1,1]^2$, and put
\[
 J_T:=\Gamma(K_T).
\]
So $J_T$ is the closed set in the base on which the forward step $T$ is applied. For example, the base of $\cK$ is contained in $\intr J_{M_0}$.

\begin{lemma}[The fold]\label{lem:fold}
There is a compactly supported $C^\infty$ diffeomorphism $\Gamma$ of $\R^3$, smoothly isotopic to the identity through diffeomorphisms with a common compact support, with the following properties.
\begin{enumerate}
\item[(i)] On collars of the 4 sets $K_T$, the map $\Gamma$ is given by the rows of \eqref{eq:inversetable}.
\item[(ii)] $\Gamma(\cD)\subset\intr\cD$. The slabs $\{-3\le s\le0\}$ and $\{16\le s\le19\}$ of $\cD$ are mapped into the interior of $\{16\le s\le19\}$, and the slab $\{3\le s\le4\}$ is mapped into the interior of $\{-3\le s\le0\}$.
\item[(iii)] If $x\in\cD$ and $\Gamma(x)\in D_P\cup D_Q$, then $x\in\bigcup_TK_T$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first change the longitudinal coordinate to $\hat p=\phi(s)$ with $\phi'>0$. On the 4 intervals of \eqref{eq:inversetable}, with collars, we prescribe
\[
 \hat p=-(s'+9/4)\ \text{ on the first 2},\qquad\hat p=s'+9/4\ \text{ on the last 2},
\]
where $s'$ is the function in the table. On these intervals $\hat p$ increases over
\[
 [-18.25,-6.25],\qquad[-5.25,-2.25],\qquad[2.25,5.25],\qquad[6.25,18.25],
\]
respectively. We also prescribe the values
\[
\begin{array}{c|rrrrrr}
 s&-3&0&3&4&16&19\\ \hline
 \phi(s)&-20.25&-19.25&-1&1&19.25&20.25
\end{array}
\]
These values and the 4 affine pieces are strictly ordered. In each gap we match the prescribed slopes on short collars by a smooth positive speed of arbitrarily small integral, and then add a nonnegative bump in the interior of the gap to obtain the required increment. This defines $\phi$.

Next we rescale and rotate the transverse coordinate. Put
\[
 (\hat v,\hat w):=\hat\rho(s)R_{-\hat\alpha(s)}u .
\]
Here $\hat\rho$ takes the values $16\sigma,\sigma,1/16,b$ on the 4 intervals, with smooth monotone transitions over $[5/4,7/4]$, $[3,4]$ and $[10,11]$, and $\hat\alpha$ increases smoothly from $0$ to $\theta$ over $[11,12]$. Thus $|\hat v|,|\hat w|<1/10$ on $\cD$, since the radius is already $b$ when the rotation begins.

To bend the strip, let $\mathsf b_c(x):=x+c\,\mathsf j(x)$ for $c\ge0$, where $\mathsf j$ is smooth, nondecreasing, and equal to the sign of $x$ outside $(-1/8,1/8)$. Each $\mathsf b_c$ is an increasing diffeomorphism of $\R$. Take a smooth even function $\hat A$ with
\[
 \max(1/2,|x|)\le\hat A(x)\le\max(3/4,|x|),
\]
for example by a smooth convex combination of $3/4$ and $|x|$ on $1/2\le|x|\le3/4$. Let $\hat\psi$ increase smoothly from $-1/4$ to $1/4$ over $[13/4,15/4]$, and be constant elsewhere. Define
\begin{equation}\label{eq:fold}
\begin{aligned}
 \hat q&:=\mathsf b_{1/8-\hat v}(\hat p), & s'&:=\hat v+\hat A(\hat q)-19/8,\\
 u_1'&:=\mathsf b_{s'+17/8}^{-1}(-\hat q)+\hat\psi(s'), & u_2'&:=\hat w ,
\end{aligned}
\end{equation}
and $\Gamma(s,u):=(s',u')$. Since $\hat A\ge1/2$ and $|\hat v|<1/10$, we have $s'>-2$, so both parameters $1/8-\hat v$ and $s'+17/8$ are positive, also on a collar of $\cD$. The maps in \eqref{eq:fold} are invertible in succession. The middle change $(\hat q,\hat v)\mapsto(s',-\hat q)$ has determinant $1$, and the other changes preserve orientation. Moreover
\[
 |\hat q|\le\hat A(\hat q)=s'+19/8-\hat v\le(s'+17/8)+3/8 ,
\]
so $|\mathsf b_{s'+17/8}^{-1}(-\hat q)|\le3/8$ and $|u_1'|\le5/8$.

We now compute $\Gamma$ on the 2 straight legs. For $\hat p\le-3/4$ we have $\hat q=\hat p-1/8+\hat v<-3/4$, so $\hat A(\hat q)=-\hat q$ and
\[
 s'=\hat v-\hat p+\tfrac18-\hat v-\tfrac{19}8=-\hat p-\tfrac94,\qquad -\hat q-\bigl(s'+\tfrac{17}8\bigr)=\tfrac14-\hat v>\tfrac18 .
\]
So the inverse of $\mathsf b_{s'+17/8}$ is evaluated on its linear part, and $u_1'=1/4-\hat v+\hat\psi(s')$. In the same way, for $\hat p\ge3/4$ we get $s'=\hat p-9/4$ and $u_1'=-1/4+\hat v+\hat\psi(s')$. In sum
\begin{equation}\label{eq:legs}
 s'=|\hat p|-\tfrac94,\qquad u_1'=\operatorname{sgn}(\hat p)\bigl(\hat v-\tfrac14\bigr)+\hat\psi(s')\qquad(|\hat p|\ge\tfrac34).
\end{equation}
On the first interval the image is in $D_Q$, where $\hat\psi=1/4$, and $(\hat v,\hat w)=16\sigma u$. So $u'=(1/2-16\sigma u_1,16\sigma u_2)=e_*/2+16\sigma A_0u$. On the second interval $\hat\psi=-1/4$ and $u'=(-\sigma u_1,\sigma u_2)=\sigma A_0u$. On the third interval $u'=(-1/2+u_1/16,u_2/16)$, and on the fourth $u'=bR_{-\theta}u$. Together with the choice of $\phi$ this is the table \eqref{eq:inversetable}, which proves (i).

For $3\le s\le4$ we have $|\hat p|\le1$ and $|\hat q|\le1+1/8+1/10<5/4$, hence
\[
 -2<-\tfrac1{10}+\tfrac12-\tfrac{19}8\le s'\le\tfrac1{10}+\tfrac54-\tfrac{19}8<0 .
\]
On both straight legs $-3/2\le s'\le18$ by \eqref{eq:legs}, since $3/4\le|\hat p|\le20.25$. For $-3\le s\le0$ and for $16\le s\le19$ we have $|\hat p|\in[19.25,20.25]$, so $s'\in[17,18]$. Together with $|u_1'|\le5/8$ and $|u_2'|<1/10$ this proves (ii). For (iii), let $x=(s,u)\in\cD$ with $\Gamma(x)\in D_P\cup D_Q$. By (ii), $s\in(0,3)\cup(4,16)$, so $x$ is on a straight leg, where $s'$ is a strictly monotone function of $s$ by \eqref{eq:legs}. On each leg, the coordinate $s'$ runs through $[0,3]$ and $[4,16]$ exactly on the 2 intervals of \eqref{eq:inversetable} in that leg. This proves (iii).

It remains to extend $\Gamma$. We use the radial isotopy and the extension by a vector field as in \cite[Chapter~8, Theorem~1.4 and the proof of Theorem~3.1]{Hirsch}, and we give the details for our box. So far $\Gamma$ is an orientation preserving embedding of a collar of the convex box $\cD$. By the strict inequalities above it extends to a slightly larger convex box, and the origin is an interior point of $\cD$. The embeddings
\[
 E_\varsigma(x):=\frac{\Gamma(\varsigma x)-\Gamma(0)}\varsigma=\int_0^1D\Gamma(\varrho\varsigma x)x\,d\varrho\qquad(0<\varsigma\le1)
\]
extend smoothly to $E_0(x)=D\Gamma(0)x$. We precede this path by a path from the identity to $D\Gamma(0)$ in the group of matrices of positive determinant, and follow it by restoring the translation $\Gamma(0)$. After a smooth reparametrization which is flat at the joins, we have a path $E_\varsigma$ from the inclusion to $\Gamma$. Take the time dependent vector field $V_\varsigma(E_\varsigma x):=\chi(x)\partial_\varsigma E_\varsigma(x)$, where $\chi=1$ near $\cD$ and $\chi$ is supported in the interior of the larger box. Its extension by zero is smooth, with a common compact support. Its flow $\Gamma_\varsigma$ agrees with the path $E_\varsigma$ near $\cD$. We write $\Gamma$ also for $\Gamma_1$.
\end{proof}

The base map of $f$ is $\Gamma^{-1}$. We now draw the conclusions for periodic orbits.

\begin{lemma}[The order of the transitions]\label{lem:order}
Let $f$ be a diffeomorphism of $\R^3\times S^{25}$ of the form $(x,\upsilon)\mapsto(\Gamma^{-1}(x),\Phi_x(\upsilon))$, and let $g$ be sufficiently $C^2$ close to $f$. The perturbation may couple base and fiber. Then every periodic orbit of $g$ which meets a small neighborhood of $\cK$ stays over $\cD$ and avoids the 3 slabs of Lemma~\ref{lem:fold}(ii). Moreover, for every prescribed pair of open collars of $J_T$ and $K_T$, each step of such an orbit has its source over the collar of $J_T$ and its target over the collar of $K_T$, for one of the 4 steps $T$. The step at a point near $\cK$ is a mark.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fold}(ii) the inverse of the unperturbed map sends $\cD\times S^{25}$ into its interior, and it sends the part over the 3 slabs into the interior of the part over their union. These strict inclusions of compact sets persist for the perturbed map, since inversion is continuous. A periodic orbit through a small neighborhood of $\cK$ has a point over $\cD$. So all its points are over $\cD$. If it had a point over one of the 3 slabs, all its earlier points would lie over the slabs. By periodicity this includes the point near $\cK$, whose base point lies in $\intr J_{M_0}\subset\{4<s<16\}$, a contradiction.

So every point of the orbit lies over $D_P\cup D_Q$. Consider a step whose source has the base point $x$ in the strip $D_a$ and whose target has the base point $x'$ in the strip $D_{a'}$. Suppose that the collar assertion fails for a sequence of perturbations which tend to zero. We pass to limits of the parameters and of the 2 endpoints in the compact product. In the limit $x=\Gamma(x')$, with $x'\in D_{a'}$ and $x\in D_a$. By Lemma~\ref{lem:fold}(iii) we get $x'\in K_T$ for one of the 4 steps $T$, and hence $x\in J_T$, a contradiction. This argument uses the formula for the inverse base map only in the limit. Finally, at $\cK$ the unperturbed step lands in the interior of $D_P$, so the step at a point near $\cK$ is a mark, also after perturbation.
\end{proof}

\subsection{Compactification and escape in the fiber}\label{subsec:fiber}
We represent $S^{25}$ by the positive rays in $\R^{26}$. Denote by $\mathsf h$ the first homogeneous coordinate, which we call the \emph{height}, and write the remaining $25$ coordinates as $(t,W,l)$ over the chart $P$ and as $(v,W,l)$ over the chart $Q$. The fiber charts of Section~\ref{subsec:formulas} are $\mathsf h=1$. Put
\[
 U_P:=(t,W),\quad L_P:=l,\qquad\qquad U_Q:=W,\quad L_Q:=(v,l).
\]
In the homogeneous coordinates over either chart we use the closed sets
\begin{equation}\label{eq:cones}
 \cC^+:=\{|U|\ge|L|,\ |U|\ge R|\mathsf h|\},\qquad\cC^-:=\{|L|\ge|U|,\ |L|\ge R|\mathsf h|\}.
\end{equation}
These sets are analogues of the forward and the backward escape regions for H\'enon maps \cite[Lemma~5.1]{HOV}. Here they cover the equator $\mathsf h=0$, where we also need strict inclusions. All 4 steps will preserve $\mathsf h$ before normalization.

\begin{lemma}[Escape cones]\label{lem:cones}
Let $a\ge2$ and $\lambda\le1/2$. If $R$ is sufficiently large, the fiber parts of the 4 steps extend to diffeomorphisms of $S^{25}$, depending smoothly on the base point, with the following properties. They agree with \eqref{eq:PQ}--\eqref{eq:M} on a prescribed bounded part of the chart $\mathsf h=1$. Each step sends $\cC^+$ over its source into the interior of $\cC^+$ over its target, and its inverse sends $\cC^-$ over the target into the interior of $\cC^-$ over the source. The constant $R$ is uniform for small $r$ and for all base points in a fixed bounded set which contains the collars of the transition boxes.
\end{lemma}

\begin{proof}
We extend the 2 saddle steps linearly, and in the mark we replace the translation $r(1-\xi)$ by $r(1-\xi)\mathsf h$. These invertible linear maps induce smooth diffeomorphisms of the sphere. At $P$ the block $U$ is expanded at least by the factor $\min(a,\lambda^{-1})\ge2$ and the block $L$ is contracted at least by the factor $\lambda\le1/2$. At $Q$ the corresponding factors are $\lambda^{-1}$ and $\max(a^{-1},\lambda)$. At the mark
\[
 |U_P|\ge|W_P|=\frac{|U_Q|}\lambda,\qquad|L_P|=\lambda|l_Q|\le\lambda|L_Q| .
\]
In all 3 cases we get both strict inclusions, since the dominant block on the corresponding cone is nonzero.

At the switch write $U:=(t,W)$ for the block $U_P$ of the source, so that $|L_Q|=|U|$ by \eqref{eq:S}. Put $G_0(U):=\Gph(0,0,U)$. By Lemma~\ref{lem:coercive}, and since $\Gph$ is quadratic, for bounded clocks we have
\begin{equation}\label{eq:coercive2}
 |G_0(U)|\ge c|U|^2,\qquad|\Gph(y,z',U)-G_0(U)|\le C(1+|U|).
\end{equation}
The constants are uniform for small $r$ and for all base points in a fixed bounded set. For $D_0\ge R\ge1$ and $0<\tau_0\le1$ put
\[
 N:=\|(\mathsf h,U,\tau_0l)\|_2,\qquad\phi_0:=\chi\Bigl(\frac{2D_0\mathsf h}N-1\Bigr),
\]
where $\chi$ is smooth with values in $[0,1]$, $\chi=0$ on $(-\infty,0]$ and $\chi=1$ on $[1,\infty)$. In \eqref{eq:S} we replace $\Gph(y,z',t,W)$ by
\[
 \widehat G:=\phi_0\,\mathsf h\,\Gph\Bigl(y,z',\frac U{\mathsf h}\Bigr)+(1-\phi_0)\frac{D_0}NG_0(U),
\]
so that the block $W$ of the image is $U_Q=\widehat G-l$. The first summand is set to zero for $\mathsf h\le0$, and it vanishes in a neighborhood of the equator. So $\widehat G$ is smooth off the origin and positively homogeneous of degree $1$. On $\mathsf h=1$ it agrees with $\Gph$ for $N\le D_0$.

We firstly bound $\widehat G$ from below. Suppose $|U|\ge R|\mathsf h|$, $|l|\le2|U|$ and $(\mathsf h,U,l)\ne0$. Then $0<N\le M|U|$ with a constant $M\ge1$ independent of $\tau_0$. For $\mathsf h>0$, by \eqref{eq:coercive2},
\[
 \Bigl|\mathsf h\,\Gph\Bigl(y,z',\frac U{\mathsf h}\Bigr)-\frac{G_0(U)}{\mathsf h}\Bigr|\le C(\mathsf h+|U|)\le2C|U| .
\]
The vectors $G_0(U)/\mathsf h$ and $(D_0/N)G_0(U)$ point in the same direction, and their norms are at least
\[
 \frac{c|U|^2}{\mathsf h}\ge cR|U|\qquad\text{and}\qquad\frac{D_0c|U|^2}{M|U|}\ge\frac{cR}M|U| .
\]
For $\mathsf h\le0$ only the second expression occurs. We choose $R$ so large that $cR/M\ge4+2C$. Then
\begin{equation}\label{eq:Ghat}
 |\widehat G|\ge\Bigl(\frac{cR}M-2C\Bigr)|U|\ge4|U| .
\end{equation}
We increase $R$ further for the bounds of Section~\ref{sec:recurrence}, and we choose $D_0$ so large that the exact formula $\widehat G=\Gph$ holds on the closed bounded part of the chart $\mathsf h=1$ which is used below, with collars, for every $0<\tau_0\le1$.

Next we choose $\tau_0$ so that the switch is invertible. As a function of $(\mathsf h,U,\tau_0l)$, the derivative of $\widehat G$ is bounded on the unit sphere, uniformly over the clocks for fixed $D_0$. By homogeneity the same bound holds off the origin, so $\|D_l\widehat G\|\le C_{D_0}\tau_0$. Take $C_{D_0}\tau_0<1/2$. The other entries of the image of the switch recover $\mathsf h$ and $U$, and the equation $l=\widehat G-U_Q$ has a unique solution $l$ by contraction. When $\mathsf h=0$ and $U=0$ the correction $\widehat G$ is identically zero. The inverse is smooth at every nonzero point by the implicit function theorem, and it is positively homogeneous. Hence the switch and its inverse induce smooth maps of the sphere.

Now we prove the 2 inclusions at the switch. On $\cC^+$ over $P$ we have $|l|\le|U|$ and $|U|\ge R|\mathsf h|$, so \eqref{eq:Ghat} gives
\[
 |U_Q|\ge|\widehat G|-|l|\ge3|U|=3|L_Q|,\qquad|U_Q|\ge3R|\mathsf h| .
\]
On $\cC^-$ over $Q$ we have $|U_Q|\le|L_Q|=|U|$ and $|U|\ge R|\mathsf h|$. If $|l|\le2|U|$ and $U\ne0$, then \eqref{eq:Ghat} gives $|U_Q|\ge4|U|-2|U|>|U|$, a contradiction. Hence $|l|>2|U|$, so $|L_P|>2|U_P|$ and $|L_P|>2R|\mathsf h|$. If $U=0$ then $\mathsf h=0$ and $l\ne0$, and the same inequalities hold. This proves the lemma.
\end{proof}

By compactness, the strict inclusions of Lemma~\ref{lem:cones} persist for perturbations which couple base and fiber, on the transitions of Lemma~\ref{lem:order}. Indeed a sequence of steps violating one of the inclusions, for perturbations tending to zero, would have a limit which is a step of the unperturbed map between the corresponding closed boxes, and which violates a strict inclusion.

\begin{lemma}[Bounded orbits]\label{lem:bounded}
Let $g$ be sufficiently $C^2$ close to $f$. Every periodic orbit of $g$ which meets a small neighborhood of $\cK$ stays in the chart $\mathsf h=1$ of the fiber, and at each of its points
\[
 \max(|U|,|L|)<R .
\]
\end{lemma}

\begin{proof}
At the point near $\cK$ the orbit is disjoint from $\cC^+$ and $\cC^-$, by the definition of $\cK$. If the orbit entered $\cC^+$ at some step, it would stay in $\cC^+$ at all later steps, and by periodicity it would be in $\cC^+$ at the point near $\cK$. In the same way it cannot enter $\cC^-$, by iteration backwards. Hence the orbit avoids both sets. In particular it avoids the equator, and $\max(|U|,|L|)<R|\mathsf h|$ at each of its points. The images under the unperturbed steps of the closed bounded part $\{\mathsf h=1,\ \max(|U|,|L|)\le R\}$ are compact subsets of the chart $\mathsf h>0$, for fixed rates. So for sufficiently small perturbations the orbit, starting at the mark, stays in this chart.
\end{proof}

\subsection{The global map}\label{subsec:gluing}
To glue the fiber maps over the 4 sets $J_T$, we first check the orientation. Shrinking $\widehat G$ to zero preserves the contraction bound which was used for the inversion of the switch. After this, the switch reorders $(t,W_1,\widetilde W,l)$ as $(W_1,l,t,\widetilde W)$, where $\widetilde W=(W_2,\dots,W_{12})$, and changes the sign of $l$. The reordering has sign $(-1)^{1+12^2}=-1$, and the change of sign of $l$ contributes $(-1)^{12}=1$. Thus the switch reverses the orientation of the fiber. So does the mark, since $v\mapsto-(1+\zeta)v$. Each of the steps $P$ and $Q$ has 2 sign changes. We reflect the scalar coordinate $v$ in the fiber chart over $Q$. In the resulting common trivialization all 4 fiber maps preserve orientation, and the formulas in their local coordinates are unchanged.

We now join each fiber map to the identity. We contract the correction $\widehat G$ of the switch and the linear shear $r(1-\xi)\mathsf h$ of the mark to zero, and we move $\zeta$ to zero with $1+\zeta>0$. The remaining maps are linear with positive determinant and preserve the height. We join them to the identity by fixed paths of such matrices. After normalization we get smooth isotopies of the sphere, including the equator.

The 4 sets $J_T$ have disjoint neighborhoods, since $\Gamma$ is injective and the sets $K_T$ are disjoint. On slightly larger neighborhoods the same formulas and isotopies apply. Write $\Phi^T_{x,\varsigma}$, $0\le\varsigma\le1$, for the isotopy of the fiber from the identity to the prescribed map at the base point $x$. Choose smooth cutoff functions $\chi_T$ supported in the disjoint neighborhoods and equal to $1$ near $J_T$. Put $\Phi_{x,\varsigma}:=\Phi^T_{x,\varsigma\chi_T(x)}$ on the neighborhood of $J_T$, and let $\Phi_{x,\varsigma}$ be the identity elsewhere. The global isotopy is
\[
 (x,\upsilon)\longmapsto\bigl(\Gamma_\varsigma^{-1}(x),\Phi_{x,\varsigma}(\upsilon)\bigr),\qquad0\le\varsigma\le1,
\]
and $f$ is its end at $\varsigma=1$. To invert it, we first recover $x$ from the base, and then $\upsilon$ from the fiber. The supports lie in a common compact set for all $(\xi,\zeta)$ in a small closed box. Since $f$ is the identity outside a compact subset of $\R^3\times S^{25}$, it extends to $S^3\times S^{25}$ by the identity at the point at infinity of the base.

This completes the construction of $f$. By Lemmas~\ref{lem:order} and~\ref{lem:bounded}, a periodic orbit of a nearby map $g$ through a small neighborhood of $\cK$ stays in fixed compact coordinate sets, and each of its steps is one of the 4 steps $M_0,P,S,Q$ in the sense of Lemma~\ref{lem:order}. By the table \eqref{eq:inversetable}, the steps $P$ and $Q$ stay in their charts, $S$ leads from the chart $P$ to the chart $Q$, and $M_0$ leads back. So between 2 consecutive marks there is exactly one switch, with $n\ge0$ steps $P$ before it and $m\ge0$ steps $Q$ after it. It remains to exclude $n=0$ and $m=0$.

\subsection{Both lengths are positive}\label{subsec:positive}
Let $\eps$ be a bound for the errors of the perturbed formulas on the fixed compact sets. We take the size of the perturbation last, so $\eps$ also bounds the errors of the inverse formulas on the compact image boxes.

\begin{lemma}\label{lem:clockvalues}
For a visit $P^nSQ^mM_0$ of a periodic orbit as above, denote by $y_P$ the scalar clock and by $(t,W)$ the fiber coordinates at the source of the switch, and by $z_Q$ the plane clock at the image of the switch. Then, uniformly in $n,m\ge0$,
\begin{equation}\label{eq:clockvalues}
 y_P=(-b)^n+O(\sigma+\eps),\qquad z_Q=b^mR_{-m\theta}e_*+O(\sigma+\eps),\qquad|\Gph(y_P,z_Q,t,W)|\le C(\lambda+\eps).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:M} the mark gives $y=1+O(\sigma+\eps)$ at the entrance of $P$ and $z=e_*+O(\sigma+\eps)$ at the exit of $Q$, since $y$ and $z$ are bounded there. In the same way $l=O(\lambda+\eps)$ at the entrance of $P$ and $W=O(\lambda+\eps)$ at the exit of $Q$. We iterate the contractions towards the switch from both ends. The errors in $y$ and $l$ are summed forwards with the ratios $b$ and $\lambda$, and the errors in $z$ and $W$ are summed backwards with the same ratios. For the plane clock we use the Euclidean norm, in which $R_{-\theta}$ is an isometry. This gives the first 2 estimates, and $l_P=O(\lambda+\eps)$ at the source of the switch, $W_Q=O(\lambda+\eps)$ at its image. At the switch $z'=z_Q+O(\eps)$ and
\[
 \Gph(y_P,z',t,W)=W_Q+l_P+O(\eps)
\]
by \eqref{eq:S}. Since the first derivatives of $\Gph$ are bounded on the fixed compact sets, the third estimate follows.
\end{proof}

\begin{proof}[End of the proof of Proposition~\ref{prop:filter}]
Suppose first that exactly one of $n,m$ vanishes. By \eqref{eq:clockvalues} one of the clocks $|y_P|,|z_Q|$ is then within $O(\sigma+\eps)$ of $1$, and the other is at most $b+O(\sigma+\eps)$. We claim that this is impossible if $\sigma$, $\lambda$ and then $\eps$ are small. Otherwise we take a sequence of such visits with errors and strong rates tending to zero, where we also allow $r\to0$. The points $(y_P,z_Q,t,W)$ stay in a compact set, so a subsequence converges. The inverse of \eqref{eq:physical} extends continuously to $r=0$. So in the limit we get a real zero of $G$ at which one of $|h|,|z|$ is $1$ and the other is at most $b<1/100$. This contradicts $\frac9{10}h^2\le|z|^2\le\frac{11}{10}h^2$ in Proposition~\ref{prop:quadrics}(1).

Suppose now that $n=m=0$. Then in the limit the clocks are $h=1$ and $z=e_*$, so the limit point lies on one of the 12 ovals. By \eqref{eq:observations}, on an oval with indices $d,e$,
\[
 t=1-c_d+O(r)\ge1-c_2+O(r),\qquad W_1=c_{d+1}+O(r)\ge c_1+O(r),
\]
where $1-c_2>1/10$ and $c_1>1/10$ by \eqref{eq:digitbounds}.
By the same compactness argument, for small $r$, small strong rates and small errors, such a visit has
\begin{equation}\label{eq:zerozero}
 t_{\rm in}>\tfrac1{16}\qquad\text{and}\qquad v_{\rm out}>\tfrac1{16},
\end{equation}
where $t_{\rm in}=t$ is the scalar at the entrance of $P$ and $v_{\rm out}=W_1+O(\eps)$ is the scalar at the exit of $Q$. For every other visit we have $m\ge1$ by the first part, and the last step $Q$ gives $|v_{\rm out}|\le R/a+C\eps$. Consequently
\[
 v_{\rm out}\ge-\frac Ra-C\eps\qquad\text{at every mark}.
\]
Since $1+\zeta>0$, by \eqref{eq:M} the next visit begins with
\[
 t_{\rm in}\le r(1-\xi)+(1+\zeta)\Bigl(\frac Ra+C\eps\Bigr)+C\eps\le2r+\frac{2R}a+C\eps<\frac1{16} .
\]
Here we first fix $R$, then take $r$ small with $a=b/r$, so that $R/a=Rr/b$ is small, and finally take the errors small. This contradicts \eqref{eq:zerozero}. So no visit has $n=m=0$.

Starting at a marked position and cutting the periodic orbit at each mark, we get a nonempty cyclic list of visits $P^nSQ^mM_0$ with $n,m\ge1$, whose total length $\sum(n+m+2)$ is the period.
\end{proof}

\begin{remark}[No invariant measure of full support]\label{rem:volume}
The map $f$ preserves no finite measure of full support. In particular it preserves no smooth volume. Indeed, for the compact set $\mathbf D:=\cD\times S^{25}$ we have $f^{-1}(\mathbf D)\subset\intr\mathbf D$ by Lemma~\ref{lem:fold}(ii). The difference $\mathbf D\setminus f^{-1}(\mathbf D)$ contains a nonempty open set, and every finite invariant measure gives this difference the measure zero.
\end{remark}

\section{Uniform estimates for the saddle passages}\label{sec:passages}

In this section $g$ is a diffeomorphism which is $C^2$ close to $f$, and we study a long stay of an orbit of $g$ near one of the 2 saddles. We solve a boundary value problem by the method of Shilnikov \cite[\S2, Lemma~2.1]{Shilnikov}: we prescribe the stable coordinates at the end of the passage next to the mark, and the unstable coordinates at the end next to the switch. For maps in several dimensions the corresponding representation is called the cross form, see in particular \cite[Lemmas~6--8]{GST} for the local coordinates and the estimates. We derive the estimates which we need directly in $C^2$ regularity. Near $P$ time runs from the mark to the switch. Near $Q$ we reverse time, so that the same convention applies. The main results are the estimates \eqref{eq:maincross}--\eqref{eq:seconds} for a passage of any length, the estimates \eqref{eq:weakY}--\eqref{eq:weakt} for the 2 weak coordinates, the bound \eqref{eq:markhessian} for second derivatives at the mark, and the solved forms \eqref{eq:markimplicit}, \eqref{eq:fullswitch} of the 2 transitions. The bound \eqref{eq:markhessian} is what allows us to compose these maps at smaller and smaller scales in Section~\ref{sec:links}.

\subsection{The extended equations}\label{subsec:extended}
We use the forward map on the strip of $P$ and the inverse map on the strip of $Q$. In each of these 2 steps, and in the 2 transitions, we multiply the difference between $g$ and the formula of Section~\ref{subsec:formulas} by a fixed smooth cutoff function, which is equal to $1$ near the relevant set ($J_P$, $K_Q$, $J_S$ or $J_{M_0}$, with the bounded sets of the fiber and collars) and is supported where the formula holds. We extend this difference by zero and add it to the formula on the whole coordinate space. For $Q^{-1}$ we use the linear inverse on the target strip. By Section~\ref{sec:model}, after fixing the rates and shrinking the perturbation, the extended equations agree with $g$ at every step of the bounded periodic orbits under consideration. The 2 extended saddle steps are globally invertible, by contraction after applying their linear inverses. We need the agreement only on the indicated sets. In particular the extension of the step near $P$ does not have to agree with $g$ at the source of a switch. All cutoff functions are independent of the lengths of the passages.

We write $\eps$ for an upper bound of the $C^2$ norms of all the errors, including the inverse maps and the transformed remainders below. For fixed rates, $\eps$ tends to zero with the perturbation. Throughout we assume
\begin{equation}\label{eq:bunching}
 \lambda<\Lambda<b^2,\qquad\sigma<\Sigma<\min\bigl(a^{-2},b/a\bigr),
\end{equation}
where $\Lambda,\Sigma$ are 2 auxiliary bounds for the strong rates. All these inequalities are strict.

The same proof applies to a passage near $P$ and to a passage near $Q$ read in reverse time. We use the variables
\[
 X=(S,U),\qquad S=(Y,L),\qquad U=(t,Z),
\]
which are local to each passage. Before the changes of coordinates below, the blocks are
\begin{equation}\label{eq:blocks}
\begin{array}{c|cccc}
 &Y&L&t&Z\\ \hline
 P\text{ forwards}&y&l&t&(z,W)\\
 Q\text{ backwards}&z&W&v&(y,l)
\end{array}
\end{equation}
Thus $S$ consists of the coordinates which are contracted in the direction of time of the passage, and $U$ of those which are expanded. The blocks $Y$ and $t$ are called \emph{weak}, the blocks $L$ and $Z$ \emph{strong}. A passage of length $n$ has the points $X_0,\dots,X_n$. So $S_0$ is read at the mark and $U_n$ at the switch, and for $Q$ the index counts steps backwards from the mark.

\subsection{Straightened coordinates}
We first bring the perturbed saddle to a normal form in which 5 invariant manifolds are linear subspaces.

\begin{lemma}[Linear part]\label{lem:linearpart}
For fixed rates and small $\eps$ there is an affine change of coordinates, close to the identity, in which the fixed point of the extended step is the origin and its derivative there is block diagonal, with the blocks
\[
 -\beta O,\qquad D_L,\qquad -A,\qquad D_Z
\]
on $Y,L,t,Z$. Here $O$ is orthogonal, $\beta$ is close to $b$, $A$ is close to $a$, $\|D_L\|<\Lambda$ and $\|D_Z^{-1}\|<\Sigma$. For the scalar clock $O=1$, and for the plane clock $O$ is a rotation close to $-R_{-\theta}$. These data depend continuously on the map, and for $g=f$ the change of coordinates is the identity.
\end{lemma}

\begin{proof}
The fixed point near the origin is given by the implicit function theorem. The derivative of the unperturbed step has the 4 invariant blocks of \eqref{eq:blocks}, whose spectra are separated by \eqref{eq:bunching}. So the perturbed derivative has nearby invariant subspaces, and we project fixed bases to them. For the plane clock, the 2 simple nonreal eigenvalues remain nonreal, since $\theta\notin\pi\Z$, and the real and the imaginary part of an eigenvector give a nearby basis in which the block is a multiple of a rotation. We normalize the eigenvector continuously near the unperturbed one.
\end{proof}

The values of $\beta$ and of $A$ at the 2 saddles may differ after perturbation. We write $\beta_P,\beta_Q,A_P,A_Q$ when we need to distinguish them. By the strict inequalities in \eqref{eq:bunching} we have, for both passages,
\begin{equation}\label{eq:bunching2}
 \Lambda<\beta^2,\qquad A^2\Sigma<1,\qquad A\Sigma<\beta .
\end{equation}
On the plane clock we use the Euclidean norm, in which $O$ has norm $1$. If errors are measured in the maximum norm, we pass to the Euclidean norm, sum the errors using the isometry, and return. By $\|z\|_\infty\le|z|\le\sqrt2\|z\|_\infty$ this costs one factor which is independent of the length of the passage.

After the affine change of Lemma~\ref{lem:linearpart} we apply a second cutoff to the difference between the extended step and its linear part. It is equal to $1$ on larger boxes which contain all relevant points and their images. For fixed rates the remainders are then globally small in $C^2$ and vanish to first order at the origin. We fix these extensions and the coordinates below once for each saddle. So the transition maps of Section~\ref{subsec:transitions} and their derivatives are the same for all visits.

The next lemma is the standard graph transform, with the care which is needed for exactly 2 derivatives. We solve a boundary value problem for finite orbit segments, with constants which do not depend on their length, and then we let the length tend to infinity. For other proofs, and for the relation between the spectral gap and the smoothness of the invariant graph, compare \cite[\S3.3]{Chaperon}.

\begin{lemma}[Invariant graphs]\label{lem:graphs}
Consider a homeomorphism of a product of 2 finite dimensional normed spaces of the form
\[
 (x,w)\longmapsto\bigl(\mathsf Ax+f_1(x,w),\ \mathsf Bw+f_2(x,w)\bigr),
\]
where $\mathsf A,\mathsf B$ are linear, $\mathsf B$ is invertible, and the remainder $f=(f_1,f_2)$ vanishes to first order at the origin and has globally small first and second derivatives. Let $s>\|\mathsf A\|$ with $\|\mathsf B^{-1}\|\max(s,s^2)<1$. Then the points whose forward orbits grow at most like $s^i$ form an invariant graph $w=\varphi(x)$ over the whole $x$ space. The function $\varphi$ is $C^2$, it vanishes to first order at the origin, and its first and second derivatives are globally small. The graph depends continuously on the map in the $C^2$ topology on compact sets.
\end{lemma}

\begin{proof}
Let $\eps$ be a bound for the first and the second derivatives of $f$, and put $s':=\max(s,s^2)$. The constants $C$ below do not depend on the length $N$.

\emph{Finite orbit segments.} Let $N\ge1$. For a given $x_0$ we look for an orbit segment $X_i=(x_i,w_i)$, $0\le i\le N$, which starts at this $x_0$ and ends with $w_N=0$. This means
\begin{equation}\label{eq:graphtransform}
 x_{i+1}=\mathsf Ax_i+f_1(X_i),\qquad w_i=\mathsf B^{-1}\bigl(w_{i+1}-f_2(X_i)\bigr)\qquad(0\le i<N).
\end{equation}
For a weight $\varrho\in\{s,s'\}$ we use the norm $\|X\|_\varrho:=\max_{0\le i\le N}\varrho^{-i}|X_i|$. The right sides of \eqref{eq:graphtransform} define a map of the set of all sequences with the given $x_0$ and with $w_N=0$ into itself. Its Lipschitz constant in this norm is at most
\[
 \max\Bigl(\frac{\|\mathsf A\|}\varrho,\ \varrho\,\|\mathsf B^{-1}\|\Bigr)+C\eps<1 .
\]
So there is exactly one such orbit segment $X$. It is a $C^2$ function of $x_0$ by the implicit function theorem, and it is zero for $x_0=0$.

Write $D$ for derivatives in $x_0$. We differentiate \eqref{eq:graphtransform} once and twice. The first variation $DX$ satisfies the linearized equations with $Dx_0=I$ and $Dw_N=0$. The second variation $D^2X$ satisfies the same linear equations with $D^2x_0=0$ and $D^2w_N=0$, and with an additional term which comes from $D^2f(X_i)[DX_i,DX_i]$. By the contraction with the weight $s$ we get $\|DX_i\|\le Cs^i$. So the additional term is at most $C\eps s^{2i}\le C\eps(s')^i$, and we use the contraction with the weight $s'$. In sum
\begin{equation}\label{eq:graphbounds}
 |X_i|\le Cs^i|x_0|,\qquad\|DX_i\|\le Cs^i,\qquad\|D^2X_i\|\le C\eps(s')^i\qquad(0\le i\le N).
\end{equation}
Put $\varphi_N(x_0):=w_0$. By \eqref{eq:graphbounds} we have $\|D^2\varphi_N\|\le C\eps$. For the first derivative we compare $DX$ with the sequence $(\mathsf A^i,0)_{0\le i\le N}$. In the linearized equations this sequence has a residual of norm at most $C\eps$ in the weight $s$. Hence $\|DX_i-(\mathsf A^i,0)\|\le C\eps s^i$, and for $i=0$ we get $\|D\varphi_N\|\le C\eps$. At $x_0=0$ we have $X=0$ and $Df(0)=0$, so the residual vanishes, and $\varphi_N(0)=0$, $D\varphi_N(0)=0$.

\emph{The limit $N\to\infty$.} Let $x_0^N\to x_0$ be any convergent sequence of initial points, and consider the orbit segments of length $N$ and their 2 variations at $x_0^N$. By \eqref{eq:graphbounds} and a diagonal argument, a subsequence converges at every fixed index $i$. The limits satisfy \eqref{eq:graphtransform} and the equations for the 2 variations for all $i\ge0$, with the bounds \eqref{eq:graphbounds}. By the same contractions, now in the norms $\sup_{i\ge0}s^{-i}|X_i|$ and $\sup_{i\ge0}(s')^{-i}|X_i|$, these infinite systems have only one solution with such bounds. So the limits depend only on $x_0$, and the whole sequences converge. Since the sequence $x_0^N\to x_0$ was arbitrary, the functions $\varphi_N$, $D\varphi_N$ and $D^2\varphi_N$ converge uniformly on compact sets. Hence $\varphi:=\lim_N\varphi_N$ is a $C^2$ function, it vanishes to first order at the origin, and its first and second derivatives are at most $C\eps$.

\emph{The graph.} An orbit $(X_i)_{i\ge0}$ with $|X_i|\le Cs^i$ for some constant $C$ satisfies \eqref{eq:graphtransform} for all $i\ge0$. So it is the limit found above, and $w_0=\varphi(x_0)$. Conversely, the limit orbit has this growth. Thus the graph of $\varphi$ consists exactly of the points whose forward orbits grow at most like $s^i$. This condition is preserved if we shift an orbit or add one preimage in front of it. Hence the graph is invariant in both directions. Finally, the same compactness argument applies to the infinite orbits of a sequence of maps which converges in $C^2$ on compact sets, with common strict margins, where the linear parts $\mathsf A,\mathsf B$ may vary as well. This gives the continuous dependence on the map.
\end{proof}

\begin{lemma}[The 5 invariant planes]\label{lem:planes}
For fixed rates and small $\eps$ there is a $C^2$ change of coordinates, tangent to the identity at the origin and globally $C^2$ close to it, after which the following 5 subspaces are invariant under the extended step:
\begin{equation}\label{eq:planes}
 \{U=0\},\qquad\{S=0\},\qquad\{Z=0\},\qquad\{L=0\},\qquad\{S=0,\ t=0\}.
\end{equation}
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:graphs} 5 times, with the following weights. For a graph in backward time we use the inverse step, which also has a small $C^2$ remainder for fixed rates.
\[
\begin{array}{llll}
 \text{graph}&\text{time}&\text{weight}&\text{written as}\\ \hline
 \text{stable}&\text{forwards}&\beta<s<1&U=\varphi(S)\\
 \text{unstable}&\text{backwards}&A^{-1}<s<1&S=\psi(U)\\
 \text{without }Z&\text{forwards}&A<s<\Sigma^{-1/2}&Z=\zeta_0(S,t)\\
 \text{without }L&\text{backwards}&\beta^{-1}<s<\Lambda^{-1/2}&L=\ell(Y,U)\\
 \text{fast unstable}&\text{backwards}&\Sigma<s<A^{-1}
\end{array}
\]
Such weights exist by \eqref{eq:bunching2}. In the third and the fourth row the squares of the weights are needed. In the last row the complementary block contains the weak scalar $t$, so $\|\mathsf B^{-1}\|=A$. The growth conditions show that the stable graph is contained in the graph without $Z$, the unstable graph in the graph without $L$, and the fast unstable graph in the unstable graph. Hence
\begin{equation}\label{eq:graphidentities}
 \psi_L(U)=\ell(\psi_Y(U),U),\qquad\varphi_Z(S)=\zeta_0(S,\varphi_t(S)),
\end{equation}
where the indices denote the components of $\psi=(\psi_Y,\psi_L)$ and $\varphi=(\varphi_t,\varphi_Z)$.

We make the simultaneous change of coordinates
\[
 (Y,L,t,Z)\longmapsto\bigl(Y-\psi_Y(U),\ L-\ell(Y,U),\ t-\varphi_t(S),\ Z-\zeta_0(S,t)\bigr).
\]
All subtracted terms have small first and second derivatives, so this is a global $C^2$ diffeomorphism by contraction. By the first identity in \eqref{eq:graphidentities}, the first 2 new coordinates vanish exactly on the unstable graph. By the second identity, the last 2 new coordinates vanish exactly on the stable graph. The graphs without $L$ and without $Z$ become $\{L=0\}$ and $\{Z=0\}$. So the first 4 subspaces in \eqref{eq:planes} are invariant.

In the new subspace $\{S=0\}$ the fast unstable graph has the form $t=\chi(Z)$. Indeed its projection to the new coordinate $Z$, as a function of the old $Z$, is the identity plus a map with small Lipschitz constant, hence a global diffeomorphism. The function $\chi$ vanishes to first order at zero. We subtract $\chi(Z)$ from $t$ everywhere. This preserves the first 4 subspaces and makes $\{S=0,\ t=0\}$ invariant.

Both changes of coordinates are tangent to the identity at the origin and $C^2$ close to it on fixed boxes. Globally their derivatives and those of their inverses are close to the identity, and their second derivatives are small. Each invariant subspace is mapped onto itself, since the restriction of the step is a small Lipschitz perturbation of an invertible linear map.
\end{proof}

From now on we use the coordinates of Lemma~\ref{lem:planes} at both saddles, and we include the factors which come from the fixed linear blocks in $\eps$. The actual bounded orbits lie in the fixed boxes of Section~\ref{sec:model}, while the larger sets on which the equations were extended may depend on the rates.

\subsection{A passage of length \texorpdfstring{$n$}{n}}
We prescribe the stable entrance $S_0$ and the unstable exit $U_n$ in fixed bounded boxes. Write $D$ for the derivative with respect to these boundary data.

\begin{proposition}[Passages]\label{prop:passage}
For every $n\ge0$ and all boundary data $(S_0,U_n)$ in the boxes there is a unique orbit segment $X_0,\dots,X_n$ of the extended step with these data. Uniformly in $n$,
\begin{align}
 |S_i|+\|DS_i\|&\le C\beta^i,& |U_i|+\|DU_i\|&\le CA^{i-n},\label{eq:maincross}\\
 |L_i|+\|DL_i\|&\le C\Lambda^i,& |Z_i|+\|DZ_i\|&\le C\Sigma^{n-i},\label{eq:fastcross}\\
 \sum_{i=0}^n\bigl(|X_i|+\|DX_i\|\bigr)&\le C,& \sum_{i=0}^n\|D^2X_i\|&\le C\eps .\label{eq:seconds}
\end{align}
Moreover, for the derivative with respect to $U_n$ alone,
\begin{equation}\label{eq:mixed}
 \|D_{U_n}S_i\|\le C\eps\beta^i\sum_{j<i}A^{j-n},\qquad\|D_{U_n}X_i\|\le CA^{i-n}.
\end{equation}
The constants are uniform as the strong rates decrease, for fixed $b$, $a$ and boxes, if $\eps$ is taken small after the rates so that the ratios $\eps/\Lambda$, $\eps/\Sigma$ are bounded.
\end{proposition}

\begin{proof}
Write the steps as
\[
 S_{i+1}=B_sS_i+f_s(X_i),\qquad U_i=B_u^{-1}\bigl(U_{i+1}-f_u(X_i)\bigr),
\]
where $B_s,B_u$ are the linear blocks. The remainders vanish to first order at the origin and have globally small first and second derivatives. With the 2 prescribed boundary terms, these equations are a contraction in the norm $\sum_i(|S_i|+|U_i|)$, with the Lipschitz constant $\max(\beta,1/A)+C\eps<1$, independently of $n$. This gives the solution. The inverse of the linearized fixed point equation is bounded in this norm. We apply it first to each basis vector of the boundary space and then to each pair of basis vectors. The forcing term of the second variation is bounded in the sum norm by $C\eps$ times the product of the norms of the 2 first variations. Since the dimension of the boundary space is fixed, we get \eqref{eq:seconds}.

Now let $V$ be one of the blocks $S,L,U,Z$, and let $\alpha_V$ be $\beta,\Lambda,A^{-1},\Sigma$, respectively. For $V=S,L$ we use the forward step, and for $V=U,Z$ the inverse step. By the invariance of the subspaces \eqref{eq:planes}, the remainder in the equation for $V$ vanishes on $\{V=0\}$, and so does its derivative in the complementary variables. Since the second derivatives are at most $C\eps$, we have
\begin{align*}
 |V_{\rm next}|&\le(\alpha_V+C\eps|X_i|)\,|V_i|,\\
 \|DV_{\rm next}\|&\le(\alpha_V+C\eps|X_i|)\,\|DV_i\|+C\eps|V_i|\,\|DX_i\| ,
\end{align*}
where $i$ is the index of the point to which the step is applied. Adding the 2 inequalities, we get for $\mathsf q_i:=|V_i|+\|DV_i\|$
\[
 \mathsf q_{\rm next}\le\Bigl(\alpha_V+C\eps\bigl(|X_i|+\|DX_i\|\bigr)\Bigr)\mathsf q_i .
\]
Here $\mathsf q$ is bounded at the end of the passage where $V$ is prescribed. After division by $\alpha_V$ in each step, the product of the factors is at most
\begin{equation}\label{eq:factors}
 \exp\Bigl(\frac{C\eps}{\alpha_V}\sum_i\bigl(|X_i|+\|DX_i\|\bigr)\Bigr)\le C
\end{equation}
by \eqref{eq:seconds}. This proves \eqref{eq:maincross} and \eqref{eq:fastcross}.

When only $U_n$ varies, the derivative of $S_0$ is zero. Since $f_s(0,U)=0$, we have $\|D_Uf_s(X_j)\|\le C\eps|S_j|$. The homogeneous part of the variation of $S$ has the factors $B_s+D_Sf_s(X_j)$. As in \eqref{eq:factors}, their products from $j+1$ to $i-1$ have norm at most $C\beta^{i-1-j}$. By variation of constants,
\[
 \|D_{U_n}S_i\|\le C\eps\sum_{j<i}\beta^{i-1-j}\cdot\beta^j\cdot A^{j-n} .
\]
Since $\beta$ is bounded away from zero for fixed $b$, this is the first bound in \eqref{eq:mixed}. The second bound follows from $\sum_{j<i}A^{j-n}\le A^{i-n}/(A-1)$ and \eqref{eq:maincross}.
\end{proof}

\subsection{The 2 weak coordinates}
The weak coordinates carry the clocks and the scalar which is observed. We need their values with relative errors which are uniform in $n$.

\begin{proposition}[Weak coordinates]\label{prop:weak}
Prescribe $t_n=(-\beta)^n\tau_n$ with $\tau_n$ bounded. Then, as functions of the boundary parameters $(S_0,\tau_n,Z_n)$,
\begin{align}
 (-\beta)^{-n}O^{-n}Y_n&=Y_0+O_{C^1}(\eps),\label{eq:weakY}\\
 A^n\beta^{-n}t_0&=\tau_n+O_{C^1}(\eps).\label{eq:weakt}
\end{align}
The estimate \eqref{eq:weakY} also holds for arbitrary bounded $t_n$, in the boundary data $(S_0,t_n,Z_n)$. Moreover, without any restriction on $t_n$,
\begin{equation}\label{eq:weaktvalue}
 (-A)^nt_0=t_n+O(\eps)\bigl(|t_n|+\beta^n\bigr).
\end{equation}
\end{proposition}

\begin{proof}
The remainder in the equation for $Y$ vanishes on $\{S=0\}$. So its value and its first derivatives in the boundary data are bounded by $C\eps\beta^i(|X_i|+\|DX_i\|)$, by \eqref{eq:maincross}. Iterating and using \eqref{eq:seconds}, we get \eqref{eq:weakY}.

For $t$ we write the step as
\[
 t_{i+1}=-At_i+f_t(S_i,t_i,Z_i).
\]
Since $\{U=0\}$ and $\{S=0,\ t=0\}$ are invariant, $f_t(S,0,Z)$ vanishes for $Z=0$ and for $S=0$. Hence
\begin{equation}\label{eq:ftbounds}
 |f_t(S,0,Z)|\le C\eps|S||Z|,\qquad|\partial_Sf_t(S,0,Z)|\le C\eps|Z|,\qquad|\partial_Zf_t(S,0,Z)|\le C\eps|S| .
\end{equation}
Integrating $\partial_tf_t$ along a segment, we write $f_t(S,t,Z)=f_t(S,0,Z)+t\,a(X)$, where $a(X)=O(\eps|X|)$ and the first derivatives of $a$ are $O(\eps)$. Put
\[
 g_j:=f_t(S_j,0,Z_j),\qquad a_j:=a(X_j),\qquad P_i:=\prod_{j<i}\Bigl(1-\frac{a_j}A\Bigr)^{-1}\qquad(0\le i\le n).
\]
By \eqref{eq:seconds} we have $\sum_j\|a_j\|_{C^1}\le C\eps$, so $P_i=1+O_{C^1}(\eps)$ uniformly in $i\le n$. The step now reads $t_{j+1}=(-A+a_j)t_j+g_j$, that is
\[
 t_j=(-A)^{-1}\Bigl(1-\frac{a_j}A\Bigr)^{-1}(t_{j+1}-g_j).
\]
We apply this for $j=0,1,\dots,n-1$, one after the other, and get the exact identity
\begin{equation}\label{eq:tidentity}
 (-A)^nt_0=P_nt_n-\sum_{j=0}^{n-1}(-A)^{n-1-j}P_{j+1}g_j .
\end{equation}
By \eqref{eq:ftbounds}, \eqref{eq:maincross} and \eqref{eq:fastcross} we have $\|g_j\|_{C^1}\le C\eps\beta^j\Sigma^{n-j}$ in the boundary data $(S_0,t_n,Z_n)$. Since $A\Sigma<\beta$ by \eqref{eq:bunching2}, it follows that
\[
 \sum_{j=0}^{n-1}A^{n-1-j}\beta^j\Sigma^{n-j}=\frac{\beta^n}A\sum_{i=1}^n\Bigl(\frac{A\Sigma}\beta\Bigr)^i\le C\beta^n .
\]
So the sum in \eqref{eq:tidentity} is $O_{C^1}(\eps\beta^n)$, and this gives \eqref{eq:weaktvalue}. Substituting $t_n=(-\beta)^n\tau_n$ and dividing by $(-\beta)^n$, we get \eqref{eq:weakt}.
\end{proof}

We will use second derivatives on smaller boxes of boundary data. For $0<\gamma_s\le\gamma_u\le1$ take
\[
 S_0=\bar S+\gamma_s\,\mathbf s,\qquad U_n=\bar U+\gamma_u\,\mathbf u,
\]
and write $\partial$ for differentiation in the bounded variables $(\mathbf s,\mathbf u)$. By \eqref{eq:maincross}, \eqref{eq:seconds} and \eqref{eq:mixed},
\begin{equation}\label{eq:smallbox}
 \|\partial X_i\|\le C\bigl(\gamma_s+\gamma_uA^{i-n}\bigr),\qquad\sum_i\|\partial^2X_i\|\le C\eps\gamma_u^2 .
\end{equation}

\begin{lemma}[Second derivatives at the mark]\label{lem:markhessian}
With this notation,
\begin{equation}\label{eq:markhessian}
 \|\partial^2U_0\|\le C\eps\bigl(\gamma_s^2+\gamma_u^2A^{-n}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We have $\partial^2U_n=0$. Differentiating the unstable equation twice gives
\[
 \bigl(B_u+D_Uf_u(X_i)\bigr)\partial^2U_i=\partial^2U_{i+1}-D_Sf_u(X_i)\,\partial^2S_i-D^2f_u(X_i)[\partial X_i,\partial X_i].
\]
The products of the inverses of the operators on the left, back to the index $0$, have norm at most $CA^{-i-1}$, by \eqref{eq:factors}. Since $f_u(S,0)=0$, we have $\|D_Sf_u(X_i)\|\le C\eps|U_i|\le C\eps A^{i-n}$. For the last term we use \eqref{eq:smallbox} and
\[
 \bigl(\gamma_s+\gamma_uA^{i-n}\bigr)^2\le2\gamma_s^2+2\gamma_u^2A^{2(i-n)} .
\]
Consequently
\[
 \|\partial^2U_0\|\le C\eps\Bigl(A^{-n}\sum_i\|\partial^2S_i\|+\sum_{i=0}^{n-1}A^{-i-1}\bigl(\gamma_s^2+\gamma_u^2A^{2(i-n)}\bigr)\Bigr).
\]
The first sum is at most $C\eps\gamma_u^2$ by \eqref{eq:smallbox}. The 2 parts of the second sum are bounded by $\gamma_s^2/(A-1)$ and $\gamma_u^2A^{-n-1}/(A-1)$, respectively. This gives \eqref{eq:markhessian}.
\end{proof}

Thus a small box for the stable entrance controls the second derivative at the mark, even after the weak scalar at the mark is rescaled.

\subsection{The 2 transitions}\label{subsec:transitions}
We use the superscripts $P$ and $Q$ for the 2 passages of a visit, and we always read $Q$ backwards. Then both passages start at a mark and end at the switch.

\emph{The mark.} The mark joins the index $0$ of a passage near $Q$ to the index $0$ of the next passage near $P$. We write it in the solved form
\begin{equation}\label{eq:markimplicit}
 \bigl(S_0^Q,\ t_0^P,\ S_0^P\bigr)=\cM\bigl(v,\ Z_0^Q,\ Z_0^P\bigr),\qquad v:=v_0^Q .
\end{equation}
For $g=f$, by \eqref{eq:M} and \eqref{eq:blocks} the 3 components of $\cM$ are
\begin{equation}\label{eq:marknominal}
 \bigl(e_*+\sigma z_0^P,\ \lambda W_0^P\bigr),\qquad r(1-\xi)-(1+\zeta)v,\qquad\bigl(1+\sigma y_0^Q,\ \lambda l_0^Q\bigr).
\end{equation}
For $g$ close to $f$ the solved form exists and is $C^2$ close to \eqref{eq:marknominal} on fixed bounded boxes, by contraction about the affine solution and implicit differentiation. It does not depend on the 2 lengths.

\emph{The switch.} The switch joins the index $n$ of the passage near $P$ to the index $m$ of the passage near $Q$. Put
\[
 \fa:=\bigl(Y_n^P,\ Y_m^Q,\ t_n^P,\ v_m^Q,\ \widetilde W_n^P\bigr),\qquad\fl:=L_n^P ,
\]
where $\widetilde W_n^P$ consists of the components $2,\dots,12$ of $W$ at the end of the passage near $P$. So $\fa$ has $1+2+1+1+11=16$ components. We use the equations of the switch for $Y_m^Q$ and $v_m^Q$ to solve for $z_n^P$ and $W_{1,n}^P$. For $g=f$ the corresponding diagonal blocks are $A_0$ and $1$, by \eqref{eq:S}. In particular the scalar $v$ on the side of $Q$ is used as a coordinate also for the perturbed map. The other components of the image of the switch are then given by substitution. The equations which remain are
\begin{equation}\label{eq:fullswitch}
 L_m^Q=\cH(\fa,\fl),\qquad\cG(\fa):=\cH(\fa,0),
\end{equation}
and we denote the other solved functions by
\begin{equation}\label{eq:auxswitch}
 \bigl((Z_n^P)_{\rm rest},\ Z_m^Q\bigr)=\cP(\fa,\fl).
\end{equation}
Here $(Z_n^P)_{\rm rest}=(z_n^P,W_{1,n}^P)$ are the 3 components of $Z_n^P$ other than $\widetilde W_n^P$. For $g=f$ we have
\begin{equation}\label{eq:switchnominal}
 \cP=\Bigl(\bigl(16e_*+A_0Y_m^Q,\ v_m^Q\bigr),\ \bigl(-6-Y_n^P,\ (t_n^P,\widetilde W_n^P)\bigr)\Bigr),\qquad\cH=\Gph(\fa)-\fl ,
\end{equation}
with $v_m^Q$ in the place of $W_1$ in $\Gph$. So in this case $\cP$ is affine and $\cG=\Gph$.

For both transitions we compose the equations for the eliminated variables with the inverse of their linear block for $g=f$. On slightly larger boxes the resulting fixed point map has derivative of norm less than $1/2$ for small perturbations, and its displacement at the unperturbed solution tends to zero uniformly. This gives the solved forms on the required boxes, and their $C^2$ convergence to \eqref{eq:marknominal} and \eqref{eq:switchnominal} by implicit differentiation. All derivatives of order at most 2 of the unperturbed solved functions are bounded on fixed boxes, independently of small strong rates. The size of the allowed perturbation may depend on the rates. Thus $\cP$ and $\cH$ are $C^2$ functions on bounded boxes, and
\begin{equation}\label{eq:cGclose}
 \|\cG-\Gph\|_{C^2}\le C\eps .
\end{equation}

If $S_g$ denotes the switch of $g$ in the original charts, and $\Theta_{P,g},\Theta_{Q,g}$ are the changes to the coordinates of Lemma~\ref{lem:planes}, then the switch which is solved here is $\Theta_{Q,g}\circ S_g\circ\Theta_{P,g}^{-1}$. In Section~\ref{sec:switch} we take the affine part of $\cG$ only after this change of coordinates and the elimination \eqref{eq:fullswitch}.

\begin{lemma}[The equation at the switch]\label{lem:gate}
For every visit $P^nSQ^mM_0$ of a bounded periodic orbit of $g$,
\begin{equation}\label{eq:gate}
 |\cG(\fa)|\le C\bigl(\Lambda^n+\Lambda^m\bigr).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:fullswitch} we have $\cG(\fa)=L_m^Q+\cH(\fa,0)-\cH(\fa,\fl)$. The derivative of $\cH$ in $\fl$ is bounded, and \eqref{eq:fastcross} applied to both passages gives $|L_m^Q|\le C\Lambda^m$ and $|\fl|=|L_n^P|\le C\Lambda^n$.
\end{proof}

In the definition of $\cG$, putting $\fl=0$ restricts only the arguments of the solved function. All perturbations of the switch are kept. In particular the function $\cG$ in \eqref{eq:gate}, and in the Taylor expansion of Section~\ref{sec:links}, is the same for every visit and every pair of lengths.

\section{Composition of links with free boundary data}\label{sec:links}

A link records the part of an orbit between 2 retained visits. The 2 ends of this part communicate through the stable and the unstable coordinates. If we discarded these coordinates at an early stage, the scalar recursion would become an approximation whose error could depend on the total number of marks. For the elimination of intermediate coordinates in planar affine-like maps, see Palis and Yoccoz \cite[Appendix~A.1]{PY}. Li and Turaev \cite[\S3]{LT} compose 2 saddle passages and 2 transitions in cross form near a heterodimensional cycle. Here we keep both outer ends free through every composition of 4 links.

The main results of this section are Lemma~\ref{lem:cell}, which solves one passage on a prescribed regular branch, and Proposition~\ref{prop:round}, which joins 4 links and 3 passages into a link of the next level. The scalar comparison at each step uses the exact scalar functions of the preceding step. In Section~\ref{sec:exclusion} we prove that a cyclic list of visits must use the prescribed branches.

\subsection{Scales}
Let $\beta:=\beta_P$ and $\widehat\beta:=\beta_Q$ be the moduli of the 2 clocks of $g$ in Lemma~\ref{lem:linearpart}, and let $A_P,A_Q$ be the 2 expansion rates of the weak scalar. Put
\[
 p:=\frac\beta{A_P},\qquad q:=\frac\beta{A_Q},\qquad h_k:=(-\beta)^k,\qquad r=\frac ba .
\]
For $g=f$ we have $p=q=r$. The signed scale $h_k$ is used on both sides of the switch. Both scalar multipliers $-\beta$ and $-A$ are negative, so their quotients are positive. We work at levels $k\ge1$ at which $(\widehat\beta/\beta)^k$ is bounded above and below by fixed positive constants. This ratio and the rotation of the plane clock enter the equations of the switch. Throughout this section
\begin{equation}\label{eq:scales}
 0<b\le10^{-5},\qquad0<r<b^2,\qquad d_0:=12r,\qquad\delta:=\frac r{512},
\end{equation}
and $\beta,\widehat\beta\in[b/2,2b]$, $p,q\in[r/2,2r]$. Then
\[
 6q\le d_0<\min(\beta,\widehat\beta),\qquad256\,\delta\le p .
\]
Since $d_0^2=144r^2$ and $\beta\max(p,q)\le4br$, we also have
\begin{equation}\label{eq:scaleorder}
 \max\{d_0^2,\ \beta p,\ \beta q\}<\delta<\min\{p,q\}.
\end{equation}
The left inequality controls the second derivatives of the passages. The bounds $6q\le d_0$ and $256\delta\le p$ will control the stable outputs and the dependence on the 2 free ends, when we compose links.

\subsection{Links and cells}\label{subsec:linkdata}
A link of level $1$ is a mark. A link of level $k+1$ consists of 4 links of level $k$, joined by 3 passages $P^kSQ^k$. In a link, the data with the superscript $Q$ refer to the end of the passage on its left, and the data with the superscript $P$ to the start of the passage on its right. We use the boundary coordinates of \eqref{eq:markimplicit}, with the following scales at level $k$. The inputs of a link are
\begin{equation}\label{eq:linkin}
 v_0^Q=q^ky,\qquad Z_0^Q=\delta^k\mathbf s,\qquad Z_0^P=\delta^k\mathbf u,
\end{equation}
and its outputs are
\begin{equation}\label{eq:linkout}
 t_0^P=p^k\bigl(1-F(y,\mathbf s,\mathbf u)\bigr),\qquad S_0^Q=a_k+\eta d_0^k\,\sL(y,\mathbf s,\mathbf u),\qquad S_0^P=b_k+\eta d_0^k\,\sR(y,\mathbf s,\mathbf u).
\end{equation}
Here $y$ ranges in an interval contained in $[-2,2]$, the variables $\mathbf s,\mathbf u$ range in closed unit balls, and $\eta>0$ is a small number which is chosen after the scalar rates. Thus the stable outputs at level $k$ vary in balls of radius of order $\eta d_0^k$. We call $F$ the \emph{scalar function} of the link, $\sL,\sR$ its \emph{stable outputs}, and $\mathbf s,\mathbf u$ its \emph{free ends}. Write
\[
 F^0(y):=F(y,0,0).
\]
The centers $a_k,b_k$ are the values of the stable outputs at the midpoint of the interval of $y$, with $\mathbf s=\mathbf u=0$. So $\sL$ and $\sR$ vanish there. The functions and the centers may differ from interval to interval. The centers stay close to $(e_*,0)$ and $(1,0)$, respectively. For actual visits with $n,m\ge k$ the free ends have size at most $C(\Sigma/\delta)^k$ by \eqref{eq:fastcross}. We always choose $\Sigma/\delta$ small. Since $k\ge1$, one choice makes them small at every level.

\emph{The first link.} For a mark, \eqref{eq:markimplicit} and \eqref{eq:marknominal} show that $F$ is arbitrarily close in $C^2$ to
\begin{equation}\label{eq:firstlink}
 1-\frac rp(1-\xi)+\frac qp(1+\zeta)\,y ,
\end{equation}
which is $y+\xi+\zeta y$ for $g=f$. For $g=f$ the stable centers are exactly $(e_*,0)$ and $(1,0)$, and the linear parts of $\sL,\sR$ have norms at most $\max(\sigma,\lambda)\delta/(\eta d_0)$. Thus for fixed $r$ and $\eta$ the functions $\sL,\sR$ are arbitrarily small in $C^2$, and the centers are arbitrarily close to these values, if we first take the strong rates small and then the perturbation small.

\emph{Cells.} For a passage $P^kSQ^k$ between 2 links we exchange the roles of inputs and outputs. The inputs are
\[
 t_0^P=p^k(1-x),\qquad S_0^P=b_k+\eta d_0^k\,\sR_*,\qquad S_0^Q=a_k+\eta d_0^k\,\sL_*,
\]
where $\sR_*,\sL_*$ range in balls of radius 8. The outputs on a chosen branch are a function
\begin{equation}\label{eq:cell}
 (y,\mathbf s,\mathbf u)=\cC(x,\sR_*,\sL_*),\qquad y=\frac{v_0^Q}{q^k},\quad\mathbf s=\frac{Z_0^Q}{\delta^k},\quad\mathbf u=\frac{Z_0^P}{\delta^k}.
\end{equation}
We call $\cC$ a \emph{cell}. So a link sends the exit scalar $y$ of one visit to the entrance scalar $x$ of the next visit, and a cell sends $x$ to $y$.

\emph{The comparison system.} We now specify the scalar comparison function $f(x)$ of a cell. From now on the letter $f$ with a scalar argument denotes such a function, and not the diffeomorphism of Theorem~\ref{thm:main}. We use the coordinates $\fa$ of \eqref{eq:fullswitch} and write the components of a vector in these coordinates with the indices $Y^P,Y^Q,t,v,\widetilde W$. Let $o$ be a small constant vector whose 2 clock components vanish, and put $\fa=o+h_k\Xi$. The comparison system is
\begin{equation}\label{eq:comparison}
\begin{aligned}
 \Xi_{Y^P}&=1,\qquad\Xi_{Y^Q}=\Bigl(\frac{\widehat\beta}\beta\Bigr)^kO_Q^ke_*,\qquad\Xi_t=1-x-\frac{o_t}{h_k},\\
 0&=h_k^{-2}\cG(o)+h_k^{-1}D\cG(o)\Xi+\Gph(\Xi).
\end{aligned}
\end{equation}
As in \eqref{eq:fullswitch}, the component $v$ takes the place of $W_1$ in $\Gph$. On a selected branch we solve the second line for $(\Xi_v,\Xi_{\widetilde W})$ and put
\[
 f(x):=\frac{o_v}{h_k}+\Xi_v .
\]
For $g=f$ we take $o=0$. The choice of $o$ for a perturbed map is made in Section~\ref{sec:switch}.

\begin{lemma}[Cells]\label{lem:cell}
Suppose that \eqref{eq:comparison} has a regular branch over a compact interval of $x$, with uniform bounds, on slightly larger boxes, for the scaled solutions, for the inverses of the Jacobians, for the coefficients $h_k^{-2}\cG(o)$ and $h_k^{-1}D\cG(o)$, and for $o_t/h_k$, $o_v/h_k$. Then for every prescribed $\eps_c>0$ the cell exists on this branch and
\[
 \|\cC-(f,0,0)\|_{C^2}\le\eps_c ,
\]
uniformly in the levels $k\ge1$ under consideration. Here the scalar rates range over fixed small neighborhoods and the bounds just listed are fixed. We first take $\eta$ and the errors of the centers $a_k,b_k$ small, then we decrease the bounds $\Lambda,\Sigma$, then we take the strong rates below these bounds, and finally we shrink the neighborhood of $f$. The solution is unique in a neighborhood of the comparison branch which is uniform in $k$ for fixed $r$.
\end{lemma}

\begin{proof}
For fixed $(x,\sR_*,\sL_*)$ the unknowns are $\fa$ and $\fp:=((Z_k^P)_{\rm rest},Z_k^Q)$. Both have $16$ components. They determine the 2 unstable exits $U_k^P,U_k^Q$. Together with the stable entrances, Proposition~\ref{prop:passage} then gives the 2 passages, in particular the strong tail $\fl=L_k^P$. We write a superscript ``calc'' for quantities computed in this way. The equations are
\begin{equation}\label{eq:cellequations}
\begin{aligned}
 Y_k^P&=(Y_k^P)^{\rm calc},& Y_k^Q&=(Y_k^Q)^{\rm calc},& (t_0^P)^{\rm calc}&=p^k(1-x),\\
 \fp&=\cP(\fa,\fl),& (L_k^Q)^{\rm calc}&=\cH(\fa,\fl).
\end{aligned}
\end{equation}
We use the scaled unknowns $\Xi=(\fa-o)/h_k$ and $(\fp-\cP(o,0))/h_k$. We divide the 2 clock equations and the equation for $\fp$ by $h_k$, the equation for $t$ by $p^k$, and the last 12 equations by $h_k^2$. The comparison is \eqref{eq:comparison}, followed by the assignment of $(\fp-\cP(o,0))/h_k$ by the linear part of \eqref{eq:switchnominal} applied to $\Xi$. We compare the 2 systems in $C^2$, in the scaled unknowns and inputs.

\emph{The clocks and the weak scalars.} The stable entrances vary on scales at most $d_0^k$, and the unstable exits on the scale $|h_k|$. By \eqref{eq:weakY} and \eqref{eq:weakt} the clocks and the weak scalars are $C^1$ close to their comparison values. For instance, for the passage near $Q$ put $\varrho_k:=(\widehat\beta/\beta)^k$. The terminal parameter in \eqref{eq:weakt} is $v_k^Q/(-\widehat\beta)^k=\varrho_k^{-1}(o_v/h_k+\Xi_v)$, so
\[
 \frac{v_0^Q}{q^k}=\varrho_k\Bigl(\frac{v_k^Q}{(-\widehat\beta)^k}+O_{C^1}(\eps)\Bigr)=\frac{o_v}{h_k}+\Xi_v+O_{C^1}(\eps).
\]
Here we used $q^k=\beta^k/A_Q^k$, and that $\varrho_k$ and $\varrho_k^{-1}$ are bounded. This step does not compare $p^k$ with $q^k$.

\emph{Second derivatives.} Write $\partial$ for differentiation in the scaled data. By \eqref{eq:smallbox}, on either side $\|\partial^2S_k\|\le C\eps h_k^2$. By \eqref{eq:markhessian} with $\gamma_s=d_0^k$ and $\gamma_u=|h_k|$, and by \eqref{eq:scaleorder},
\[
 \|\partial^2U_0\|\le C\eps\bigl(d_0^{2k}+h_k^2A^{-k}\bigr)\le C\eps\,\delta^k,\qquad A=A_P\text{ or }A_Q .
\]
Thus the second derivatives remain small after the division of the clocks by $h_k$, of the weak scalars by $p^k,q^k$, and of the strong outputs by $\delta^k$. For $k\ge1$ the $C^1$ norms of $Z_0^P/\delta^k$ and $Z_0^Q/\delta^k$ are at most $C(\Sigma/\delta)^k$ by \eqref{eq:fastcross}.

\emph{The switch.} With $\fl=0$, Taylor's formula and \eqref{eq:cGclose} give
\[
 \frac{\cG(o+h_k\Xi)}{h_k^2}=\frac{\cG(o)}{h_k^2}+\frac{D\cG(o)\Xi}{h_k}+\Gph(\Xi)+O_{C^2}(\eps).
\]
In the same way $(\cP(o+h_k\Xi,0)-\cP(o,0))/h_k$ is $C^2$ close to the linear part of \eqref{eq:switchnominal} applied to $\Xi$. For $k\ge1$ the omitted strong tails satisfy
\[
 |L_k|\le C\Lambda^k,\qquad\|\partial L_k\|\le C|h_k|\Lambda^k,\qquad\|\partial^2L_k\|\le C\eps h_k^2 .
\]
Restoring them costs $O((\Lambda/\beta^2)^k+\eps)$ in $C^2$, even after the division by $h_k^2$. Indeed the unperturbed functions are affine in the tails with constant coefficients. For the remainders, which are small in $C^2$, the differences of the values and of the first derivatives are $O(\eps\Lambda^k)$, and each second derivative of a composed remainder is already $O(\eps h_k^2)$ by the chain rule. We bound the 2 composed Hessians separately, since a bound of their difference by a multiple of the size of the tail would require more regularity.

\emph{The implicit step.} Denote the scaled unknowns by $\mathbf w=(\Xi,(\fp-\cP(o,0))/h_k)$, the inputs by $\mathbf z=(x,\sR_*,\sL_*)$, the normalized equations \eqref{eq:cellequations} by $\Pi(\mathbf w,\mathbf z)=0$, and the comparison equations by $\Pi^0(\mathbf w,\mathbf z)=0$. Denote the 3 outputs \eqref{eq:cell}, as functions of $(\mathbf w,\mathbf z)$, by $\Omega$, with the comparison $\Omega^0=(o_v/h_k+\Xi_v,0,0)$. On a bounded neighborhood of the comparison branch, the estimates above give
\begin{equation}\label{eq:defect}
 \|\Pi-\Pi^0\|_{C^2}+\|\Omega-\Omega^0\|_{C^2}\le C\Bigl(\eta+e_k+\Bigl(\frac\Lambda{\beta^2}\Bigr)^k+\Bigl(\frac\Sigma\delta\Bigr)^k\Bigr)+C_{\rm rates}\,\eps ,
\end{equation}
where $e_k:=|a_k-(e_*,0)|+|b_k-(1,0)|$ for the 2 centers which are used by this cell. The terms $\eta+e_k$ come from the entrances of the clocks. The constant $C$ is bounded as the strong rates decrease, for fixed scalar rates and boxes, and $C_{\rm rates}$ may depend on all rates.

Let $\omega_0$ be a bound for the left side of \eqref{eq:defect}, and let $\mathsf N\ge1$ be a bound for $\|(\Pi^0_{\mathbf w})^{-1}\|$ along the comparison solution $\mathbf w^0(\mathbf z)$. On the ball of radius $c/\mathsf N$ about $\mathbf w^0$, the map
\[
 \mathbf w\longmapsto\mathbf w-\Pi^0_{\mathbf w}(\mathbf w^0,\mathbf z)^{-1}\,\Pi(\mathbf w,\mathbf z)
\]
has Lipschitz constant at most $1/2$ if $c$ is small and $\omega_0\le c'/\mathsf N^2$. Its displacement at the center is at most $\mathsf N\omega_0$. So for small $c'$ it maps the ball into itself, and we get a unique solution $\mathbf w(\mathbf z)$ in the ball. The solutions on overlapping neighborhoods of parameters agree by uniqueness. With $D$ denoting derivatives in $\mathbf z$, we claim that
\begin{equation}\label{eq:implicitloss}
 |\mathbf w-\mathbf w^0|\le2\mathsf N\omega_0,\qquad\|D\mathbf w-D\mathbf w^0\|\le C\mathsf N^3\omega_0,\qquad\|D^2\mathbf w-D^2\mathbf w^0\|\le C\mathsf N^5\omega_0 .
\end{equation}
The first bound follows from the contraction. The Jacobians $\Pi_{\mathbf w}$ and $\Pi^0_{\mathbf w}$ at the 2 solutions differ by $O(\mathsf N\omega_0)$, so their inverses differ by $O(\mathsf N^3\omega_0)$, and the first derivatives of both solutions are $O(\mathsf N)$. This gives the second bound. For the third bound we use
\[
 D^2\mathbf w=-\Pi_{\mathbf w}^{-1}\,D^2\Pi\bigl[(D\mathbf w,I),(D\mathbf w,I)\bigr].
\]
The Hessian of $\Pi^0$ is constant, so the Hessians of $\Pi$ and $\Pi^0$ at the 2 solutions differ by at most $\omega_0$. Subtracting the 2 formulas proves \eqref{eq:implicitloss}. Since $\Omega^0$ is affine, the error of the outputs in $C^2$ is also at most $C\mathsf N^5\omega_0$. By \eqref{eq:defect} we can make it smaller than $\eps_c$ by the choices in the order of the lemma.
\end{proof}

\begin{lemma}[The size of the uniqueness ball]\label{lem:ballsize}
On fixed small arcs of the ovals through the contacts $(E,H)=(c_e,0)$ we can take $\mathsf N=C/r$ in the proof of Lemma~\ref{lem:cell}, and at a prescribed scalar input $x$ the solution of the cell is unique in a ball of radius $c_{\rm loc}r$ in the scaled unknowns, for a fixed $c_{\rm loc}>0$. This holds for $g=f$, and also when the coefficients $h_k^{-2}\cG(o)$, $h_k^{-1}D\cG(o)$ and the errors of the clocks are $O(r^{9/4})$.
\end{lemma}

\begin{proof}
We replace the scalar equation $\Xi_t=1-x-o_t/h_k$ by the condition that $E=X_1/\ell_d$ is fixed, in the lift of $\Xi$ under the inverse of \eqref{eq:physical}. Here $d$ is the first index of the oval. On the unperturbed arc, after the assignment of the clocks, the remaining Jacobian is $G_U$ restricted to the kernel of $d_UE$, followed by the assignments of the auxiliary variables. This restriction is invertible, since $G_U$ has rank 12 and the tangent of the arc has a nonzero component in $E$. The bound for the inverse is uniform on compact subarcs, for all unit directions $z$ and all small $r$, since the map \eqref{eq:physical} and its inverse stay bounded. The same holds on small fixed neighborhoods of the arcs when the coefficients and the errors of the clocks are $O(r^{9/4})$. In the parametrization by $E$ the comparison solution and its first derivative then change by $O(r^{9/4})$.

By \eqref{eq:observations} the scalar input as a function of $E$ is $x=1-o_t/h_k-\Xi_t$, with the derivative
\begin{equation}\label{eq:slopeE}
 (1-r)r\ell_d+O(r^{9/4})\ge\frac r2 .
\end{equation}
For an arbitrary inhomogeneous linearized system we first solve with $dE=0$, and then add a multiple of the tangent to satisfy the scalar equation. Only this last operation costs a factor $C/r$. This gives $\mathsf N=C/r$ and the radius $c_{\rm loc}r$.
\end{proof}

\subsection{Composition and the 2 free ends}\label{subsec:composition}
A round consists of 4 links of level $k$ and the 3 cells between them. We use the indices $0,1,2,3$ for the links, whose functions may be different restrictions, and $0,1,2$ for the cells. Link $i$ has the input $(y_i,\mathbf s_i,\mathbf u_i)$ and the scalar output $x_i$. In the formulas below $F_i,\sL_i,\sR_i$ without an argument mean the values at $(y_i,\mathbf s_i,\mathbf u_i)$. The exact matching equations are
\begin{equation}\label{eq:round}
 x_i=F_i,\qquad(y_{i+1},\mathbf s_{i+1},\mathbf u_i)=\cC_i\bigl(x_i,\sR_i,\sL_{i+1}\bigr),\qquad0\le i\le2 .
\end{equation}
We prescribe the 3 boundary data
\begin{equation}\label{eq:roundboundary}
 y_0=q\,y,\qquad\mathbf s_0=\delta\,\mathbf s,\qquad\mathbf u_3=\delta\,\mathbf u .
\end{equation}
By \eqref{eq:linkin}--\eqref{eq:linkout} at the 2 ends, these are the inputs $(y,\mathbf s,\mathbf u)$ of a link of level $k+1$, with the scalar function
\begin{equation}\label{eq:newlink}
 F_{\rm new}(y,\mathbf s,\mathbf u):=1-p^{-1}(1-F_3),
\end{equation}
and its stable outputs are $\sL_0$ and $\sR_3$, centered again and normalized at the new level. The scalar comparison is defined by the recursion
\begin{equation}\label{eq:transfer}
 \bar y_0=q\,y,\qquad\bar x_i=F_i^0(\bar y_i),\qquad\bar y_{i+1}=f_i(\bar x_i),\qquad\cT(y):=1-p^{-1}\bigl(1-F_3^0(\bar y_3)\bigr).
\end{equation}
It uses the actual scalar functions $F_i^0$ of the preceding level and the comparison functions $f_i$ of the cells. It can be defined on each interval of $y$ separately.

\begin{proposition}[Rounds]\label{prop:round}
Fix compact regular boxes as in Lemma~\ref{lem:cell}, with its uniform bounds. Assume that the scalar comparison \eqref{eq:transfer} has uniform interior margins in every domain which is used by the composition, on slightly larger intervals of $y$. Assume that the values of the old scalar functions stay in bounded sets, and that on these intervals
\begin{equation}\label{eq:slopes}
 |(F_i^0)'|\le\frac54,\qquad|f_i'|\le\frac54 .
\end{equation}
For fixed $r$ assume positive lower bounds, independent of the level, for the margins and for the lengths of the intervals, and a uniform $C^2$ bound for the regular branches, which may depend on $r$. Fix $b$ as in \eqref{eq:scales} and take $r$ sufficiently small. Choose the accuracy of the centers, the number $\eta$, the strong rates and the neighborhood of $f$ as in Section~\ref{subsec:tolerances}. Then, starting with the mark, the following holds at every round for which these hypotheses hold.
\begin{enumerate}
\item[(i)] The equations \eqref{eq:round} with \eqref{eq:roundboundary} have a solution which is a $C^2$ function of $(y,\mathbf s,\mathbf u)$. Every solution on the specified branches in the indicated boxes is given by it. The map from $(y,\mathbf s,\mathbf u)$ to any of the triples $(y_i,\mathbf s_i,\mathbf u_i)$ has Lipschitz constant at most $6q$.
\item[(ii)] For fixed $r$, the differences $F_{\rm new}-\cT$ and $F_{\rm new}-F_{\rm new}^0$ can be made smaller than $r^{10}$ in $C^1$, or smaller than any prescribed positive number, uniformly in the free ends. The intermediate scalar arguments can be made arbitrarily close to those of \eqref{eq:transfer}.
\item[(iii)] Let $K_F$ be a bound for $\|D^2F_i\|$ and $K_s$ a bound for $\|D^2\sL_i\|,\|D^2\sR_i\|$ on the old boxes, and let $K_f$ be a bound for $|f_i''|$ at the arguments of the solved and of the comparison chains. If the cells have errors at most $\eps_c$ in Lemma~\ref{lem:cell}, then
\begin{equation}\label{eq:roundhessian}
 \|D^2F_{\rm new}\|\le C\,\frac{q^2}p\,\bigl(K_F+K_f+\eps_c(1+K_s)\bigr),
\end{equation}
where $C$ is independent of $r$ and of the number of rounds. The functions $F,\sL,\sR$ have first and second derivatives which are bounded uniformly in the level, for fixed $r$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use maximum norms on lists of blocks, and we maintain the bounds
\begin{equation}\label{eq:maintained}
 \|D\sL_i\|,\ \|D\sR_i\|\le1,\qquad K_F,\ K_s\le K_{\rm H},\qquad E_{\rm end}:=\max_i\|D_{\mathbf s,\mathbf u}F_i\|\le\varepsilon_{\rm end}.
\end{equation}
For fixed $r$ we choose $K_{\rm H}$ larger than $1$ and larger than the $C^2$ bounds on the full regular arcs, and we may choose $\varepsilon_{\rm end}$ arbitrarily small. For the mark, \eqref{eq:maintained} holds by Section~\ref{subsec:linkdata}. Since $\sL_i,\sR_i$ vanish at the centers, \eqref{eq:maintained} keeps them in the balls of radius 8. Moreover $\|F_i-F_i^0\|_\infty\le CE_{\rm end}$, and smallness in the supremum norm implies smallness in $C^1$ by the estimate
\begin{equation}\label{eq:onesided}
 |g'|\le\frac{2\|g\|_\infty}\varsigma+\frac{\varsigma\|g''\|_\infty}2
\end{equation}
for a $C^2$ function $g$ on an interval of length at least $2\varsigma$. We first take $\varsigma$ small, and then the supremum small.

\emph{Existence and uniqueness.} Put $\mathbf z:=(y_0,\mathbf s_0,\mathbf u_3)$ and $\mathbf w_i:=(y_{i+1},\mathbf s_{i+1},\mathbf u_i)$ for $0\le i\le2$, and write \eqref{eq:round} as $\mathbf w=\Psi(\mathbf w,\mathbf z)$. For 2 admissible chains let $D:=\max(\|\Delta\mathbf w\|_\infty,\|\Delta\mathbf z\|)$. Then the full input of each old link changes by at most $D$. We make the $C^1$ distances of the $F_i$ from their scalar parts $F_i^0$ at most $1/256$, and we take $\eps_c\le1/256$. By \eqref{eq:slopes},
\begin{equation}\label{eq:rowbound}
\begin{aligned}
 |\Delta x_i|&\le\tfrac54|\Delta y_i|+\tfrac1{256}D,\\
 |\Delta\Psi_i|&\le\tfrac54|\Delta x_i|+2\eps_cD\le\tfrac{25}{16}|\Delta y_i|+\tfrac1{64}D .
\end{aligned}
\end{equation}
Here we used $|\Delta x_i|\le2D$, and that $\sR_i,\sL_{i+1}$ change by at most $D$. We apply each estimate on its own interval or product of balls. The common domain of the composition does not have to be convex.

Suppose first $\Delta\mathbf z=0$. Then $\Delta y_0=0$, and for $i\ge1$ the number $\Delta y_i$ is a component of $\Delta\mathbf w_{i-1}$. In the norm $\|\mathbf w\|_*:=\max_{0\le i\le2}2^{-i}|\mathbf w_i|$ we have $\|\mathbf w\|_\infty\le4\|\mathbf w\|_*$, so by \eqref{eq:rowbound} the map $\Psi(\cdot,\mathbf z)$ has Lipschitz constant at most
\[
 \frac{25}{32}+\frac4{64}<\frac78 .
\]
The comparison chain \eqref{eq:transfer}, with zero internal free ends and the prescribed external ones, has residual $O(E_{\rm end}+\eps_c)$ in these equations, since the only differences are $F_i-F_i^0$ and the errors of the cells. We choose a radius in the norm $\|\cdot\|_*$ which is small compared with the uniform margins, so that the ball of this radius about the comparison chain stays inside all the boxes of arguments. If the residual is less than $1/8$ of this radius, the contraction maps the ball into itself. The estimate for 2 chains also applies to any other solution in the boxes, also outside this ball. This gives existence, uniqueness, $\|(I-\Psi_{\mathbf w})^{-1}\|_\infty\le32$, and
\begin{equation}\label{eq:chainerror}
 \max_i\bigl(|y_i-\bar y_i|+|x_i-\bar x_i|\bigr)\le C\bigl(E_{\rm end}+\eps_c\bigr).
\end{equation}

\emph{The Lipschitz constant.} For 2 solutions with different boundary data we iterate \eqref{eq:rowbound} 3 times. This gives
\[
 \|\Delta\mathbf w\|_\infty\le\Bigl(\frac{25}{16}\Bigr)^3\|\Delta\mathbf z\|+\frac1{64}\Bigl(1+\frac{25}{16}+\Bigl(\frac{25}{16}\Bigr)^2\Bigr)D\le4\|\Delta\mathbf z\|+\frac D8 .
\]
Hence $D\le6\|\Delta\mathbf z\|$. By \eqref{eq:roundboundary} the boundary data are scaled by $q,\delta,\delta$ with $\delta<q$. So each of the maps to the triples has Lipschitz constant at most $6q$. This proves (i).

\emph{Second derivatives.} The following estimates are evaluated on the solution. Each row of $\Psi$ uses only 2 adjacent triples, and the second derivatives of $\sL_i,\sR_i$ enter with coefficients of size at most $\eps_c$. Thus
\[
 \|D\Psi\|\le C,\qquad\|D^2\Psi\|\le C\bigl(K_F+K_f+\eps_c(1+K_s)\bigr).
\]
Differentiating $\mathbf w=\Psi(\mathbf w,\mathbf z)$ in $\mathbf z$ gives
\[
 (I-\Psi_{\mathbf w})D\mathbf w=\Psi_{\mathbf z},\qquad(I-\Psi_{\mathbf w})D^2\mathbf w=D^2\Psi\bigl[(D\mathbf w,I),(D\mathbf w,I)\bigr].
\]
Consequently $\|D\mathbf w\|\le C$ and $\|D^2\mathbf w\|\le C(K_F+K_f+\eps_c(1+K_s))$. The same bounds hold for $F_3$ after substitution. Scaling $\mathbf z$ by $(q,\delta,\delta)$ and using \eqref{eq:newlink}, we get \eqref{eq:roundhessian}.

\emph{The stable outputs.} The new stable outputs are $\sL_0$ and $\sR_3$, minus their values at the new designated point, divided by $d_0$. By (i) and the bounds above, their first and second derivatives are at most
\[
 \frac{6q}{d_0}\le1\qquad\text{and}\qquad C\,\frac{q^2}{d_0}\bigl(K_F+K_s+K_f+\eps_c\bigr),
\]
respectively. Take $\eps_c\le1$ and $K_{\rm H}\ge1+\sup_i\|f_i''\|_\infty$ on the full boxes. Since
\[
 \frac{q^2}p\le8r\qquad\text{and}\qquad\frac{q^2}{d_0}\le\frac r3 ,
\]
both new Hessian bounds are at most $CrK_{\rm H}\le K_{\rm H}/2$ for small $r$. This choice of $r$ does not depend on the size of $K_{\rm H}$. So the first 2 bounds in \eqref{eq:maintained} hold at the new level. The centers change by at most $C\eta d_0^k$ in each round. For the left center we follow the leftmost link at each step, and for the right center the rightmost one. Thus the distance of each center from the center at level $1$ is at most $C\eta d_0/(1-d_0)$.

\emph{The free ends.} Finally we vary only $\mathbf s,\mathbf u$, so that $\Delta y_0=0$ and $\|\Delta\mathbf z\|=\delta\|(\Delta\mathbf s,\Delta\mathbf u)\|$. Write $e:=\varepsilon_{\rm end}$ and take $\eps_c\le e$. Using $D\le6\|\Delta\mathbf z\|$ and the bound $5/4+1/256<13/10$ for the scalar derivative, we get
\begin{align*}
 |\Delta x_i|&\le\tfrac{13}{10}|\Delta y_i|+6e\|\Delta\mathbf z\|,\\
 |\Delta y_{i+1}|&\le\tfrac54|\Delta x_i|+12\eps_c\|\Delta\mathbf z\|\le2|\Delta y_i|+20e\|\Delta\mathbf z\| .
\end{align*}
Hence $|\Delta y_1|\le20e\|\Delta\mathbf z\|$, $|\Delta y_2|\le60e\|\Delta\mathbf z\|$, $|\Delta y_3|\le140e\|\Delta\mathbf z\|$, and the first inequality, which includes the direct dependence on $\mathbf u_3$, gives $|\Delta x_3|\le188e\|\Delta\mathbf z\|$. It follows that
\[
 \|D_{\mathbf s,\mathbf u}F_{\rm new}\|\le\frac{188\,\delta}p\,e\le e ,
\]
since $256\delta\le p$. This is the third bound in \eqref{eq:maintained} at the new level.

\emph{The comparison.} By \eqref{eq:chainerror} and \eqref{eq:newlink}, $\|F_{\rm new}-\cT\|_\infty\le C(E_{\rm end}+\eps_c)/p$. The comparison $\cT$ has a bounded second derivative for fixed $r$, by the same calculation as above. We apply \eqref{eq:onesided} in the variable $y$. The derivatives of $F_{\rm new}$ in the 2 free ends are already bounded by $\varepsilon_{\rm end}$, and $\cT$ does not depend on them. This gives both $C^1$ comparisons in (ii), uniformly in the number of rounds.
\end{proof}

\subsection{One choice of uniform tolerances}\label{subsec:tolerances}
For clarity we give one set of bounds for the 2 applications of Proposition~\ref{prop:round}, in Sections~\ref{sec:recurrence} and~\ref{sec:exclusion}. We fix small regular arcs in the coordinate $E$ on which the slope bound \eqref{eq:slopes} holds. In the interval coordinates of Section~\ref{subsec:tune}, the derivatives of the comparison branches of order at most 2 are bounded, by \eqref{eq:nominalpass} and \eqref{eq:regulararc}--\eqref{eq:jetsmooth} below. In the scalar coordinates the intervals have lengths comparable to $r$, and a fixed interior margin in the interval coordinates gives a margin of at least $cr$ in the scalar coordinates. On the full arcs the scalar Hessians are at most $C/r$, since the output is scaled by $r\ell_{d+1}$ and the input by $r\ell_d$. For $M_1$ fixed sufficiently large we may therefore use
\begin{equation}\label{eq:tolerances}
 K_{\rm H}=\frac{M_1}r,\qquad\varepsilon_{\rm end}=r^{28},\qquad\eps_c=r^{32},\qquad\omega_0\le r^{40}.
\end{equation}
These exponents are only convenient choices. By Lemma~\ref{lem:ballsize} and \eqref{eq:implicitloss}, the solution of a cell with $\mathsf N=C/r$ costs at most $Cr^{-5}\omega_0\le Cr^{35}$ in $C^2$, which is below $\eps_c$. The residual fits in a ball whose radius is a small multiple of $r$. The intermediate scalar errors in \eqref{eq:chainerror} are $O(r^{28})$, and after the division by $p$ the error of the value is $O(r^{27})$. Using $\varsigma=r^{13}$ in \eqref{eq:onesided} we get an error of at most $C(r^{14}+r^{12})$ in the scalar derivative, which is below $r^{10}$ for small $r$. The same estimate applies to $F_i-F_i^0$.

The numbers are chosen in the following order. For the given $r$ we fix the boxes, the margins and $K_{\rm H}$ uniformly over the regular arcs and all directions of the plane clock, and we take $\varepsilon_{\rm end}$ and $\eps_c$ as in \eqref{eq:tolerances}. To arrange the last bound in \eqref{eq:tolerances}, we choose $\eta\le1$ so small that its own contribution and the total change $C\eta d_0/(1-d_0)$ of the centers are covered in \eqref{eq:defect}. Then we choose $\Lambda,\Sigma$ so that the 2 ratios in \eqref{eq:defect} are small enough already at $k=1$, using $\beta\ge b/2$. Next we make the strong rates small for the first centers and for the normalized first link, with $\eta$ now fixed. Finally we make the perturbation small, including the term $C_{\rm rates}\eps$. The bounds for the stable derivatives and for the centers propagate by the induction in the proof of Proposition~\ref{prop:round}. Thus no choice depends on the largest level which is used.

\section{Recurrence from finite orbit segments}\label{sec:recurrence}

In this section we work only with the unperturbed map $f$. So $p=q=r$, both clocks have the modulus $b$, the coordinates of Lemma~\ref{lem:planes} are the original ones, and $\cG=\Gph$. The direction of the plane clock varies with the depth, but the curves $(E,H)$ in Proposition~\ref{prop:quadrics} do not depend on this direction. The main goal in this section is to prove the following

\begin{proposition}\label{prop:recurrent}
For every sufficiently small $r$, and for suitable strong rates, there are parameters $(\xi,\zeta)$ of the mark and a compact set $\cK$ of marked positions as in Section~\ref{subsec:formulas}, such that $f$ has a recurrent point $x_*\in\cK$.
\end{proposition}

The proof has 3 steps. At a fixed level, the scalar functions of the 4 links are close to the same affine map $y\mapsto y+\xi_k+\zeta_ky$. From one level to the next the first coefficient is multiplied by a factor of order $1/r$ and the second one by the factor $4$, up to small errors. The mark for which they stay small at all levels is a zero of one continuous map, which is given by a convergent series (Proposition~\ref{prop:mark}). Then we unfold one link into an orbit segment of $f$, and we count its marked positions. Finally the following lemma gives the recurrent point. In Sections~\ref{subsec:tangent} and~\ref{subsec:exponents} we use the same orbit segments to compute Lyapunov exponents.

\begin{lemma}[Finite orbit segments]\label{lem:segments}
Let $T$ be a continuous map of a compact metric space $\mathfrak X$, let $\cK\subset\mathfrak X$ be compact and $\alpha_0>0$. Suppose that there are points $x_i\in\mathfrak X$ and integers $N_i\to\infty$ such that
\[
 \#\{0\le j<N_i:\ T^jx_i\in\cK\}\ge\alpha_0N_i\qquad\text{for all }i .
\]
Then every weak limit $\mu$ of the probability measures
\begin{equation}\label{eq:empirical}
 \mu_i:=\frac1{N_i}\sum_{j=0}^{N_i-1}\delta_{T^jx_i}
\end{equation}
is $T$-invariant and satisfies $\mu(\cK)\ge\alpha_0$. Moreover, $\cK$ contains a recurrent point of $T$.
\end{lemma}

Here a weak limit is the limit of a weakly convergent subsequence. The points $x_i$ do not have to be related to each other.

\begin{proof}
We use the averaging argument of Krylov and Bogolyubov with the varying initial measures $\delta_{x_i}$, as in \cite[Theorem~6.9]{Walters}. After passing to a subsequence, we may assume that $\mu_i$ converges weakly to $\mu$. For every continuous function $\phi$ on $\mathfrak X$,
\[
 \int\phi\circ T\,d\mu_i-\int\phi\,d\mu_i=\frac{\phi(T^{N_i}x_i)-\phi(x_i)}{N_i}\longrightarrow0 ,
\]
so $\mu$ is invariant. Since $\cK$ is closed, $\mu(\cK)\ge\limsup_i\mu_i(\cK)\ge\alpha_0$.

Since $\mathfrak X$ is compact, there is such a weak limit $\mu$. Let $\{V_n\}$ be a countable base of the topology of $\mathfrak X$. By the Poincar\'e recurrence theorem \cite[\S8]{P1890}, in the form of \cite[Chapter~1]{Walters}, for each $n$ the set $E_n$ of points of $V_n$ which do not return to $V_n$ infinitely many times has $\mu(E_n)=0$. Every point outside $\bigcup_nE_n$ is recurrent. Since $\mu(\cK)>0$, there is such a point in $\cK$.
\end{proof}

\subsection{The parameters at one level}\label{subsec:tune}
We use the intervals
\[
 c_j^r:=(1-r)c_j,\qquad\psi_j(w):=c_j^r+r\ell_jw,\qquad I_j:=\psi_j([-2,2]),\qquad I:=\bigcup_{j=0}^3I_j .
\]
These 4 intervals are disjoint for small $r$. We call $w$ the \emph{interval coordinate} on $I_j$. To have uniform margins, we impose the bounds below also on the larger intervals $\psi_j([-2.1,2.1])$. At level $k\ge1$, a link on $I_j$ sends the normalized exit scalar $y=v_0^Q/r^k$ to the next entrance scalar $x=1-t_0^P/r^k$, with free ends as in \eqref{eq:linkin}--\eqref{eq:linkout}. Denote by $F_k$ the scalar functions of the links of level $k$ on the 4 intervals, and by $F_k^0$ their restriction to zero free ends, which is a function on $I$. The first link is the mark, so by \eqref{eq:firstlink}
\[
 F_1^0(y)=y+\xi+\zeta y .
\]
Put
\[
 \mathsf d_k:=F_k^0-\mathrm{id},\qquad\mathbf m_k=(\xi_k,\zeta_k):=\bigl(\mathsf d_k(0),\mathsf d_k'(0)\bigr).
\]
So $\mathbf m_1=(\xi,\zeta)$. Put
\[
 \varrho:=r^{5/2},\qquad\cB:=[-1000\varrho,1000\varrho]\times[-100\varrho,100\varrho]\subset\R^2 ,
\]
and denote by $\|\cdot\|_\cB$ the norm on $\R^2$ with the closed unit ball $\cB$. The bounds which we maintain are
\begin{equation}\label{eq:tuningbox}
\begin{gathered}
 \mathbf m_k\in\cB,\qquad\|D^2F_k\|_\infty\le C_{\rm rec}r^2,\\
 \sup_{y\in I}\max\bigl\{|\mathsf d_k(y)-\xi_k-\zeta_ky|,\ |\mathsf d_k'(y)-\zeta_k|\bigr\}\le\varrho .
\end{gathered}
\end{equation}
The bound on the Hessian is on the full box of each link, including the 2 free ends. The last bound compares all 4 restrictions of $F_k^0$ with the same affine map. At level $1$, \eqref{eq:tuningbox} holds for all $\mathbf m_1\in\cB$. We put
\begin{equation}\label{eq:bigL}
 S_*:=\sum_{j=0}^3\ell_j^{-1},\qquad\mathbf L:=\diag\Bigl(\frac{S_*}r,\,4\Bigr).
\end{equation}

\begin{lemma}[One step of the tuning]\label{lem:tune}
Suppose that \eqref{eq:tuningbox} holds up to level $k$. For each $e\in\{0,1,2,3\}$ form the link of level $k+1$ on $I_e$ from the 4 links of level $k$, in the order $0,1,2,3$, and the 3 cells on the regular arcs with the indices $(d,e)$, $d=0,1,2$, between them. These links exist on the fixed boxes of Section~\ref{sec:links}. If $C_{\rm rec}$ is large and then $r$ is small, the second and the third bound in \eqref{eq:tuningbox} hold at level $k+1$, whether or not $\mathbf m_{k+1}\in\cB$. Moreover
\begin{equation}\label{eq:tunerecursion}
 \mathbf m_{k+1}=\mathbf L(\mathbf m_k+e_k),\qquad\|e_k\|_\cB\le\frac15 ,
\end{equation}
where $e_k$ is a continuous function of $\mathbf m_1$ on the set of those $\mathbf m_1\in\cB$ for which \eqref{eq:tuningbox} holds up to level $k$.
\end{lemma}

\begin{proof}
In the interval coordinate $w$ on $I_j$, the scalar function of link $j$ is $w\mapsto w+s_j(w)$ with
\[
 s_j(w):=\frac{\mathsf d_k(\psi_j(w))}{r\ell_j}=\alpha_j+\gamma_jw+O_{C^1}(r^3),\qquad\alpha_j:=\frac{\mathsf d_k(c_j^r)}{r\ell_j},\qquad\gamma_j:=\mathsf d_k'(c_j^r).
\]
Indeed $\|s_j''\|_\infty\le r\ell_jC_{\rm rec}r^2\le2C_{\rm rec}r^3$ by \eqref{eq:tuningbox}. Moreover, since $0\le c_j^r\le1$, \eqref{eq:tuningbox} gives
\begin{equation}\label{eq:alphagamma}
 |r\ell_j\alpha_j-\xi_k|\le|\zeta_k|+\varrho\le101\varrho,\qquad|\gamma_j-\zeta_k|\le\varrho .
\end{equation}
In particular $\alpha_j=O(r^{3/2})$ and $\gamma_j=O(\varrho)$.

By \eqref{eq:observations}, the comparison function of the cell from $d$ to $d+1$ sends $\psi_d(w)$ with $w=(1-r)E$ to $\psi_{d+1}(w')$ with $w'=(1-r)(E+H_d(E)/\ell_{d+1})$. So in the interval coordinates it is
\begin{equation}\label{eq:nominalpass}
 w\longmapsto w+\frac{1-r}{\ell_{d+1}}\,H_d\Bigl(\frac w{1-r}\Bigr).
\end{equation}
Since $\psi_0(w)=rw$ and $\psi_3(w)=1-r+rw$, the comparison \eqref{eq:transfer} with $p=q=r$ starts at $w=y$ and returns the final value of $w$.

We first locate the arguments. Let $y\in I_e$, also on the larger interval. Then $|y-c_e^r|\le2.1\,\ell_*r$. On $|w-c_e^r|\le4r$ the increment in \eqref{eq:nominalpass} and its first 2 derivatives are $O(r^4)$, $O(r^3)$ and $O(r^2)$, by \eqref{eq:quartic}. Since $s_j=O(r^{3/2})$ and there are only 4 links, all intermediate arguments of the comparison stay within $4r$ of $c_e^r$, with a margin of order $r$. In the original scalar coordinates the cell has the slope
\[
 \frac{\ell_{d+1}}{\ell_d}\bigl(1+O(r^3)\bigr)\le\frac54
\]
and second derivative $O(r)$ there, and $(F_k^0)'=1+O(\varrho)$. The first observation in \eqref{eq:observations} has the derivative $(1-r)r\ell_d$ in $E$, which gives regular boxes for fixed $r$. So the hypotheses of Proposition~\ref{prop:round} hold, with the tolerances \eqref{eq:tolerances}. By \eqref{eq:chainerror} the solved arguments are within $O(r^{27})$ of the comparison arguments in the interval coordinates, hence in the same range. Then \eqref{eq:roundhessian} with $q^2/p=r$ gives
\[
 \|D^2F_{k+1}\|\le Cr\bigl(C_{\rm rec}r^2+C'r+r^{10}\bigr)\le C_{\rm rec}r^2 ,
\]
if we choose $C_{\rm rec}\ge2CC'$ and then $r$ small.

Next we compose the affine approximations. The products $\alpha_i\gamma_j$ are $O(r^4)$, the increments of the cells are $O_{C^1}(r^3)$, and by Proposition~\ref{prop:round}(ii) the scalar function differs from the comparison by less than $r^{10}$ in $C^1$. Hence, on each of the 4 intervals $I_e$,
\[
 F_{k+1}^0(y)=y+\sum_{j=0}^3\alpha_j+y\sum_{j=0}^3\gamma_j+O_{C^1}(r^3),
\]
with the same coefficients on all 4 intervals. Since $r^3=o(\varrho)$, the third bound in \eqref{eq:tuningbox} holds at level $k+1$. By \eqref{eq:alphagamma},
\[
 \Bigl|\sum_j\alpha_j-\frac{S_*}r\xi_k\Bigr|\le\frac{101S_*\varrho}r,\qquad\Bigl|\sum_j\gamma_j-4\zeta_k\Bigr|\le4\varrho .
\]
Dividing by $S_*/r$ and by $4$, respectively, we get \eqref{eq:tunerecursion} with an error $e_k$ whose 2 components are at most $101\varrho+O(r^4)\le200\varrho$ and $\varrho+O(r^3)\le20\varrho$ in absolute value. So $\|e_k\|_\cB\le1/5$. The continuity at each finite level follows by induction from the implicit solutions on compact boxes with margins. We do not need any uniform continuity as the level tends to infinity.
\end{proof}

\subsection{One choice of the mark for all levels}

\begin{proposition}\label{prop:mark}
For $C_{\rm rec}$ large and $r$ small there is a pair $\mathbf m=(\xi,\zeta)\in\cB$ such that the bounds \eqref{eq:tuningbox} hold at every level $k\ge1$, with $\|\mathbf m_k\|_\cB\le4/15$. In particular, for this mark there are links of every level on each of the 4 intervals $I_e$.
\end{proposition}

\begin{proof}
For $k\ge1$ let $\cB_k$ be the set of all $\mathbf m\in\cB$ for which \eqref{eq:tuningbox} holds up to level $k$ if $\mathbf m_1=\mathbf m$. By Lemma~\ref{lem:tune},
\[
 \cB_1=\cB,\qquad\cB_{k+1}=\{\mathbf m\in\cB_k:\ \mathbf m_{k+1}\in\cB\} .
\]
Since $\mathbf m_{k+1}$ is a continuous function on $\cB_k$, all these sets are closed by induction. The error $e_k$ is a continuous function on $\cB_k$. By the Tietze extension theorem \cite[Theorem~35.1]{Munkres} in each coordinate, we extend it to a continuous function on $\cB$ with the same bound $\|e_k\|_\cB\le1/5$. If $\cB_k$ is empty, we put $e_k:=0$.

\emph{The zero of a series.} If we iterate \eqref{eq:tunerecursion} with the extended errors, starting with $\mathbf m_1=\mathbf m$, then
\begin{equation}\label{eq:markiterate}
 \mathbf L^{1-k}\mathbf m_k=\mathbf m+\sum_{j=1}^{k-1}\mathbf L^{1-j}e_j(\mathbf m).
\end{equation}
If the pairs $\mathbf m_k$ stay bounded, the left side tends to zero. So we look for a zero of the map
\[
 \mathbf m_\infty(\mathbf m):=\mathbf m+\sum_{j\ge1}\mathbf L^{1-j}e_j(\mathbf m),\qquad\mathbf m\in\cB .
\]
Since $S_*/r\ge4$, we have $\|\mathbf L^{-1}\|_\cB=1/4$. So the series converges uniformly on $\cB$, the map $\mathbf m_\infty$ is continuous, and
\[
 \|\mathbf m_\infty(\mathbf m)-\mathbf m\|_\cB\le\frac15\sum_{j\ge1}4^{1-j}=\frac4{15}<1 .
\]
Hence on the 2 opposite faces $\xi=\pm1000\varrho$ of $\cB$ the first component of $\mathbf m_\infty$ has opposite signs, and on the 2 faces $\zeta=\pm100\varrho$ the second component has opposite signs. By the Poincar\'e--Miranda theorem \cite[p.~66]{P1884}, see also \cite{Kulpa}, there is $\mathbf m\in\cB$ with $\mathbf m_\infty(\mathbf m)=0$. We fix this $\mathbf m$.

\emph{The bound at all levels.} Since $\mathbf m_\infty(\mathbf m)=0$, multiplying \eqref{eq:markiterate} by $\mathbf L^{k-1}$ gives
\[
 \mathbf m_k=-\sum_{j\ge k}\mathbf L^{k-j}e_j(\mathbf m),\qquad\|\mathbf m_k\|_\cB\le\frac15\sum_{j\ge k}4^{k-j}=\frac4{15}\qquad(k\ge1).
\]
It remains to show that the extensions were not used, that is, $\mathbf m\in\cB_k$ for all $k$. We argue by induction. This holds for $k=1$. If $\mathbf m\in\cB_k$, then $e_1(\mathbf m),\dots,e_k(\mathbf m)$ are the original errors, so $\mathbf m_{k+1}$ is the actual pair of level $k+1$. Since $\|\mathbf m_{k+1}\|_\cB\le4/15$, it lies in $\cB$, and $\mathbf m\in\cB_{k+1}$.
\end{proof}

From now on the mark is fixed as in Proposition~\ref{prop:mark}.

\subsection{Orbit segments with many marked positions}
Fix $n\ge0$. Take the link of level $n+2$ on the interval $I_1$ and any input $(y,\mathbf s,\mathbf u)$ in its domain. The choices for different $n$ do not have to be related. By Proposition~\ref{prop:round}(i), the matching equations \eqref{eq:round} give the inputs of its 4 links of level $n+1$ and of the 3 cells between them, each in its own domain. The scalar arguments have interval coordinates $c_e^r+O(r)$, and each free end is either scaled by $\delta$ or given by a small output of a cell. So we can continue down to level $1$. We consider the first link of level $n+1$, which contains $4^n$ marks, and the cell of depth $n+1$ which leads to the first mark of the second link of level $n+1$.

\begin{lemma}[Unfolding a link]\label{lem:unfold}
For large $R$ and all $n\ge0$, the points obtained in this way form an orbit segment of $f$. It starts at a marked position, it contains $4^n$ marked positions in its first
\[
 N_n=\frac{14\cdot4^n-2}3
\]
iterates, and all these marked positions lie in one compact set $\cK$ as in Section~\ref{subsec:formulas}, which does not depend on $n$.
\end{lemma}

\begin{proof}
\emph{The marks.} At a mark the free ends give $|y_Q|,|l_Q|,|z_P|,|W_P|\le\delta$, where the indices refer to the 2 sides of this mark. By \eqref{eq:marknominal} and \eqref{eq:linkin} the other coordinates satisfy
\[
 |v_Q|\le2r,\qquad z_Q=e_*+\sigma z_P,\qquad W_Q=\lambda W_P,\qquad y_P=1+\sigma y_Q,\qquad l_P=\lambda l_Q .
\]
So the marked positions lie in a compact set $\cK$ which is close to the segment $\{y=0,\ z=e_*,\ |v|\le2r,\ W=l=0\}$. Both base points have strict margins in their strips, and the inverse of the mark sends the base point in $P$ to the base point in $Q$. So $\cK$ is in the interior of the set where $M_0$ is applied, and the bounds in the fiber are strict for large $R$.

\emph{The passages.} Let $x,x'$ be 2 consecutive marked positions, separated by a passage of depth $j$. The equations of the links and cells give the exact equality
\[
 S\,P^j\,M_0(x)=Q^{-j}(x')
\]
for the extended maps of Section~\ref{subsec:extended}. We show that the extended maps agree with $f$ at each of these steps. At the switch we have $|y_P|\le2b^j$ and $|z_Q|\le2b^j$, and the strong coordinates $l_P$ and $W_Q$ have norms at most $\lambda^jR$. Since $W_Q=\Gph(y_P,z_Q,t,W)-l_P$, we get $|\Gph(y_P,z_Q,t,W)|\le2R$. By Lemma~\ref{lem:coercive}, $|(t,W)|\le C\sqrt R$, which is less than $R$ for large $R$. By \eqref{eq:S} the other coordinates at the switch satisfy $|z_P|<18$, $|y_Q|<8$ and $|(v,l)_Q|\le C\sqrt R<R$. All intermediate points lie in the same boxes, by contraction from the 2 ends. In particular $y_P$ and $y_Q$ lie in the interiors of $[-1,2]$ and $[-10,2]$, and the transverse bounds $|z_P|<32$, $|z_Q|<2$ are strict. At each step the 2 base points satisfy the affine formula of the table \eqref{eq:inversetable} in the strips. Hence they lie in the collars of the sets $J_T,K_T$. So the extended maps and $f$ agree at every step, and the points form an orbit segment of $f$.

\emph{The count.} Denote by $N_n$ the number of iterates from the first marked position up to, but not including, the first marked position of the second link. A passage of depth $j$ between 2 consecutive marked positions takes $2j+2$ iterates, namely the mark, $j$ steps near $P$, the switch and $j$ steps near $Q$. For $n=0$ there is one mark and one passage of depth $1$, so $N_0=4$. Now let $n\ge1$. The link of level $n+1$ consists of 4 links of level $n$, joined by 3 passages of depth $n$, and it is followed by a passage of depth $n+1$. So the segment for $n$ has the same structure as 4 copies of the segment for $n-1$, except that the last passage of the fourth copy has the depth $n+1$ in place of $n$. This adds one step near $P$ and one step near $Q$. Hence
\[
 N_n=4N_{n-1}+2\quad(n\ge1),\qquad N_n=\frac{14\cdot4^n-2}3\quad(n\ge0).
\]
The marked positions in these $N_n$ iterates are those of the $4^n$ marks of the first link.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:recurrent}]
By Lemma~\ref{lem:unfold}, for every $n\ge0$ there is an orbit segment of $f$ of length $N_n$ with at least
\[
 4^n=\frac{3\cdot4^n}{14\cdot4^n-2}\,N_n>\frac3{14}\,N_n
\]
points in $\cK$. We apply Lemma~\ref{lem:segments} to the homeomorphism $f$ of the compact manifold $S^3\times S^{25}$, with $\alpha_0=3/14$. It gives a recurrent point $x_*\in\cK$.
\end{proof}

We fix a neighborhood $\cO$ of $\cK$ as in Proposition~\ref{prop:filter}. It is an open neighborhood of $x_*$.

\subsection{Tangent vectors at the marks}\label{subsec:tangent}
The orbit segments of Lemma~\ref{lem:unfold} also determine the Lyapunov exponents of the measures which we get from them. In the rest of this section we prove the following

\begin{proposition}[Lyapunov exponents]\label{prop:exponents}
Let $\mu$ be a weak limit of the measures \eqref{eq:empirical} for $T=f$ and the orbit segments of Lemma~\ref{lem:unfold}. Let $\nu$ be an ergodic $f$-invariant probability measure with $\supp\nu\subset\supp\mu$ and $\nu(\cK)>0$. Then, counted with multiplicity, $\nu$ has 13 negative, 1 zero and 14 positive Lyapunov exponents.
\end{proposition}

The proof uses only the links of the map $f$, and not Theorem~\ref{thm:main}. We first explain the idea. At a mark there are 13 coordinates $(y,l)$ which are contracted in forward time, and 14 coordinates $(z,W)$ which are contracted in backward time. The remaining coordinate is the weak scalar. In a link we prescribe the contracted coordinates at the first mark and the expanded coordinates at the last mark. So if we vary only the scalar input, the tangent vectors along the link can neither grow at the rate of the expanded coordinates nor decay at the rate of the contracted coordinates. Their lengths are controlled by the derivatives of the scalar functions $F_k$, which are close to $1$ at all levels by \eqref{eq:tuningbox}.

As in the proof of Lemma~\ref{lem:unfold}, the indices $Q$ and $P$ refer to the 2 sides of a mark. By \eqref{eq:M} we have
\begin{equation}\label{eq:marksides}
\begin{gathered}
 y_P=1+\sigma y_Q,\qquad l_P=\lambda l_Q,\qquad t_P=r(1-\xi)-(1+\zeta)v_Q,\\
 z_Q=e_*+\sigma z_P,\qquad W_Q=\lambda W_P .
\end{gathered}
\end{equation}
So $(v_Q,y_Q,l_Q,z_P,W_P)$ are coordinates in a neighborhood of $\cK$. For $g=f$ the scales of the inputs of a mark in \eqref{eq:linkin} are $r,\delta,\delta$. We write a tangent vector at a marked position in these coordinates and with these scales as
\[
 \mathbf x=(\mathbf x_0,\mathbf x_-,\mathbf x_+)\in\R\times\R^{13}\times\R^{14},\qquad\mathbf x_0=\frac{dv_Q}r,\quad\mathbf x_-=\frac{(dy_Q,dl_Q)}\delta,\quad\mathbf x_+=\frac{(dz_P,dW_P)}\delta ,
\]
and we use the norm $\|\mathbf x\|:=\max\bigl(|\mathbf x_0|,\|\mathbf x_-\|,\|\mathbf x_+\|\bigr)$. We call $\mathbf x_0$ the \emph{scalar component} of $\mathbf x$.

\begin{lemma}[Tangent vectors along a passage]\label{lem:tangent}
Consider 2 consecutive marks in one of the links constructed above, joined by a passage of depth $k$. Let $\mathbf x$ be a tangent vector at the first mark, and let $\mathbf y$ be its image at the second mark under the derivative of $f^{2k+2}$. Put
\[
 \mathsf m:=\max\bigl(|\mathbf x_0|,\|\mathbf x_-\|,\|\mathbf y_+\|\bigr).
\]
If $r$ is small, there is a number $\mathsf c\in[1/2,2]$, which depends only on the passage, such that
\begin{equation}\label{eq:tangent}
 |\mathbf y_0-\mathsf c\,\mathbf x_0|\le r\,\mathsf m,\qquad\max\bigl(\|\mathbf x_+\|,\|\mathbf y_-\|\bigr)\le r\Bigl(\frac\delta r\Bigr)^{k-1}\mathsf m .
\end{equation}
Moreover:
\begin{enumerate}
\item[(i)] If $\|\mathbf x\|=\|\mathbf x_+\|$, then $\|\mathbf y\|=\|\mathbf y_+\|$ and $\|\mathbf y\|\ge2^{2k+2}\|\mathbf x\|$.
\item[(ii)] If $\|\mathbf y\|=\|\mathbf y_-\|$, then $\|\mathbf x\|=\|\mathbf x_-\|$ and $\|\mathbf x\|\ge2^{2k+2}\|\mathbf y\|$.
\end{enumerate}
\end{lemma}

Thus the cone $\{\|\mathbf x\|=\|\mathbf x_+\|\}$ is invariant in forward time, and the cone $\{\|\mathbf x\|=\|\mathbf x_-\|\}$ is invariant in backward time. For the use of invariant cones in the estimate of Lyapunov exponents see Wojtkowski \cite{Wojtkowski}.

\begin{proof}
The passage is given by a cell $(y,\mathbf s,\mathbf u)=\cC(x,\sR_*,\sL_*)$ with the scales \eqref{eq:cell}. By the uniqueness in Lemma~\ref{lem:cell}, this relation between the data at the 2 marks holds for all nearby orbits. So we can differentiate it. Denote by $\mathbf d:=(dx,d\sR_*,d\sL_*)$ the variation of the inputs which belongs to $\mathbf x$ and $\mathbf y$.

\emph{The inputs.} The inputs of the cell are given by
\[
 t_P=r^k(1-x),\qquad(y_P,l_P)=b_k+\eta d_0^k\,\sR_*,\qquad(z_Q,W_Q)=a_k+\eta d_0^k\,\sL_* ,
\]
where we take the first 2 equations at the first mark and the third equation at the second mark. By \eqref{eq:marksides} we have
\[
 r^{k-1}dx=(1+\zeta)\,\mathbf x_0,\qquad r^{k-1}\|d\sR_*\|\le\frac{\max(\sigma,\lambda)\,\delta}{\eta d_0}\Bigl(\frac r{d_0}\Bigr)^{k-1}\|\mathbf x_-\|\le\|\mathbf x_-\| .
\]
Here we used that $r<d_0$, and that $\max(\sigma,\lambda)\,\delta\le\eta d_0$ by the choice of the strong rates, see Section~\ref{subsec:linkdata}. In the same way $r^{k-1}\|d\sL_*\|\le\|\mathbf y_+\|$. Hence $r^{k-1}\|\mathbf d\|\le2\mathsf m$.

\emph{The outputs.} The outputs of the cell are $v_Q=r^ky$ and $(y_Q,l_Q)=\delta^k\mathbf s$ at the second mark, and $(z_P,W_P)=\delta^k\mathbf u$ at the first mark. So
\[
 \mathbf y_0=r^{k-1}dy,\qquad\mathbf y_-=\delta^{k-1}d\mathbf s,\qquad\mathbf x_+=\delta^{k-1}d\mathbf u .
\]
Let $\mathsf c'$ be the derivative of the comparison function of the cell at $x$. If the passage leads from the digit $d$ to $d+1$, then $\mathsf c'=(\ell_{d+1}/\ell_d)\bigl(1+O(r^3)\bigr)$ by the proof of Lemma~\ref{lem:tune}. By Lemma~\ref{lem:cell} and \eqref{eq:tolerances},
\[
 \max\bigl(|dy-\mathsf c'dx|,\ \|d\mathbf s\|,\ \|d\mathbf u\|\bigr)\le r^{32}\|\mathbf d\|\le2r^{33-k}\,\mathsf m .
\]
Multiplying by $r^{k-1}$ and by $\delta^{k-1}$, respectively, we get \eqref{eq:tangent} with $\mathsf c:=(1+\zeta)\mathsf c'$.

\emph{The 2 cones.} For (i) let $\mathbf x\ne0$. If $\mathsf m=0$, then $\mathbf x=0$ by \eqref{eq:tangent}. So $\mathsf m>0$ and $|\mathbf x_0|,\|\mathbf x_-\|\le\|\mathbf x_+\|\le r\mathsf m<\mathsf m$. Hence $\mathsf m=\|\mathbf y_+\|$. Moreover, $|\mathbf y_0|\le2|\mathbf x_0|+r\mathsf m\le3r\mathsf m$ and $\|\mathbf y_-\|\le r\mathsf m$. So $\|\mathbf y\|=\|\mathbf y_+\|=\mathsf m$, and
\[
 \|\mathbf x\|=\|\mathbf x_+\|\le r\Bigl(\frac\delta r\Bigr)^{k-1}\|\mathbf y\|\le2^{-(2k+2)}\|\mathbf y\| ,
\]
since $r<2^{-4}$ and $\delta/r=2^{-9}$. For (ii) let $\mathbf y\ne0$. As before $\mathsf m>0$, and $|\mathbf y_0|,\|\mathbf y_+\|\le\|\mathbf y_-\|\le r\mathsf m$. So $|\mathbf x_0|\le2(|\mathbf y_0|+r\mathsf m)\le4r\mathsf m$ and $\|\mathbf x_+\|\le r\mathsf m$. Hence $\|\mathbf x\|=\|\mathbf x_-\|=\mathsf m$, and the bound follows in the same way.
\end{proof}

\subsection{The Lyapunov exponents}\label{subsec:exponents}

\begin{proof}[Proof of Proposition~\ref{prop:exponents}]
The proof has 4 steps.

\emph{Step 1: from the orbit segments to the support of $\mu$.} Let $x\in\cK\cap\supp\mu$. We claim that there is a sequence $x_j\to x$ of marked positions in the orbit segments of Lemma~\ref{lem:unfold} such that $x_j$ is at least $j$ iterates away from both ends of its segment. Moreover, if $f^n(x)\in\cK$ for some $n\in\Z$, then $f^n(x_j)$ is a marked position of the same segment for all large $j$.

Indeed, let $V$ be an open neighborhood of $x$. Since $\mu(V)>0$, along the subsequence which defines $\mu$ the orbit segments spend at least a fixed positive fraction of their time in $V$, and their lengths tend to infinity. So for every $j$ one of the segments has a point in $V$ which is at least $j$ iterates away from both ends. This gives points $x_j\to x$ of the segments. The points of the segments to which one of the steps $P,S,Q$ is applied lie over small collars of $J_P,J_S,J_Q$, and these collars are disjoint from a neighborhood of the base of $\cK$. So if a sequence of points of the segments converges to a point of $\cK$, then all but finitely many of them are marked positions. We apply this to $x_j\to x$, and to $f^n(x_j)\to f^n(x)$ with $j\ge|n|$. This proves the claim.

\emph{Step 2: positive and negative exponents.} Let $x\in\cK\cap\supp\mu$ and $n\ge1$ with $f^n(x)\in\cK$, and let $x_j$ be as in Step~1. The $n$ iterates from $x_j$ to $f^n(x_j)$ consist of passages between consecutive marks of one link, and a passage of depth $k$ takes $2k+2$ iterates. By Lemma~\ref{lem:tangent}, $Df^n(x_j)$ maps the cone $\{\|\mathbf x\|=\|\mathbf x_+\|\}$ into itself and multiplies the norm there at least by $2^n$, and $Df^{-n}(f^n(x_j))$ does the same with the cone $\{\|\mathbf x\|=\|\mathbf x_-\|\}$. Since the cones are closed, the same holds for $Df^n(x)$ and $Df^{-n}(f^n(x))$ by continuity.

By the Poincar\'e recurrence theorem and the multiplicative ergodic theorem of Oseledets \cite{Oseledets}, see also \cite{Walters}, $\nu$-almost every $x\in\cK$ has the following properties. The point $x$ belongs to $\supp\mu$, and it returns to $\cK$ infinitely many times in both directions of time. The tangent space at $x$ is the direct sum of subspaces $E_\chi(x)$, where $\chi$ runs through the different Lyapunov exponents of $\nu$, the dimension of $E_\chi(x)$ is the multiplicity of $\chi$, and
\begin{equation}\label{eq:oseledets}
 \lim_{n\to\pm\infty}\frac1n\log\|Df^n(x)\mathbf x\|=\chi\qquad(0\ne\mathbf x\in E_\chi(x)).
\end{equation}
We fix such a point $x$. The limits can be computed along the return times to $\cK$, and there we can use the norm $\|\cdot\|$ from above, since on the compact set $\cK$ it is uniformly equivalent to a Riemannian norm.

The vectors $\mathbf x$ with $\mathbf x_0=0$ and $\mathbf x_-=0$ form a space of dimension $14$, which is contained in the first cone. So $\|Df^n(x)\mathbf x\|\ge2^n\|\mathbf x\|$ for these vectors at all return times $n\ge1$. Hence this space intersects the sum of the spaces $E_\chi(x)$ with $\chi\le0$ only in zero. Since the manifold has dimension $28$, this sum has dimension at most $14$, and $\nu$ has at least 14 positive exponents. In the same way we use the second cone in backward time and the space of dimension $13$ of all $\mathbf x$ with $\mathbf x_0=0$ and $\mathbf x_+=0$. We get that $\nu$ has at least 13 negative exponents.

\emph{Step 3: the scalar input of a link.} Consider any link in the construction. We keep its 2 free ends fixed, and we vary its scalar input with speed $1$. This gives a tangent vector at each mark of the link, and the derivatives of the iterates of $f$ map these vectors to each other. We call them the \emph{scalar vectors} of the link. By \eqref{eq:linkin}, the scalar vector at the first mark has $\mathbf x_-=0$ and $\mathbf x_0\ne0$, and the scalar vector at the last mark has $\mathbf x_+=0$. In particular all of them are different from zero. We say that 2 positive numbers \emph{agree up to the factor $C$} if both quotients of them are at most $C$.

(a) \emph{The norm of every scalar vector is the absolute value of its scalar component.} Otherwise the scalar vector satisfies $\|\mathbf x\|=\|\mathbf x_+\|$ or $\|\mathbf x\|=\|\mathbf x_-\|$. In the first case the same holds at the last mark by Lemma~\ref{lem:tangent}(i). But there $\mathbf x_+=0$, a contradiction. In the second case the same holds at the first mark by Lemma~\ref{lem:tangent}(ii). But there $\mathbf x_-=0$, a contradiction.

(b) \emph{At 2 consecutive marks the norms of the scalar vectors agree up to the factor $3$.} Let $\mathbf x$ and $\mathbf y$ be the 2 scalar vectors. The number $\mathsf m$ in Lemma~\ref{lem:tangent} is at most $\max(\|\mathbf x\|,\|\mathbf y\|)$. So by (a) and \eqref{eq:tangent} we have
\[
 \|\mathbf y\|\le2\|\mathbf x\|+r\max(\|\mathbf x\|,\|\mathbf y\|),\qquad\|\mathbf x\|\le2\|\mathbf y\|+2r\max(\|\mathbf x\|,\|\mathbf y\|),
\]
and the claim follows for small $r$.

(c) \emph{At the first and at the last mark of every complete sublink the norms of the scalar vectors agree up to the factor $3$.} Let $k$ be the level of the sublink, and let $\mathbf x$ and $\mathbf y$ be the scalar vectors of the whole link at the first and at the last mark of the sublink. We firstly show that
\begin{equation}\label{eq:sublinkends}
 \|\mathbf x_-\|\le\Bigl(\frac\delta r\Bigr)^{k-1}\|\mathbf x\|,\qquad\|\mathbf y_+\|\le\Bigl(\frac\delta r\Bigr)^{k-1}\|\mathbf y\| .
\end{equation}
If the sublink starts at the first mark of the whole link, then $\mathbf x_-=0$. Otherwise there is a passage before the sublink, and its depth is at least $k$. By (b) the number $\mathsf m$ of this passage is at most $3\|\mathbf x\|$. So the first bound follows from \eqref{eq:tangent}, since $3r\le1$. The second bound is proved in the same way, with the passage after the sublink. Let $(dy,d\mathbf s,d\mathbf u)$ be the variation of the inputs \eqref{eq:linkin} of the sublink. Then
\[
 \mathbf x_0=r^{k-1}dy,\qquad\mathbf x_-=\delta^{k-1}d\mathbf s,\qquad\mathbf y_+=\delta^{k-1}d\mathbf u ,
\]
and by \eqref{eq:sublinkends} we have $r^{k-1}\|d\mathbf s\|\le\|\mathbf x\|$ and $r^{k-1}\|d\mathbf u\|\le\|\mathbf y\|$. On the other hand, by \eqref{eq:linkout} and \eqref{eq:marksides} the scalar output of the sublink is
\[
 r^k(1-F_k)=t_P=r(1-\xi)-(1+\zeta)v_Q
\]
at its last mark, so $(1+\zeta)\mathbf y_0=r^{k-1}dF_k$. By \eqref{eq:tuningbox} and Proposition~\ref{prop:round}(ii), the derivative of $F_k$ in $y$ is $1+O(\varrho)$, and its derivatives in the 2 free ends are $O(r^{10})$. Hence
\[
 \bigl|(1+\zeta)\mathbf y_0-\mathbf x_0\bigr|\le C\varrho\,\max(\|\mathbf x\|,\|\mathbf y\|).
\]
Since $\zeta=O(\varrho)$, the claim follows from (a) for small $r$.

(d) \emph{If 2 marks of the link are $n$ iterates apart, then the norms of the scalar vectors at them agree up to the factor $3^{12}(1+n)^{10}$.} Consider all marks from the first one to the second one, including both. There are $N\le1+n$ such marks. We divide this interval of marks into its maximal complete sublinks. This is similar to the decomposition into prefixes and suffixes of Dumont and Thomas \cite{DT} for substitutions. A sublink of level $k$ contains $4^{k-1}$ marks, so only the levels $k\le1+\log_4N$ occur. If a maximal sublink of level $k$ is not the whole link, then the sublink of level $k+1$ which contains it meets the interval but is not contained in it. Since the interval has 2 ends, there are at most 2 such sublinks of level $k+1$, and each of them contains at most 3 of the maximal sublinks of level $k$. Thus there are at most $6(1+\log_4N)$ maximal sublinks, and 2 consecutive ones are joined by one passage. By (b) and (c) the 2 norms agree up to the factor
\[
 3^{12(1+\log_4N)}=3^{12}N^{12\log_43}\le3^{12}(1+n)^{10}.
\]

\emph{Step 4: the zero exponent.} Let $x$ be the point which we fixed in Step~2, and let $x_j$ be as in Step~1. By Lemma~\ref{lem:unfold} the marked positions of each segment are the marks of one link. Let $\mathbf x_j$ be the scalar vector of this link at $x_j$, divided by its norm. After passing to a subsequence, we may assume that $\mathbf x_j\to\mathbf x_*$, so $\|\mathbf x_*\|=1$. By Step~1, (d) and continuity we have
\begin{equation}\label{eq:slowgrowth}
 \frac1{3^{12}(1+|n|)^{10}}\le\|Df^n(x)\mathbf x_*\|\le3^{12}(1+|n|)^{10}\qquad\text{for all }n\in\Z\text{ with }f^n(x)\in\cK .
\end{equation}
Thus the limits of $\frac1n\log\|Df^n(x)\mathbf x_*\|$ for $n\to+\infty$ and for $n\to-\infty$, which exist by \eqref{eq:oseledets}, are zero. The first limit is the largest number $\chi$ for which $\mathbf x_*$ has a nonzero component in $E_\chi(x)$, and the second limit is the smallest such number. Hence $\mathbf x_*\in E_0(x)$, and $0$ is a Lyapunov exponent of $\nu$.

In sum, $\nu$ has at least 13 negative, 1 zero and 14 positive exponents. Since $13+1+14=28$ is the dimension of the manifold, these are all exponents of $\nu$.
\end{proof}

\begin{remark}[The forward filtration]\label{rem:filtration}
The estimates above also give the vectors with nonpositive forward exponents, without the theorem of Oseledets. Let $x\in\cK\cap\supp\mu$ and let $1\le n_1<n_2<\cdots$ be the return times of $x$ to $\cK$. For $\nu$-almost every such $x$ we have $i/n_i\to\nu(\cK)>0$ by the ergodic theorem, hence $n_{i+1}/n_i\to1$. Since $Df$ and $Df^{-1}$ are bounded, the exponential rates along the return times are the rates along all times. For a related argument for hyperbolic times see Oliveira and Viana \cite[Proposition~3.8]{OV}. We take the space $\{\mathbf x_0=0,\ \mathbf x_+=0\}$ at $f^{n_i}(x)$ and pull it back to $x$ by $Df^{-n_i}$. Let $E^s$ be a limit of these spaces for a subsequence $i\to\infty$. If $j$ is fixed and $i>j$, then the image of the pulled back space at the time $n_j$ is contained in the cone $\{\|\mathbf x\|=\|\mathbf x_-\|\}$, by Step~2. Hence
\[
 \|Df^{n_j}(x)\mathbf x\|\le2^{-n_j}\|\mathbf x\|\qquad(\mathbf x\in E^s,\ j\ge1).
\]
Compare the proof of the cone criterion of Alekseev in \cite[Proposition~5.1.7]{FH}. By \eqref{eq:slowgrowth} the vectors in $(E^s\oplus\R\mathbf x_*)\setminus E^s$ have the forward exponent $0$. The space $\{\mathbf x_0=0,\ \mathbf x_-=0\}$ has dimension $14$ and is a complement of $E^s\oplus\R\mathbf x_*$ by Step~2. So all vectors outside $E^s\oplus\R\mathbf x_*$ have a positive forward exponent.
\end{remark}

\section{Perturbations of the switch at successive depths}\label{sec:switch}

From now on $g$ is an arbitrary diffeomorphism which is sufficiently $C^2$ close to $f$. There are 3 effects of the perturbation which can grow with the depth. The constant and the linear term of the solved switch are magnified by the rescaling. The ratio of the moduli of the 2 clocks is raised to the length of the passage. Finally, the origin has to be moved, and this shifts the 2 observations. In this section we define the quantities \eqref{eq:phik}--\eqref{eq:uv} which measure these effects at level $k$, we fix the order of the parameters, and we prove 2 results which hold as long as these quantities are bounded: the classification of the visits (Lemma~\ref{lem:classify}) and the form of the cells near the contacts (Lemma~\ref{lem:regulararc}). We use the data of Proposition~\ref{prop:quadrics} and put
\[
 \kappa:=\varkappa/\tau .
\]
The signs of $\kappa_0,\dots,\kappa_3$ are $-,-,+,+$.

\subsection{Centering the switch}
For a related translation of a critical point and a rescaling which depends on a rotating phase near a homoclinic tangency, see Gonchenko, Ovsyannikov and Turaev \cite[Lemma~1 and (17)]{GOT}. In our problem one translation in the 13 coordinates $U$ has to work for every visit at every depth.

On the space of linear maps $J\colon\R^{16}\to\R^{12}$, which has dimension $192$, we fix a linear complement $\cJ$ of the $13$ dimensional space of translations $\cA\mapsto G_U(\cA)c'$. We identify $\cJ$ with $\R^{179}$. For a unit vector $z$ and $(\mu,J,\rho)\in\R^{12}\times\cJ\times\R$ put
\begin{equation}\label{eq:response}
 \cM_e(z;\mu,J,\rho):=-\sum_{d=0}^2L_{dez}\bigl(\mu+J\cA_{dez}+\rho\,G_z(\cA_{dez})z\bigr),\qquad0\le e\le3,
\end{equation}
where $\cA_{dez}$ and $L_{dez}$ are the contacts and the rows of Proposition~\ref{prop:quadrics}(3). We call the vector $\cM=(\cM_e)_{e=0}^3$ the \emph{response}. It is linear in $(\mu,J,\rho)$ and continuous in $z$. We fix the complement and all norms independently of $r$, and we use $|(\mu,J,\rho)|:=|\mu|+\|J\|+|\rho|$.

By \eqref{eq:physical} the 2 observations are
\begin{equation}\label{eq:observation}
 h-t=\mathsf X=(1-r)(X_0+rX_1),\qquad v=\mathsf Y=(1-r)(Y_0+rY_1).
\end{equation}
To write the equation of the switch in the variables $(h,z,U)$, we evaluate $\cG$ in \eqref{eq:fullswitch} at the image of $(h,z,U)$ under the linear map \eqref{eq:physical}, with $v$ in the place of $W_1$. Thus $v$ is the actual weak scalar of the perturbed map on the side of $Q$, and we keep the last 11 entries of $W$ on the side of $P$. Denote this function by $\widetilde G(h,z,U)$. By \eqref{eq:cGclose} it is $C^2$ close to $G$ on bounded sets.

\begin{lemma}[Centering]\label{lem:centering}
If $g$ is sufficiently $C^2$ close to $f$, there is a small $u_*\in\R^{13}$ such that
\[
 \mu_*:=\widetilde G(0,0,u_*),\qquad J_*:=D\widetilde G(0,0,u_*)\in\cJ .
\]
Moreover $\mu_*,J_*,u_*$ tend to zero as $g\to f$ in $C^2$.
\end{lemma}

\begin{proof}
The condition is that the component of $D\widetilde G(0,0,u)$ in the space of translations, along $\cJ$, vanishes. For $g=f$ it holds at $u=0$, and its derivative in $u$ is $u\mapsto G_U(\cdot)u$, since $G$ is quadratic. This is an isomorphism onto the space of translations. Indeed, if $G_U(\cA)u=0$ for all $\cA$, then at $\cA=(0,0,u)$ we get $2G(0,0,u)=0$, so $u=0$ by Proposition~\ref{prop:quadrics}(1). The lemma follows from the implicit function theorem.
\end{proof}

We write $U=u_*+\widetilde U$. The translation $o$ in \eqref{eq:comparison} is the image of $(0,0,u_*)$ under \eqref{eq:physical}, with $W_1$ read as $v$. Both clock components of $o$ vanish. This centering also moves the 2 observed coordinates, so we have to keep 2 scalar translations.

Recall $\beta=\beta_P$, $\widehat\beta=\beta_Q$ and $h_k=(-\beta)^k$, and write
\[
 z_k:=O_Q^ke_*
\]
for the unit directions of the perturbed plane clock. At level $k$ the quantities which we have to control are
\begin{align}
 \phi_k&=(\mu_k,J_k,\rho_k):=\Bigl(h_k^{-2}\mu_*,\ h_k^{-1}J_*,\ \Bigl(\frac{\widehat\beta}\beta\Bigr)^k-1\Bigr),\label{eq:phik}\\
 (\mathsf u_k,\mathsf v_k)&:=h_k^{-1}(-o_t,\,o_v)=h_k^{-1}\bigl(\mathsf X,\mathsf Y\bigr)(0,u_*).\label{eq:uv}
\end{align}
The numbers $\mathsf u_k$ and $\mathsf v_k$ are the shifts of the 2 observations $h-t$ and $v$, divided by $h_k$. For $n=m=k$ the comparison equation \eqref{eq:comparison} in the variables $(h,z,U)$ is exactly
\begin{equation}\label{eq:scaledG}
 G(\cA)+\mu_k+J_k\cA=0,\qquad\cA=\Bigl(1,\ (1+\rho_k)z_k,\ \frac{\widetilde U}{h_k}\Bigr).
\end{equation}
Indeed the constant and the linear term come from the Taylor expansion of $\widetilde G$ at the same point $(0,0,u_*)$ for every visit, and the homogeneous quadratic part contributes $G(\cA)$ after the division by $h_k^2$. The normalized observations are $(\mathsf X,\mathsf Y)(\cA)+(\mathsf u_k,\mathsf v_k)$. Of the translation $u_*$ we have to control only these 2 components after the rescaling. For an actual orbit we still have to estimate the Taylor remainder, the deviations of both clocks, and the strong components. We do this in Lemma~\ref{lem:classify}, before we select a branch of \eqref{eq:scaledG}.

\subsection{Parameters and separation by depth}\label{subsec:parameters}
All visits of a possible periodic orbit must be treated with one set of constants. So we now fix the order of the choices.

We first fix the digits and the lengths as in Section~\ref{sec:digits}. Take $\varepsilon_1:=10^{-4}$, which is less than $1/100$ of the least distance between 2 of the points $c_e$. By Lemma~\ref{lem:digits}, the nonzero vectors $(\ell_e(c_{i_e}-c_{j_e}))_{e=0}^3$ form a finite set which is disjoint from $N_0$. Choose $\Delta>0$ such that $100\Delta$ is smaller than $\varepsilon_1$ and smaller than the distance of this set from $N_0$ in the maximum norm. These choices do not depend on the ovals, since $N_0$ depends only on the direction of $\kappa$. We use the quadrics of Proposition~\ref{prop:quadrics} with this $\Delta$. Fix $b:=10^{-5}$. Let $r$ tend to zero with $0<r<b^2$, and put $a=b/r$. For each fixed $r$ we restrict the neighborhood of $f$ so that
\begin{equation}\label{eq:rates30}
 |\beta-b|+\|O_Q-O\|+|p-r|+|q-r|+\Bigl|\frac{\widehat\beta}\beta-1\Bigr|<r^{30},\qquad|\mu_*|+\|J_*\|+|u_*|<r^{30} .
\end{equation}
All estimates $O(\cdot)$ and $o(\cdot)$ below are uniform in the depth, with constants which may depend on the data fixed so far, but not on $r$. For each fixed $r$ the regular boxes of the links may depend on $r$. The tolerances in the estimates of Sections~\ref{sec:passages} and~\ref{sec:links} are chosen after $r$. So the errors in the comparison of one cell may be taken smaller than $r^{20}$ on the prescribed boxes, and the error in the comparison of a round is $r^{10}$. The strong rates $\sigma,\lambda$ are taken small in the order required by \eqref{eq:tolerances}. In particular we take
\[
 \frac\Lambda{\beta^2}\le r^{40},\qquad\frac\Sigma\delta\le r^{40},
\]
and we take the following errors below $r^{40}$ on the fixed boxes: the errors of the clocks at the mark relative to $1$ and $e_*$, the relative errors in \eqref{eq:weakY} and \eqref{eq:weakt}, the norm $\|D^2(\widetilde G-G)\|$, and the $C^1$ distance between $\cP$ and the affine function \eqref{eq:switchnominal}. For the mark of $f$ this requires small strong rates. All errors of the perturbation can then be made small for the fixed rates.

From now on we write the errors as powers of
\[
 \vartheta:=r^{1/4},\qquad\text{so that}\quad r=\vartheta^4 .
\]
Put
\begin{equation}\label{eq:rescaled}
 \Phi_k:=\frac{\phi_k}{\vartheta^9},\qquad(\mathsf U_k,\mathsf V_k):=\frac{(\mathsf u_k,\mathsf v_k)}{\vartheta^5} .
\end{equation}
The bounds which we want to maintain are
\begin{equation}\label{eq:good}
 |\Phi_k|\le1,\qquad|\mathsf U_k|+|\mathsf V_k|\le1 .
\end{equation}
We say that the level $k$ is \emph{good} if \eqref{eq:good} holds. By \eqref{eq:rates30}, for every fixed $k$ we have $\Phi_k,\mathsf U_k,\mathsf V_k\to0$ as $r\to0$. Consequently the first level which is not good, if there is one, tends to infinity as $r\to0$. If the level $k$ is good, then
\begin{equation}\label{eq:enlarged}
 |\Phi_i|+|\mathsf U_i|+|\mathsf V_i|\le C_b\qquad(k\le i\le k+3),
\end{equation}
with a constant $C_b$ which depends only on $b$. Indeed, by \eqref{eq:phik} and \eqref{eq:uv}, one step in the level multiplies the constant term, the linear term and the 2 shifts by fixed powers of $(-\beta)^{-1}$. By \eqref{eq:rates30} the change of $\rho_k$ over 3 steps is $O(r^{30})$, which is much smaller than $\vartheta^9$.

\subsection{Classification of the visits}
For a visit with the lengths $n,m$, write $t_{\rm in}$ for the scalar at its entrance of $P$ and $v_{\rm out}$ for the scalar at its exit of $Q$, in the coordinates of Lemma~\ref{lem:planes}. At level $k$ we use the observations
\begin{equation}\label{eq:xy}
 x:=1-\frac{t_{\rm in}}{p^k},\qquad y:=\frac{v_{\rm out}}{q^k}.
\end{equation}
Recall that $c_j^r=(1-r)c_j$, $\psi_j(w)=c_j^r+r\ell_jw$ and $I_j=\psi_j([-2,2])$.

\begin{lemma}[Classification]\label{lem:classify}
Suppose that the level $k$ is good. In a bounded periodic orbit, every visit with $n,m\ge k$ satisfies one of the following.
\begin{enumerate}
\item[(1)] If $\min(n,m)=k$, then $n=m=k$. For some $d\in\{0,1,2\}$ and $e\in\{0,1,2,3\}$ its observations have the form
\begin{equation}\label{eq:lowdigits}
\begin{aligned}
 x&=\psi_d(w),& w&=(1-r)E+\frac{\vartheta\,\mathsf U_k}{\ell_d}+O(\vartheta^5),\\
 y&=\psi_{d+1}(w'),& w'&=(1-r)\Bigl(E+\frac H{\ell_{d+1}}\Bigr)+\frac{\vartheta\,\mathsf V_k}{\ell_{d+1}}+O(\vartheta^5),
\end{aligned}
\end{equation}
where $(E,H)$ is a point of the unperturbed curve with the indices $d,e$.
\item[(2)] If $\min(n,m)>k$, then $x=1-p+px'$ and $y=qy'$, where $x',y'$ are the observations of the same visit at level $k+1$. For some $i\in\{0,1,2,3\}$ we have $x'\in I_i$ and $y'\in I_{i+1\bmod4}$, and the 2 interval coordinates of $x'$ and $y'$ are within $2\Delta$ of some of the points $c_0,\dots,c_3$.
\end{enumerate}
\end{lemma}

By \eqref{eq:lowdigits} and $|E-c_e|+|H|<\Delta$, the interval coordinates $w,w'$ of a visit as in (1) are within $2\Delta$ of the same point $c_e$, if $r$ is small.

\begin{proof}
\emph{Step 1: the scaled argument is bounded.} Let $i\in\{k,\dots,k+3\}$ and suppose $n,m\ge i$. By \eqref{eq:enlarged} the data of level $i$ are bounded by $C_b$. Denote by $\cA_i=(\bar h_i,\bar z_i,\bar U_i)$ the actual argument of $\widetilde G$ at the switch, centered at $(0,0,u_*)$ and divided by $h_i$. By \eqref{eq:weakY} and the solved mark,
\[
 \bar h_i=(-\beta)^{n-i}\bigl(1+O(r^{40})\bigr),\qquad\bar z_i=(1+\rho_i)(-\widehat\beta)^{m-i}\bigl(z_m+O(r^{40})\bigr).
\]
These estimates need only that the unscaled data at the switch are bounded. By Lemma~\ref{lem:gate} and the Taylor expansion of $\widetilde G$ along the segment from $(0,0,u_*)$ to the actual argument,
\begin{equation}\label{eq:actualG}
 \bigl|G(\cA_i)+\mu_i+J_i\cA_i\bigr|\le C\Bigl(\Bigl(\frac\Lambda{\beta^2}\Bigr)^i+r^{40}|\cA_i|^2\Bigr).
\end{equation}
The segment stays in a fixed box of the extended equations in the unscaled variables, so this estimate does not use any bound for $\bar U_i$. Since both clocks $\bar h_i,\bar z_i$ are bounded, Lemma~\ref{lem:coercive} and the bounds for $\mu_i,J_i$ give
\[
 c|\bar U_i|^2\le C(1+|\bar U_i|)+Cr^{40}|\bar U_i|^2 .
\]
Hence $|\bar U_i|\le C$. The 2 shifts $\mathsf u_i,\mathsf v_i$ are bounded as well. So both scalars $t$ and $v$ at the switch have absolute value at most $C\beta^i$. By \eqref{eq:weaktvalue} in each passage,
\begin{equation}\label{eq:endscalars}
 |t_{\rm in}|\le CA_P^{-n}\bigl(\beta^i+\beta^n\bigr)\le Cp^i,\qquad|v_{\rm out}|\le CA_Q^{-m}\bigl(\beta^i+\widehat\beta^m\bigr)\le Cq^i .
\end{equation}
Here we used $n,m\ge i$ and $\widehat\beta^m\le\widehat\beta^i=(1+\rho_i)\beta^i$. So we do not compare the 2 moduli raised to the full length $m$.

\emph{Step 2: the shorter length is $i$.} Suppose now $\min(n,m)=i$. If $n\ne m$, one of the clocks $\bar h_i,\bar z_i$ has norm close to $1$ and the other has norm at most $2b$. The set of such pairs of clocks, with bounded $\bar U$, is compact and disjoint from the zero set of $G$ by Proposition~\ref{prop:quadrics}(1). So $|G|\ge c$ on it. But \eqref{eq:actualG} and \eqref{eq:enlarged} give $|G(\cA_i)|=O(\vartheta^9)$. Hence $n=m=i$. Replacing the 2 clocks by $1$ and $z_i$ costs $O(\vartheta^9)$. By Proposition~\ref{prop:quadrics}(2) the zero set of $G(1,z,\cdot)$ consists of the 12 ovals, with $G_U$ of rank 12, uniformly in $z$. Away from a fixed tubular neighborhood of the ovals $|G|$ is bounded below, and in the neighborhood finitely many invertible minors give a distance of at most $C|G|$. So $\cA_i$ is within $O(\vartheta^9)$ of a point of an oval with some indices $d,e$. By \eqref{eq:weakt} the scalars $t$ and $v$ at the switch, divided by $h_i$, agree with $1-x$ and $y$ at level $i$ up to $O(r^{40})$. Using \eqref{eq:observation} and adding the shifts $\mathsf u_i,\mathsf v_i$, we get \eqref{eq:lowdigits} with $i$ in place of $k$. The errors in the interval coordinates are $O(\vartheta^9/r)=O(\vartheta^5)$, and $\mathsf u_i/(r\ell_d)=\vartheta\,\mathsf U_i/\ell_d$. For $i=k$ this is (1).

\emph{Step 3: both lengths are larger than $k$.} The 2 identities in (2) are exact, by \eqref{eq:xy}. If $\min(n,m)=k+1$, then Step~2 with $i=k+1$ gives $x'\in I_d$ and $y'\in I_{d+1}$ for some $d\le2$, with interval coordinates within $2\Delta$ of the same $c_e$.

Suppose now $\min(n,m)>k+1$. Then in the same way $x'=1-p+px''$ and $y'=qy''$ with the observations $x'',y''$ at level $k+2$. Since $\psi_3(w)=1-r+rw$ and $\psi_0(w)=rw$, the interval coordinates of $x'$ in $I_3$ and of $y'$ in $I_0$ are
\[
 1-\frac pr(1-x'')\qquad\text{and}\qquad\frac qr\,y'' .
\]
If $\min(n,m)=k+2$, then \eqref{eq:lowdigits} at level $k+2$ shows that $x''$ and $y''$ are within $O(r)$ of some of the points $c_j$. If $\min(n,m)\ge k+3$, we write $x''=1-p+px'''$ and $y''=qy'''$ once more. By \eqref{eq:endscalars} with $i=k+3$ the observations $x''',y'''$ are bounded, so $x''=1+O(r)$ and $y''=O(r)$. Since $p/r$ and $q/r$ are $1+O(r^{29})$ by \eqref{eq:rates30}, in both cases the 2 interval coordinates are within $O(r)$ of some of the points $c_j$. In particular $x'\in I_3$ and $y'\in I_0$. We used only \eqref{eq:enlarged}, and not that a level after $k$ is good.
\end{proof}

\subsection{The cells near the contacts}
Let $j^*_{de,k}$ be the term with the index $d$, including its minus sign, in the sum \eqref{eq:response} for $\cM_e(z_k;\Phi_k)$.

\begin{lemma}[First variation of the regular arc]\label{lem:regulararc}
Suppose that $|\Phi_k|+|\mathsf U_k|+|\mathsf V_k|\le C_b$. Near $(E,H)=(c_e,0)$ the equation \eqref{eq:scaledG} has a smooth branch, on which the interval coordinates of \eqref{eq:lowdigits} satisfy
\begin{equation}\label{eq:regulararc}
 w'=w+\vartheta\Bigl(\frac{\mathsf V_k}{\ell_{d+1}}-\frac{\mathsf U_k}{\ell_d}\Bigr)+(1-r)\frac{H_d(E)}{\ell_{d+1}}+r\vartheta\,j_{de,k}(E),
\end{equation}
where $H_d$ is the unperturbed function of Section~\ref{subsec:coordinates} and
\begin{align}
 E&=w-\frac{\vartheta\,\mathsf U_k}{\ell_d}+O_{C^2}(r),\label{eq:Earg}\\
 j_{de,k}(E)&=j^*_{de,k}+O(|E-c_e|+r),\qquad\|j_{de,k}\|_{C^2}\le C .\label{eq:jetsmooth}
\end{align}
These branches are defined for $|w-c_e|\le c$ with a fixed $c>0$, for small $r$.
\end{lemma}

\begin{proof}
We fix the coordinate $E=X_1/\ell_d$ in \eqref{eq:scaledG}. The derivative in the remaining unknowns is invertible, since $G_U$ has rank 12 and the tangent of the unperturbed arc has a nonzero component in $E$. So the solution depends smoothly on the parameters, uniformly in the direction $z_k$, and in this parametrization it differs from the unperturbed one by $O_{C^2}(\vartheta^9)$.

At $E=c_e$ the linearized system is $G_U(\cA_{dez_k})\,\delta U+(\mu_k+J_k\cA+\rho_kG_z(\cA)z_k)=0$ at $\cA=\cA_{dez_k}$, up to terms of higher order. Applying $L_{dez_k}$ we see that the first variation of $Y_0/\ell_{d+1}-X_0/\ell_d$ is $\vartheta^9j^*_{de,k}$. The terms with $X_1,Y_1$ in the observations carry an additional factor $r$. By \eqref{eq:lowdigits} the interval coordinates are
\[
 w=\frac{(1-r)(X_0-c_d)}{r\ell_d}+\frac{(1-r)X_1}{\ell_d}+\frac{\vartheta\,\mathsf U_k}{\ell_d},\qquad w'=\frac{(1-r)(Y_0-c_{d+1})}{r\ell_{d+1}}+\frac{(1-r)Y_1}{\ell_{d+1}}+\frac{\vartheta\,\mathsf V_k}{\ell_{d+1}} .
\]
Subtracting, and using $X_1=\ell_dE$, $Y_1=\ell_{d+1}E+H$ and $\vartheta^9/r=r\vartheta$, we get \eqref{eq:regulararc} and \eqref{eq:jetsmooth}. The first formula gives $w=(1-r)E+\vartheta\mathsf U_k/\ell_d+O_{C^2}(\vartheta^5)$, and inverting it gives \eqref{eq:Earg}.
\end{proof}

In the original scalar coordinate the derivative of the first observation in $E$ has absolute value at least $r/2$, as in \eqref{eq:slopeE}. For fixed $r$ this gives the uniform bounds for the inverses in Lemma~\ref{lem:cell}, on slightly smaller arcs.

\section{Exclusion of periodic orbits}\label{sec:exclusion}

The main goal in this section is to prove the following

\begin{proposition}\label{prop:nocycle}
For every sufficiently small $r$, with the mark of Proposition~\ref{prop:mark}, every diffeomorphism $g$ which is sufficiently $C^2$ close to $f$ has no nonempty cyclic list of bounded visits through the marked region.
\end{proposition}

By Proposition~\ref{prop:filter} this means that $g$ has no periodic orbit through $\cO$. The proof has 4 steps. Assuming the bounds at a level $k$, we first divide the list of visits into rounds of 4 types (Section~\ref{subsec:rounds}). Then we show that all low visits are close to the contacts (Section~\ref{subsec:lowvisits}). With this we form the links of level $k+1$ and we compute their displacements (Section~\ref{subsec:nextlinks}). These 3 steps propagate the bounds on the links, as long as the levels are good in the sense of \eqref{eq:good}. In the last step we use several consecutive levels before the first level which is not good, and we get a contradiction (Section~\ref{sec:firstfailure}).

\subsection{The induction hypothesis}
Suppose that $g$ has a nonempty cyclic list of bounded visits. For $k\ge1$ let $\cV_k$ be the cyclic list of its visits with $n,m\ge k$, counted with multiplicity. Between 2 consecutive visits of $\cV_k$, the orbit goes from the exit scalar $y$ of the first visit to the entrance scalar $x$ of the second visit, through the omitted visits and all the marks in between. We use the following hypothesis at level $k$.

\medskip
\noindent$(\mathrm I_k)$ \emph{The list $\cV_k$ is nonempty. For every pair of consecutive visits of $\cV_k$, if $y$ lies in one of the intervals $I_0,\dots,I_3$, say in $I_d$, then the whole orbit segment between the 2 visits is given by a link of level $k$ on $I_d$, evaluated at its actual input $(y,\mathbf s,\mathbf u)$. This includes both stable outputs in \eqref{eq:linkout}. The link on $I_d$ is the same for all occurrences with $y\in I_d$.}
\medskip

The hypothesis is conditional: the classification of the visits will place $y$ in one of the intervals before we use the link. The free ends of the actual input have norm at most $C(\Sigma/\delta)^k$ by \eqref{eq:fastcross}. For $k=1$ the hypothesis is the solved form of the mark. Write $\mathfrak F_{k,d}$ for the scalar function of the link on $I_d$, including the 2 free ends, and define $s_{k,d}$ by
\begin{equation}\label{eq:sdef}
 \mathfrak F_{k,d}\bigl(\psi_d(w),0,0\bigr)=\psi_d\bigl(w+s_{k,d}(w)\bigr).
\end{equation}
So $s_{k,d}$ is the displacement of the interval coordinate by the link. In addition to \eqref{eq:good}, the bounds of the induction are
\begin{equation}\label{eq:sgood}
 \|s_{k,d}\|_\infty\le\varepsilon_1,\qquad\|s_{k,d}'\|_\infty\le C_*\vartheta^3,\qquad\|D^2\mathfrak F_{k,d}\|_\infty\le C_*\vartheta^2 ,
\end{equation}
where the Hessian is taken in the normalized variables of the link. In particular $\|s_{k,d}''\|_\infty\le r\ell_dC_*\vartheta^2\le2C_*\vartheta^6$. We choose $C_*$ large before $r$. As in Section~\ref{sec:recurrence} we use $|w|\le2.1$ when we work on the larger intervals.

At level $1$, the scalar part of the mark of $f$ is $y+\xi+\zeta y$ with $|\xi|+|\zeta|\le1100\,r^{5/2}=1100\,\vartheta^{10}$, by Proposition~\ref{prop:mark}. So for $g=f$ the 3 left sides in \eqref{eq:sgood} are $O(\vartheta^6)$, $O(\vartheta^{10})$ and zero, and \eqref{eq:sgood} holds for $g$ close to $f$ in $C^2$. We also carry along the bounds \eqref{eq:maintained} of Proposition~\ref{prop:round} for the stable outputs and for the dependence on the free ends. Thus the free ends change the scalar output by less than $r^{10}$ at every level.

\subsection{The 4 types of rounds}\label{subsec:rounds}
Assume $(\mathrm I_k)$, \eqref{eq:good} and \eqref{eq:sgood} at level $k$. We call a visit of $\cV_k$ \emph{low} if $n=m=k$, and \emph{high} otherwise.

\begin{lemma}[Division by 4]\label{lem:quarter}
The number of visits in $\cV_k$ is divisible by $4$, and
\begin{equation}\label{eq:quarter}
 0<|\cV_{k+1}|=\frac{|\cV_k|}4 .
\end{equation}
Between 2 consecutive high visits there are 4 links and exactly 3 low visits, which go from $I_0$ to $I_1$, from $I_1$ to $I_2$ and from $I_2$ to $I_3$, in this order. We call this a \emph{round}. For every round there is an index $e$ such that all 3 low visits of the round have the second index $e$, and such that the 2 ends of the round satisfy
\begin{equation}\label{eq:roundends}
 y'=\psi_e(w_-),\qquad x'=\psi_e(w_+),
\end{equation}
where $w_-$ and $w_+$ are within $2\Delta$ of some of the points $c_0,\dots,c_3$. Here $y'$ is the exit observation at level $k+1$ of the high visit before the round, and $x'$ is the entrance observation at level $k+1$ of the high visit after it. We call $e$ the \emph{type} of the round. Every type $e\in\{0,1,2,3\}$ occurs.
\end{lemma}

In particular $y'=c_e+O(r)$ and $x'=c_e+O(r)$.

\begin{proof}
\emph{The intervals.} By Lemma~\ref{lem:classify}(1), a low visit has $x\in I_d$ and $y\in I_{d+1}$ for some $d\le2$. For a high visit Lemma~\ref{lem:classify}(2) gives $x=1-p+px'$ and $y=qy'$, where $x'\in I_i$ and $y'\in I_{i+1\bmod4}$. So $x$ and $y$ have the interval coordinates
\begin{equation}\label{eq:highcoordinates}
 1-\frac pr(1-x')\ \text{ in }I_3\qquad\text{and}\qquad\frac qr\,y'\ \text{ in }I_0 .
\end{equation}
Since $p/r$ and $q/r$ are $1+O(r^{29})$, these coordinates are $c_i+O(r)$ and $c_{i+1\bmod4}+O(r)$, respectively. In sum, every exit scalar $y$ lies in one of the 4 intervals, so $(\mathrm I_k)$ applies, and every interval coordinate which occurs is within $2\Delta$ of one of the points $c_j$.

\emph{The effect of a link.} If $y$ has the interval coordinate $w$ in $I_d$, then the next entrance scalar has the interval coordinate
\[
 w+s_{k,d}(w)+O(r^9)
\]
in the same interval, where the error comes from the free ends. By \eqref{eq:digitbounds} the distance of 2 of the points $c_j$ is more than $1/10$, $|s_{k,d}|\le\varepsilon_1$, and $\varepsilon_1$ and $\Delta$ are small. So a link preserves the interval, and also the index $j$ of the point $c_j$ which is nearest to the interval coordinate.

\emph{The number of visits.} A low visit goes from $I_d$ to $I_{d+1}$ with $d\le2$, and a high visit from $I_3$ to $I_0$. So the indices of the intervals advance by $1$ modulo $4$ from each visit to the next. Hence the length of the cyclic list $\cV_k$ is divisible by $4$, and among 4 consecutive visits exactly one is high. By Lemma~\ref{lem:classify}(1) the high visits are exactly the visits with $n,m\ge k+1$. This proves \eqref{eq:quarter} and the statement about the low visits.

\emph{The types.} For a low visit, both interval coordinates in \eqref{eq:lowdigits} are within $2\Delta$ of the same $c_e$. So the index of the nearest point is constant in a round. By \eqref{eq:highcoordinates}, at the start of the round it is the index of the interval which contains $y'$, and at the end it is the index of the interval which contains $x'$. Together with Lemma~\ref{lem:classify}(2) for the 2 high visits this gives \eqref{eq:roundends}. Finally, a high visit with $x'\in I_i$ has $y'\in I_{i+1\bmod4}$. So the types of successive rounds advance by $1$ modulo $4$. Since the list is cyclic, every type occurs.
\end{proof}

\subsection{Locating all low visits}\label{subsec:lowvisits}
We now fix $k$ and drop it from the notation. For the 4 links and the 3 low visits of a round put
\begin{equation}\label{eq:roundnotation}
\begin{gathered}
 d_j^*:=s_{k,j}(0),\qquad g_j:=s_{k,j}'(0),\qquad P_j:=\prod_{i=j+1}^3(1+g_i)\qquad(0\le j\le3),\\
 b_j^*:=\vartheta\Bigl(\frac{\mathsf V_k}{\ell_{j+1}}-\frac{\mathsf U_k}{\ell_j}\Bigr)\qquad(0\le j\le2).
\end{gathered}
\end{equation}
We write the action of link $j$ along the round as $w\mapsto(1+g_j)w+d_j^*+\omega_j$, and the increment of the interval coordinate at the low visit $j$ as $b_j^*+\varpi_j$. Let $w_{\rm in}$ be the interval coordinate in $I_0$ at the start of the round, and $w_{\rm out}$ the interval coordinate in $I_3$ at its end.

\begin{lemma}[The round identity]\label{lem:roundidentity}
With this notation,
\begin{equation}\label{eq:aux}
\begin{gathered}
 w_{\rm out}-w_{\rm in}=a_0+a_1w_{\rm in}+\sum_{j=0}^2P_j\varpi_j+\sum_{j=0}^3P_j\omega_j,\\
 a_0:=\sum_{j=0}^3P_jd_j^*+\sum_{j=0}^2P_jb_j^*,\qquad1+a_1:=\prod_{j=0}^3(1+g_j).
\end{gathered}
\end{equation}
The coefficients $a_0,a_1$ are the same for all rounds, only $\varpi_j$, $\omega_j$ and the arguments vary. Moreover
\begin{equation}\label{eq:varpi}
 P_j=1+O(C_*\vartheta^3),\qquad\omega_j=O(C_*\vartheta^6+r^9),\qquad\varpi_j=\frac{(1-r)H_{je}}{\ell_{j+1}}+O(\vartheta^5),
\end{equation}
where $e$ is the type of the round and $(E_{je},H_{je})$ is a point of the unperturbed curve with the indices $j,e$ which represents the low visit $j$ as in Lemma~\ref{lem:classify}(1).
\end{lemma}

\begin{proof}
The identity follows by direct substitution: the term $d_j^*+\omega_j$ of link $j$ is multiplied by the slopes $1+g_i$ of the later links $i>j$, and the increment $b_j^*+\varpi_j$ of the low visit $j$ comes after link $j$ and is multiplied by the same product $P_j$. The bound for $P_j$ follows from \eqref{eq:sgood}. Taylor's formula with $\|s_{k,j}''\|_\infty\le2C_*\vartheta^6$ and the error $O(r^9)$ from the free ends bound $\omega_j$. Finally \eqref{eq:lowdigits} gives $w'-w=b_j^*+(1-r)H/\ell_{j+1}+O(\vartheta^5)$. The point $(E_{je},H_{je})$ may depend on the round.
\end{proof}

Put
\begin{equation}\label{eq:Td}
 T_{k,d}:=\vartheta^{-1}\Bigl(\sum_{j=0}^dd_j^*+\sum_{j=0}^{d-1}b_j^*\Bigr)-\frac{\mathsf U_k}{\ell_d}\qquad(0\le d\le2).
\end{equation}
These numbers do not depend on the type $e$. We use the row
\begin{equation}\label{eq:alphaprime}
 \alpha':=\Bigl(\frac{c_2}{c_1}-1,\,-\frac{c_2}{c_1},\,1,\,0\Bigr).
\end{equation}
It vanishes on $\one$, and it vanishes on $c$ since $c_0=0$. But
\[
 \alpha'\cdot\kappa=\frac{c_2}{c_1}(\kappa_0-\kappa_1)-\kappa_0+\kappa_2>0 ,
\]
since $\kappa_1<\kappa_0<0<\kappa_2$ by \eqref{eq:digitbounds}. Moreover $\alpha_0'>0$, since $c_1<c_2$.

\begin{lemma}[The contact of order 4]\label{lem:contact}
For all rounds and all $d\le2$,
\begin{equation}\label{eq:contactbounds}
 |E_{de}-c_e|=O(\vartheta),\qquad|H_{de}|=O(r),\qquad|a_0|+|a_1|=O(r),\qquad|T_{k,d}|\le C .
\end{equation}
Consequently
\begin{equation}\label{eq:sbetter}
 \|s_{k,j}\|_\infty=O(\vartheta)\qquad(0\le j\le3),
\end{equation}
\begin{equation}\label{eq:roundsum}
 \sum_{j=0}^3d_j^*+\sum_{j=0}^2b_j^*=O(r).
\end{equation}
In \eqref{eq:contactbounds} and \eqref{eq:sbetter} the constants do not depend on $C_*$, if $r$ is so small that $C_*\vartheta\le1$.
\end{lemma}

\begin{proof}
Take $r$ so small that $C_*\vartheta\le1$. Then $|g_j|+|a_1|=O(\vartheta^2)$ and $\omega_j=O(\vartheta^5)$.

\emph{Step 1: a first bound.} By \eqref{eq:roundends} and \eqref{eq:highcoordinates}, $w_{\rm in}$ and $w_{\rm out}$ are $c_e+O(r)$. So \eqref{eq:aux} and \eqref{eq:varpi} give
\begin{equation}\label{eq:opposite}
 a_0+a_1c_e+\sum_{j=0}^2p_j^*H_{je}=O(r),\qquad p_j^*:=\frac{(1-r)P_j}{\ell_{j+1}} .
\end{equation}
The weights $p_j^*$ are the same for all types. They are positive, and they are bounded above and away from zero. By Proposition~\ref{prop:quadrics}(2), for fixed $e$ the numbers $H_{je}$ which are not zero have the sign of $C_e$. This sign is negative for $e=0$ and positive for $e=3$. Since $c_0=0$ and $c_3=1$, the equation \eqref{eq:opposite} for a round of type $0$ gives $a_0\ge-Cr$, and for a round of type $3$ it gives $a_0+a_1\le Cr$. Hence $|a_0|\le|a_1|+Cr=O(\vartheta^2)$. Now we use \eqref{eq:opposite} for each type. Since the numbers $H_{je}$ of one round have one sign, we get $|H_{je}|=O(\vartheta^2)$, and hence
\[
 |E_{je}-c_e|=O(\vartheta^{1/2})
\]
by the last statement of Proposition~\ref{prop:quadrics}(2). By compactness away from the unique zero of $H$ on each curve, all the points $(E_{je},H_{je})$ lie in the interiors of fixed regular arcs through the contacts.

\emph{Step 2: the offsets.} We claim that in every round
\begin{equation}\label{eq:EversusT}
 E_{de}-c_e=\vartheta\,T_{k,d}+O(\vartheta^2).
\end{equation}
Indeed the coordinate at the start of the round is $c_e+O(r)$. The displacement of link $j$ differs from $d_j^*$ by at most $|g_jw|+|\omega_j|=O(\vartheta^2)$, and by \eqref{eq:varpi} and Step~1 the increment of the low visit $j$ differs from $b_j^*$ by $|\varpi_j|=O(\vartheta^2)$. So the interval coordinate before the low visit $d$ is
\[
 w=c_e+\sum_{j=0}^dd_j^*+\sum_{j=0}^{d-1}b_j^*+O(\vartheta^2),
\]
and the first line of \eqref{eq:lowdigits} gives \eqref{eq:EversusT}. In particular $\vartheta\,T_{k,d}=O(\vartheta^{1/2})$.

\emph{Step 3: the expansion of order 4.} We claim that, uniformly in all rounds,
\begin{equation}\label{eq:HversusT}
 H_{de}=\gamma_d\kappa_e(\vartheta\,T_{k,d})^4+o(1)\,(\vartheta\,T_{k,d})^4+O(r)\qquad(r\to0).
\end{equation}
By Step~1 the point $(E_{de},H_{de})$ is on the regular branch, so \eqref{eq:quartic} gives
\[
 H_{de}=\gamma_d\kappa_e(E_{de}-c_e)^4\bigl(1+o(1)\bigr).
\]
If $|T_{k,d}|\le1$, then $E_{de}-c_e=O(\vartheta)$ by \eqref{eq:EversusT}, and both $H_{de}$ and $(\vartheta\,T_{k,d})^4$ are $O(\vartheta^4)=O(r)$. If $|T_{k,d}|>1$, then \eqref{eq:EversusT} gives $E_{de}-c_e=\vartheta\,T_{k,d}(1+O(\vartheta))$. In both cases \eqref{eq:HversusT} follows.

\emph{Step 4: one linear combination.} We choose one round of each of the types $0,1,2$ and add the 3 equations \eqref{eq:opposite} with the weights $\alpha_e'$. The terms with $a_0$ and $a_1$ cancel, since $\alpha'\cdot\one=\alpha'\cdot c=0$. By \eqref{eq:HversusT} we get
\[
 (\alpha'\cdot\kappa)\sum_{d=0}^2p_d^*\gamma_d\,(\vartheta\,T_{k,d})^4=o(1)\sum_{d=0}^2(\vartheta\,T_{k,d})^4+O(r).
\]
All the coefficients on the left are positive and bounded away from zero. So for small $r$ the first term on the right is absorbed, and $\sum_d(\vartheta\,T_{k,d})^4=O(r)=O(\vartheta^4)$. This is the last bound in \eqref{eq:contactbounds}. Now \eqref{eq:EversusT} gives $|E_{de}-c_e|=O(\vartheta)$ in all rounds, and then \eqref{eq:quartic} gives $|H_{de}|=O(\vartheta^4)=O(r)$. Finally \eqref{eq:opposite} for $e=0$ and for $e=3$ gives $|a_0|+|a_1|=O(r)$.

\emph{Step 5: the consequences.} By \eqref{eq:contactbounds}, \eqref{eq:lowdigits} and Step~1, in a round of type $e$ the argument and the value of each link are now within $O(\vartheta)$ of the same $c_e$. So $|s_{k,j}|=O(\vartheta)$ at one point, and $\|s_{k,j}'\|_\infty\le C_*\vartheta^3\le\vartheta^2$ gives \eqref{eq:sbetter}. In particular $|d_j^*|+|b_j^*|=O(\vartheta)$. Since $a_0=O(r)$ and $P_j-1=O(C_*\vartheta^3)$, the formula for $a_0$ in \eqref{eq:aux} gives \eqref{eq:roundsum}, with a constant which may depend on $C_*$.
\end{proof}

\subsection{Forming and estimating the next links}\label{subsec:nextlinks}
We first show that the low visits of the periodic orbit are solutions of the cells of Section~\ref{sec:links}. Then we form the links of level $k+1$, and we compute their displacements at the center of each interval.

\begin{lemma}[The low visits are cells]\label{lem:lowcells}
Assume $(\mathrm I_k)$, \eqref{eq:good} and \eqref{eq:sgood} at level $k$, and let $r$ be small. Then every low visit is the solution of the cell of Lemma~\ref{lem:cell} on the regular branch through its contact, for its own scalar input and its own stable inputs.
\end{lemma}

\begin{proof}
Consider the low visit $d$ in a round of type $e$, and let $E_0:=E_{de}$. The stable inputs of this visit are allowed inputs of the cell. Indeed the old links give $\sR_d,\sL_{d+1}$, which are bounded by 8 by the normalization at the midpoint and the bounds \eqref{eq:maintained}. We keep them fixed. Let $\mathbf w^0(E)$ be the scaled comparison solution, parametrized by $E$ as in Lemma~\ref{lem:ballsize}, with the scalar input $x^0(E)=1-o_t/h_k-\Xi_t^0(E)$, and let $\mathbf w^{\rm act}$ be the scaled unknowns of the actual visit.

By Step~2 in the proof of Lemma~\ref{lem:classify}, the actual $\Xi$ is within $O(\vartheta^9)$ of the unperturbed point at $E_0$, and so is the comparison solution at $E_0$. For the auxiliary unknowns, \eqref{eq:auxswitch}, \eqref{eq:switchnominal} and the choices in Section~\ref{subsec:parameters} give
\[
 \frac{\fp-\cP(o,0)}{h_k}=D_{\fa}\cP_f\,\Xi+O\Bigl(r^{40}+\Bigl(\frac\Lambda\beta\Bigr)^k\Bigr),
\]
where $\cP_f$ is the affine function \eqref{eq:switchnominal}. Thus $|\mathbf w^{\rm act}-\mathbf w^0(E_0)|=O(\vartheta^9)$. By \eqref{eq:weakt} the actual scalar input $x$ satisfies $|x-x^0(E_0)|=O(\vartheta^9)$ as well. Since $(x^0)'\ge r/2$ by \eqref{eq:slopeE}, and since $E_0$ is in the interior of the arc with a fixed margin, there is $E'$ with $x^0(E')=x$ and
\[
 |E'-E_0|\le C\,\frac{\vartheta^9}r=C\vartheta^5,\qquad|\mathbf w^{\rm act}-\mathbf w^0(E')|\le C\vartheta^5=o(r).
\]
So the actual solution lies inside the uniqueness ball of radius $c_{\rm loc}r$ of Lemma~\ref{lem:ballsize}, at the same scalar input. This proves the lemma. The argument allows the components of $o/h_k$ other than $o_t,o_v$ to be unbounded.
\end{proof}

\begin{lemma}[The links of level $k+1$]\label{lem:nextlinks}
Assume $(\mathrm I_k)$, \eqref{eq:good} and \eqref{eq:sgood} at level $k$. Then $(\mathrm I_{k+1})$ holds, and the links of level $k+1$ satisfy the second and the third bound in \eqref{eq:sgood}, if $C_*$ is large and then $r$ is small.
\end{lemma}

\begin{proof}
\emph{The comparison.} For each type $e$ we form the comparison \eqref{eq:transfer} on all of $I_e$. It starts at the interval coordinate $w=(q/r)y'$ for $y'\in I_e$, it uses the functions $w\mapsto w+s_{k,j}(w)$ of the 4 links, with the branches \eqref{eq:regulararc} in between, and it converts its last value $w'$ to $x'=1-(r/p)(1-w')$. By \eqref{eq:sbetter}, \eqref{eq:regulararc} and \eqref{eq:quartic}, every intermediate argument is $c_e+O(\vartheta)$. So the arguments have a fixed margin inside the regular arcs in the interval coordinates, also on the larger intervals. Only the intermediate arguments have to lie in their domains. We do not require yet that the last value lies in the new interval.

\emph{The slopes.} For $|E-c_e|=O(\vartheta)$ the cells in the interval coordinates have first derivative $1+O(\vartheta^3)$ and second derivative $O(\vartheta^2)$, by \eqref{eq:quartic} and \eqref{eq:regulararc}--\eqref{eq:jetsmooth}. Hence the comparison function $f_j$ of the cell $j$, in the scalar variables of \eqref{eq:transfer}, satisfies
\begin{equation}\label{eq:fjbounds}
 f_j'=\frac{\ell_{j+1}}{\ell_j}\bigl(1+O(\vartheta^3)\bigr),\qquad|f_j''|\le C\,\frac{\ell_{j+1}}{r\ell_j^2}\,\vartheta^2\le C\vartheta^{-2} .
\end{equation}
The ratio $\ell_{j+1}/\ell_j$ is at most $\ell_*\le1+1/80$. We first use fixed small arcs on which the slope bound \eqref{eq:slopes} holds with a strict margin, which is possible by $H_d'(c_e)=0$ and \eqref{eq:regulararc}--\eqref{eq:jetsmooth}. On these arcs $|f_j''|\le C/r$, which is enough for Proposition~\ref{prop:round}. All intermediate arguments of the comparison have margins of order $r$ in the scalar coordinates. So Proposition~\ref{prop:round} gives a link on $I_e$, and by \eqref{eq:chainerror} with \eqref{eq:tolerances} all solved arguments are within $O(r^{27})$ of the comparison arguments in the interval coordinates, also for varying free ends. Hence the sharper bound in \eqref{eq:fjbounds} can be used in \eqref{eq:roundhessian}. In this order of the argument we do not assume anything about the solved arguments before the solution is constructed.

\emph{The representation.} Consider a round of type $e$ of the periodic orbit. Its outer variables satisfy \eqref{eq:roundboundary} by the change of level in \eqref{eq:linkin}, and its outer free ends are bounded by $C(\Sigma/\delta)^{k+1}$. For the inner triples, $(\mathrm I_k)$ gives the stable outputs of the old links, \eqref{eq:fastcross} bounds the free ends, and Lemma~\ref{lem:lowcells} identifies each low visit with its cell. Thus the actual chain is an admissible solution of \eqref{eq:round}. By the uniqueness in Proposition~\ref{prop:round}(i), it is the constructed link, including both stable outputs. Since $\cV_{k+1}$ is nonempty by \eqref{eq:quarter}, this proves $(\mathrm I_{k+1})$.

\emph{The derivative.} In the comparison, the derivatives of the links differ from $1+g_j$ by $O(C_*\vartheta^6)$, by the bound for $s_{k,j}''$. Their product is $1+a_1+O(C_*\vartheta^6)=1+O(r)$ by Lemma~\ref{lem:contact}. The derivatives of the 3 cells in the interval coordinates have the product $1+O(\vartheta^3)$. The 2 conversions at the ends contribute $q/p=1+O(r^{29})$, and the error of the first derivative in the comparison is less than $r^{10}$. Hence $\|s_{k+1,e}'\|_\infty\le C\vartheta^3$.

\emph{The Hessian.} By \eqref{eq:roundhessian} with \eqref{eq:fjbounds} at the solved arguments, and since $q^2/p\le8r=8\vartheta^4$,
\[
 \|D^2\mathfrak F_{k+1,e}\|_\infty\le C\vartheta^4\bigl(C_*\vartheta^2+\vartheta^{-2}+1\bigr)\le C_1\vartheta^2+C_2C_*\vartheta^6 .
\]
The constants in the last 2 bounds do not depend on $C_*$, if $r$ is small depending on $C_*$. Choosing $C_*\ge2\max(C,C_1)$ and then $r$ small, we get the second and the third bound in \eqref{eq:sgood} at level $k+1$.
\end{proof}

It remains to prove the first bound in \eqref{eq:sgood} at level $k+1$. Put
\begin{equation}\label{eq:DH}
 D_k:=\bigl(\ell_es_{k,e}(0)\bigr)_{e=0}^3\in\R^4,\qquad H_k^*:=\sum_{d=0}^2\frac{\gamma_dT_{k,d}^4}{\ell_{d+1}}\ge0 .
\end{equation}
The following expansion separates the 2 effects of the ovals. The contact of order 4 gives the nonnegative number $H_k^*$ times the fixed vector $\kappa$. The first variation gives the response \eqref{eq:response}.

\begin{lemma}[The displacements of the new links]\label{lem:mainexp}
Under the assumptions of Lemma~\ref{lem:nextlinks} put $A_k:=a_0/r$ and $B_k:=(1-r)a_1/r$, with the numbers $a_0,a_1$ of \eqref{eq:aux}. These are bounded, and
\begin{align}
 D_{k+1}&=A_k\one+B_kc+H_k^*\kappa+\vartheta\,\cM(z_k;\Phi_k)+\cE_k,\label{eq:mainexp}\\
 \|\cE_k\|_\infty&\le C\Bigl(\vartheta\max_{d\le2}|T_{k,d}|^5+\vartheta^2\Bigr).\label{eq:rem}
\end{align}
\end{lemma}

\begin{proof}
In this proof the constants may depend on $C_*$. The numbers $A_k,B_k$ are bounded by \eqref{eq:contactbounds}. Fix $e$. We run the comparison in the proof of Lemma~\ref{lem:nextlinks} from the center $y'=\psi_e(0)=c_e^r$ of $I_e$. Denote by $w_{\rm in}=(q/r)c_e^r$ its first interval coordinate and by $w_{\rm out}$ its last one. By Proposition~\ref{prop:round}(ii) the result of the comparison differs from
\[
 \mathfrak F_{k+1,e}(c_e^r,0,0)=c_e^r+r\ell_es_{k+1,e}(0)
\]
by less than $r^{10}$. The conversions at the 2 ends change the numbers by $O(r^{29})$, since $p/r$ and $q/r$ are $1+O(r^{29})$. Hence
\begin{equation}\label{eq:centerdisplacement}
 \frac{w_{\rm out}-w_{\rm in}}r=\ell_es_{k+1,e}(0)+O(r^9)=(D_{k+1})_e+O(r^9).
\end{equation}

The comparison has the same structure as a round: 4 links and 3 cells between them. So the identity \eqref{eq:aux} holds for it, with the same coefficients $a_0,a_1$, where now $\omega_j=O(\vartheta^6)$, and
\[
 \varpi_d=\frac{(1-r)H_d(E_d)}{\ell_{d+1}}+r\vartheta\,j_{de,k}(E_d)
\]
by \eqref{eq:regulararc}. Here $E_d$ is the value of $E$ in the cell $d$. By the proof of Lemma~\ref{lem:nextlinks} we have $E_d-c_e=O(\vartheta)$, so $\varpi_d=O(\vartheta^4)=O(r)$. By \eqref{eq:sgood} the displacement of link $j$ is $d_j^*+O(\vartheta^3)$. So the interval coordinate before the cell $d$ is $c_e+\sum_{j\le d}d_j^*+\sum_{j<d}b_j^*+O(\vartheta^3)$, and \eqref{eq:Earg} and \eqref{eq:Td} give
\[
 E_d-c_e=\vartheta\,T_{k,d}+O(\vartheta^3).
\]
Since $r=\vartheta^4$ and $T_{k,d}$ is bounded, it follows from \eqref{eq:quartic} that
\[
 \frac{H_d(E_d)}r=\gamma_d\kappa_eT_{k,d}^4+O\bigl(\vartheta^2+\vartheta|T_{k,d}|^5\bigr).
\]
By \eqref{eq:jetsmooth} we have $\vartheta\,j_{de,k}(E_d)=\vartheta\,j^*_{de,k}+O(\vartheta^2)$. In sum
\begin{equation}\label{eq:varpiexpansion}
 \frac{\varpi_d}r=\frac{\gamma_d\kappa_eT_{k,d}^4}{\ell_{d+1}}+\vartheta\,j^*_{de,k}+O\bigl(\vartheta^2+\vartheta|T_{k,d}|^5\bigr).
\end{equation}

Now we divide \eqref{eq:aux} by $r$. By \eqref{eq:centerdisplacement} the left side is $(D_{k+1})_e+O(r^9)$. Since $w_{\rm in}=(1-r)c_e+O(r^{29})$, the first 2 terms on the right give $A_k+B_kc_e+O(r^{29})$. The weights $P_j=1+O(\vartheta^3)$ may be replaced by $1$ in front of the bounded numbers $\varpi_j/r$, and $\omega_j/r=O(\vartheta^2)$. By the definition of $j^*_{de,k}$ we have $\sum_dj^*_{de,k}=\cM_e(z_k;\Phi_k)$. Together with \eqref{eq:varpiexpansion} and \eqref{eq:DH} this proves \eqref{eq:mainexp} and \eqref{eq:rem}.
\end{proof}

\begin{lemma}[The digit differences vanish]\label{lem:differences}
Under the assumptions of Lemma~\ref{lem:nextlinks} we have $\|s_{k+1,e}\|_\infty\le\varepsilon_1$ for all $e$. So \eqref{eq:sgood} holds at level $k+1$.
\end{lemma}

\begin{proof}
For each $e$ we choose one round of type $e$ of the periodic orbit, and we write its 2 ends as $y'=\psi_e(w_-)$ and $x'=\psi_e(w_+)$, as in \eqref{eq:roundends}. There are indices $j_e$ and $i_e$ such that $w_-$ is within $2\Delta$ of $c_{j_e}$ and $w_+$ is within $2\Delta$ of $c_{i_e}$. By $(\mathrm I_{k+1})$ the link of level $k+1$ on $I_e$ sends $y'$ to $x'$. By Lemma~\ref{lem:nextlinks} and the bound for the free ends,
\[
 w_+-w_-=s_{k+1,e}(w_-)+O(r^9)=s_{k+1,e}(0)+O(\vartheta^3).
\]
Hence, for small $r$,
\[
 \bigl|(D_{k+1})_e-\ell_e(c_{i_e}-c_{j_e})\bigr|\le10\Delta .
\]
On the other hand, the last 2 terms in \eqref{eq:mainexp} are $O(\vartheta)$ by \eqref{eq:good}, \eqref{eq:contactbounds} and \eqref{eq:rem}. So the vector $D_{k+1}$ is within $O(\vartheta)$ of $\spn\{\one,c,\kappa\}=N_0$, and the vector $(\ell_e(c_{i_e}-c_{j_e}))_e$ has distance at most $12\Delta$ from $N_0$. By the choice of $\Delta$ in Section~\ref{subsec:parameters} this vector is zero. So $|(D_{k+1})_e|\le10\Delta$. Since $100\Delta<\varepsilon_1$ and $\|s_{k+1,e}'\|_\infty\le C\vartheta^3$, we get $\|s_{k+1,e}\|_\infty\le\varepsilon_1$ on the whole interval.
\end{proof}

In sum, if the level $k$ is good, and if $(\mathrm I_k)$ and \eqref{eq:sgood} hold at level $k$, then $(\mathrm I_{k+1})$ and \eqref{eq:sgood} hold at level $k+1$, and $0<|\cV_{k+1}|=|\cV_k|/4$. We did not use that the level $k+1$ is good.

\subsection{The angular test at the first failure}\label{sec:firstfailure}
A related use of a first failure occurs in the auxiliary construction of Guti\'errez \cite[Proposition~2.2]{G}. He excludes closed orbits when a sequence of connection conditions holds up to one level and fails at the next level. Here we track the rescaled errors of the switch. We look a fixed number of levels back from their first failure, and then we let this number tend to infinity.

We now prove Proposition~\ref{prop:nocycle}. Suppose that it fails. Then there are a sequence $r\to0$, diffeomorphisms $g$ in the neighborhoods of $f$ fixed in Section~\ref{subsec:parameters}, and nonempty cyclic lists of bounded visits of $g$. The periods and the perturbations may vary along the sequence. The quantities \eqref{eq:phik} and \eqref{eq:uv} are defined at every level, independently of the list.

\emph{The first failure.} If all levels were good, then \eqref{eq:quarter} would hold for every $k\ge1$, and the positive integer $|\cV_1|$ would be divisible by every power of $4$. This is impossible. Thus for each list there is a first level $k_*$ which is not good. By Section~\ref{subsec:parameters}, $k_*\to\infty$ along the sequence. All levels $k<k_*$ are good, so the results of Sections~\ref{subsec:rounds}--\ref{subsec:nextlinks} hold at these levels. By \eqref{eq:enlarged} the rescaled data $\Phi,\mathsf U,\mathsf V$ are bounded also at the level $k_*$.

\emph{The 2 exact relations.} For $k<k_*$ put
\[
 E_k^*:=\mathsf V_k\mathbf e_0-\mathsf U_k\mathbf e_3\in\R^4,
\]
where $\mathbf e_j$ is the $j$-th coordinate vector. We extend \eqref{eq:Td} by
\[
 T_{k,-1}:=0,\qquad T_{k,3}:=\vartheta^{-1}\Bigl(\sum_{j=0}^3d_j^*+\sum_{j=0}^2b_j^*\Bigr)=O(\vartheta^3),
\]
where the bound is \eqref{eq:roundsum}. Taking first differences in \eqref{eq:Td} and using \eqref{eq:roundnotation}, we get
\begin{equation}\label{eq:translations}
 \frac{D_k}\vartheta=(\mathsf U_k-\mathsf V_k)\one+E_k^*+\bigl(\ell_d(T_{k,d}-T_{k,d-1})\bigr)_{d=0}^3 .
\end{equation}
Indeed, for $1\le d\le2$ we have $T_{k,d}-T_{k,d-1}=\vartheta^{-1}d_d^*+(\mathsf V_k-\mathsf U_k)/\ell_d$. For $d=0$ the term with $\mathsf V_k$ is absent, and for $d=3$ the term with $\mathsf U_k$ is absent. These are the 2 corrections in $E_k^*$.

Let $k=k_*-i$ for a fixed integer $i\ge2$, and put
\[
 \mathsf Z_k:=\frac{D_{k+1}}\vartheta-\cM(z_k;\Phi_k)-\frac{\cE_k}\vartheta .
\]
By \eqref{eq:mainexp} we have $\vartheta\mathsf Z_k=A_k\one+B_kc+H_k^*\kappa$. We use the row $\alpha$ of Lemma~\ref{lem:digits}, which vanishes on $\one,c,\kappa$, and the row $\alpha'$ of \eqref{eq:alphaprime}, which vanishes on $\one,c$ and is positive on $\kappa$. This gives the exact relations
\begin{equation}\label{eq:endpoints}
 \alpha\cdot\mathsf Z_k=0,\qquad\vartheta\,\alpha'\cdot\mathsf Z_k=H_k^*\,\alpha'\cdot\kappa\ge0 .
\end{equation}
Since $k+1<k_*$, the vector $D_{k+1}/\vartheta$ is bounded by \eqref{eq:sbetter}. The numbers $T_{k,d}$ are bounded, so \eqref{eq:rem} bounds $\cE_k/\vartheta$, and $\mathsf Z_k$ is bounded. Then the second relation in \eqref{eq:endpoints} gives $H_k^*=O(\vartheta)$. Since all weights in \eqref{eq:DH} are positive, we obtain
\begin{equation}\label{eq:smallT}
 T_{k,d}=O(\vartheta^{1/4})\quad(d\le2),\qquad\frac{\cE_k}\vartheta=O(\vartheta),\qquad\frac{D_k}\vartheta=(\mathsf U_k-\mathsf V_k)\one+E_k^*+O(\vartheta^{1/4}).
\end{equation}
The last 2 estimates follow from \eqref{eq:rem} and \eqref{eq:translations}.

\emph{The limit.} We pass to a subsequence along which $(z_{k_*},\Phi_{k_*},\mathsf U_{k_*},\mathsf V_{k_*})$ converges, and we denote the limit by
\[
 \bigl(z,\ (\mu,J,\rho),\ \mathsf U,\ \mathsf V\bigr).
\]
Since the level $k_*$ is not good,
\begin{equation}\label{eq:contradiction}
 \max\bigl\{|(\mu,J,\rho)|,\ |\mathsf U|+|\mathsf V|\bigr\}\ge1 .
\end{equation}
We claim that for every fixed $i\ge0$ the data at the level $k_*-i$ converge as well, with the limits
\begin{equation}\label{eq:backwards}
 z^{(i)}=O^{-i}z,\qquad\Phi^{(i)}=\bigl(b^{2i}\mu,\ (-b)^iJ,\ \rho\bigr),\qquad\bigl(\mathsf U^{(i)},\mathsf V^{(i)}\bigr)=(-b)^i(\mathsf U,\mathsf V).
\end{equation}
Indeed, by \eqref{eq:phik} and \eqref{eq:uv}, one step backwards multiplies $\mu_k$ by $\beta^2$, it multiplies $J_k$, $\mathsf u_k$ and $\mathsf v_k$ by $-\beta$, and it applies $O_Q^{-1}$ to $z_k$. We have $\beta\to b$ and $O_Q\to O$. For the third component of $\Phi$ we use that, at every level $k$ in this range,
\[
 \frac{\rho_{k-1}-\rho_k}{\vartheta^9}=\frac{1+\rho_k}{\vartheta^9}\Bigl(\frac\beta{\widehat\beta}-1\Bigr)=O(r^{30}\vartheta^{-9})\longrightarrow0 .
\]

Let $i\ge3$ and $k=k_*-i$. Then \eqref{eq:smallT} holds at the levels $k$ and $k+1$. So $\cE_k/\vartheta=o(1)$ and $D_{k+1}/\vartheta=(\mathsf U_{k+1}-\mathsf V_{k+1})\one+E_{k+1}^*+o(1)$. Moreover $\alpha\cdot E_{k+1}^*=\alpha_0\mathsf V_{k+1}-\alpha_3\mathsf U_{k+1}$ and $\alpha'\cdot E_{k+1}^*=\alpha_0'\mathsf V_{k+1}$. We put
\[
 \mathsf S:=\alpha_0\mathsf V-\alpha_3\mathsf U
\]
and pass to the limit in \eqref{eq:endpoints}. Since $\alpha\cdot\one=\alpha'\cdot\one=0$, we get, for all $i\ge3$,
\begin{align}
 \alpha\cdot\cM\bigl(O^{-i}z;\ b^{2i}\mu,\ (-b)^iJ,\ \rho\bigr)&=(-b)^{i-1}\,\mathsf S,\label{eq:limit1}\\
 \alpha'\cdot\cM\bigl(O^{-i}z;\ b^{2i}\mu,\ (-b)^iJ,\ \rho\bigr)&\le\alpha_0'(-b)^{i-1}\,\mathsf V.\label{eq:limit2}
\end{align}

\emph{The 3 errors vanish.} The rotation in \eqref{eq:limit1} is the unperturbed rotation $O$. Let $z'$ be any unit vector. By Section~\ref{subsec:clocks} there is a sequence $i\to\infty$ with $O^{-i}z\to z'$. Recall that $\cM$ is linear in $(\mu,J,\rho)$ and continuous in the direction. Along this sequence all terms of \eqref{eq:limit1} tend to zero except the term with $\rho$. So
\[
 \rho\sum_{e=0}^3\alpha_e\sum_{d=0}^2L_{dez'}\,G_z(\cA_{dez'})z'=0\qquad\text{for all unit vectors }z',
\]
and Proposition~\ref{prop:quadrics}(3c) gives $\rho=0$. Now we divide \eqref{eq:limit1} by $(-b)^i$. The term with $\mu$ still tends to zero, and by \eqref{eq:response} we get
\[
 \cR_{z'}(J)=\sum_{e=0}^3\alpha_e\sum_{d=0}^2L_{dez'}\,J\cA_{dez'}=b^{-1}\mathsf S\qquad\text{for all unit vectors }z' .
\]
By Proposition~\ref{prop:quadrics}(3a), $J$ is a translation and the constant is zero. Since $J\in\cJ$, we get $J=0$, and $\mathsf S=0$. Finally we divide the remaining identity by $b^{2i}$ and get $\sum_e\alpha_e\sum_dL_{dez'}\mu=0$ for all $z'$, so $\mu=0$ by Proposition~\ref{prop:quadrics}(3b).

\emph{The 2 shifts vanish.} The left side of \eqref{eq:limit2} is now zero. For $i=3$ and $i=4$ we get $\alpha_0'b^2\mathsf V\ge0$ and $-\alpha_0'b^3\mathsf V\ge0$, where $\alpha_0'>0$. So $\mathsf V=0$. Then $\mathsf S=0$ and $\alpha_3\ne0$ give $\mathsf U=0$. This contradicts \eqref{eq:contradiction}, and Proposition~\ref{prop:nocycle} is proved. \qed

\medskip
The negative sign of the factor $-b$ of the scalar clock is used in the last step: the 2 shifts change their sign from one level to the next, while the term with $H_k^*$ keeps its sign.

\section{The real zero set of the 12 quadrics}\label{sec:real}

In this section and in Section~\ref{sec:detection} we prove Proposition~\ref{prop:quadrics}. The notation is local to these 2 sections. In particular $z=(u,v)$ denotes the plane clock, and $x,y$ denote 2 of the variables below. In this section we prove parts (1) and (2) of the proposition, for all systems in a nonempty open subset of a linear space of systems. This freedom in the coefficients is used in Section~\ref{sec:detection}, where we add part (3).

We first construct a curve for each pair $(d,e)$ in 7 variables (Section~\ref{subsec:seven}). The quadratic equation which determines its shape contains a square. Along the line $H=0$ the expression which is squared is itself a quadratic polynomial with a double zero. This gives the contact of order 4. Then we introduce 6 more entries, so that the direction of the clock can vary without changing the observed curve (Section~\ref{subsec:lift}).

\subsection{A row of 7 variables}\label{subsec:seven}
We work in the chart $h=1$. All equations will be made homogeneous of degree 2 with $h$ at the end. We use the 7 variables
\[
 x,\ y,\ C,\ D,\ A_1,\ A_2,\ P ,
\]
and we call a point with these coordinates a \emph{row}. Recall that $\sum_eC_e=0$ by \eqref{eq:digits}. So $\prod_e(C-C_e)=C^4-a_2C^2-a_1C-a_0$, where $a_0,a_1,a_2$ are polynomials in $C_0,C_1,C_2$ with integer coefficients. The first 4 equations are
\begin{equation}\label{eq:firstfour}
 x^2=x,\qquad y^2=y,\qquad C^2=D,\qquad D^2=a_0+a_1C+a_2D .
\end{equation}
So $x,y\in\{0,1\}$ and $C$ is one of the 4 numbers $C_e$. The pairs $(x,y)=(0,0),(1,0),(0,1)$ are called the \emph{types} $d=0,1,2$. The pair $(1,1)$ will be excluded in Section~\ref{subsec:lift}. Every function of the type is extended as an affine function of $(x,y)$. Recall $\lambda_0=1/\ell_*$, and put
\[
 a_*:=\frac1{1+\lambda_0},\qquad M:=\begin{pmatrix}1&\ell_*\\ \ell_*&1\end{pmatrix},\qquad\mathsf F(A):=\bigl(A_1^2+\lambda_0A_1A_2,\ A_2^2+\lambda_0A_1A_2\bigr)
\]
for $A=(A_1,A_2)^\tr$, and
\[
 \mathsf r_0:=(1,0),\qquad\mathsf r_1:=(a_*,a_*),\qquad\mathsf r_2:=(0,1),\qquad B_d:=\mathsf F(A)-2CA+\mathsf r_dD .
\]
A direct computation gives
\begin{equation}\label{eq:rd}
 \mathsf F(\mathsf r_d)=\mathsf r_d,\qquad M\mathsf r_d=(\ell_d,\ell_{d+1})^\tr .
\end{equation}
Choose $\mathsf g_2$ close to $17/16$. For $\mathsf g=(\mathsf g_1,\mathsf g_2):=(1,\mathsf g_2)$ and $\mathsf f_0:=(1,0)$ put
\[
 \pi_d:=-\frac{\mathsf f_0\cdot\mathsf r_d}{2\,\mathsf g\cdot\mathsf r_d},\qquad\psi:=1+D,\qquad\widehat{\psi^2}:=1+2D+a_0+a_1C+a_2D .
\]
So $\widehat{\psi^2}=\psi^2$ on \eqref{eq:firstfour}. With a small $\tau>0$, the last 2 equations are
\begin{equation}\label{eq:shape}
\begin{aligned}
 \mathsf G_1&:=\mathsf g\cdot B_d+\tau\pi_d\widehat{\psi^2}-\psi P=0,\\
 \mathsf G_2&:=P^2+\tau\,\mathsf f_0\cdot B_d-\tau^2\pi_d^2\widehat{\psi^2}=0,
\end{aligned}
\end{equation}
where $\pi_d^2$ is extended separately as an affine function of the type. We call them the \emph{shape equations}. The linear observations are
\begin{equation}\label{eq:forms}
\begin{gathered}
 X_0:=c_1x+c_2y,\qquad Y_0:=c_1+(c_2-c_1)x+(1-c_1)y,\\
 (X_1,Y_1)^\tr:=\mathsf w^{-1}MA+m_0(\ell_d,\ell_{d+1})^\tr ,
\end{gathered}
\end{equation}
where inside $X_1,Y_1$ we use the affine extensions $\ell_d=1+(\ell_*-1)(x+y)$ and $\ell_{d+1}=\ell_*-(\ell_*-1)y$. After the homogenization these are linear forms in $h,hx,hy,hA$. On the 3 types $X_0=c_d$ and $Y_0=c_{d+1}$. For a fixed type we put
\[
 E:=m_0+\frac{(MA)_1}{\mathsf w\,\ell_d},\qquad H:=\frac{(MA)_2}{\mathsf w}-\ell_{d+1}(E-m_0),
\]
so that $X_1=\ell_dE$ and $Y_1=\ell_{d+1}E+H$.

Below we need that some combinations of the 2 components of $\mathsf F$ are positive definite. The form $\eta_1\mathsf F_1+\eta_2\mathsf F_2$ has the matrix with the diagonal entries $\eta_1,\eta_2$ and the other 2 entries $\lambda_0(\eta_1+\eta_2)/2$. So it is positive definite if $\eta_1,\eta_2>0$ and
\begin{equation}\label{eq:definite}
 4\eta_1\eta_2>\lambda_0^2(\eta_1+\eta_2)^2 .
\end{equation}
This holds for $\eta=\mathsf g$. Indeed, at $\mathsf g_2=17/16$ and $\lambda_0=101/102$ we have $\frac{17}4>\bigl(\frac{101}{102}\cdot\frac{33}{16}\bigr)^2$, and our parameters are close to these values. It also holds for $\eta=(1,1)$ and for $\eta=(2-\lambda_0,\lambda_0)$, $(\lambda_0,2-\lambda_0)$, since $\lambda_0<1$.

\begin{lemma}[The curves]\label{lem:ovals}
Fix a type $d$ and a root $C=C_e$, and let $\tau>0$ be small. Then the real solutions of \eqref{eq:firstfour}--\eqref{eq:shape} with this type and this root form one regular closed curve. The 6 equations have rank 6 on it. In the coordinates $(E,H)$ the curve lies in the disk of radius $C\sqrt\tau$ about $(c_e,0)$. On the curve $H$ has the sign of $C_e$, except at the point $(c_e,0)$, where
\begin{equation}\label{eq:quartic2}
 H=\gamma_d\kappa_e(E-c_e)^4+O(|E-c_e|^5),\qquad\gamma_d:=\frac{\mathsf w^4(\mathsf g\cdot\mathsf r_d)^2}{\sigma_d^*}>0,\qquad\kappa_e=\frac1{\tau C_e\psi_e^2} ,
\end{equation}
with $\sigma_d^*$ defined in \eqref{eq:sigmadelta}. Moreover $|E-c_e|^4\le C|H|$ on the curve.
\end{lemma}

Figure~\ref{fig:oval} shows the shape of the curve and the argument which we use for the first statement.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.2cm,y=3.1cm,>=Stealth,font=\small]
\draw[->,thin] (-0.92,0)--(0.98,0) node[right] {$E-c_e$};
\draw[->,thin] (0,-0.16)--(0,1.32) node[above] {$H$};
\foreach \p/\t in {74/1.72,100/1.55,124/1.38,150/1.27,210/1.27,236/1.38,260/1.55,286/1.72}{
  \draw[black!55,very thin] (0,0)--({\t*0.5*sin(\p)},{\t*0.25*(1-cos(\p))^2});
}
\draw[semithick,domain=0:360,samples=181,variable=\p] plot ({0.5*sin(\p)},{0.25*(1-cos(\p))^2});
\foreach \p in {74,100,124,150,180,210,236,260,286}
  \draw[fill=white] ({0.5*sin(\p)},{0.25*(1-cos(\p))^2}) circle (2pt);
\fill (0,0) circle (2.6pt);
\node[below left] at (-0.01,-0.01) {contact};
\end{tikzpicture}
\caption{The curve of Lemma~\ref{lem:ovals} for a digit with $C_e>0$, in the limit $\tau\to0$ and in the scaled coordinates $(E-c_e)/\sqrt\tau$ and $H/\tau$. It touches the line $H=0$ only at the contact, which is the black point, and the contact has order 4. Each ray from the contact into the half plane $H>0$ meets the curve in exactly one other point.}
\label{fig:oval}
\end{figure}

\begin{proof}
Put $\mathsf e:=E-c_e$ and $v_*:=M^{-1}(0,1)^\tr$. By the definition of $E$ and $H$ and by \eqref{eq:rd}, \eqref{eq:mean} we have
\[
 A=\mathsf w(E-m_0)\,\mathsf r_d+\mathsf wHv_*=C_e\mathsf r_d+a',\qquad a':=\mathsf w\,(\mathsf e\,\mathsf r_d+Hv_*).
\]
\emph{Step 1: the equation of the curve.} Since $\mathsf F$ is quadratic and $\mathsf F(\mathsf r_d)=\mathsf r_d$, we have $D\mathsf F(\mathsf r_d)\mathsf r_d=2\mathsf r_d$, and with $D=C_e^2$,
\begin{align*}
 B_d&=C_e^2\mathsf r_d+C_eD\mathsf F(\mathsf r_d)a'+\mathsf F(a')-2C_e^2\mathsf r_d-2C_ea'+C_e^2\mathsf r_d\\
 &=\mathsf F(a')+C_e\bigl(D\mathsf F(\mathsf r_d)-2I\bigr)a'=\mathsf F(a')+C_eH\,b_d,\qquad b_d:=\mathsf w\bigl(D\mathsf F(\mathsf r_d)-2I\bigr)v_* .
\end{align*}
We eliminate $P$ from \eqref{eq:shape}, with $\widehat{\psi^2}=\psi_e^2$. Multiplying the second equation by $\psi_e^2$ and substituting $\psi_eP=\mathsf s+\tau\pi_d\psi_e^2$ with $\mathsf s:=\mathsf g\cdot B_d$, we get
\begin{equation}\label{eq:reducedoval}
 \Phi_{de}(\mathsf e,H):=\mathsf s^2+T_e\,w_d^*\cdot B_d=0,\qquad T_e:=\tau\psi_e^2,\qquad w_d^*:=\mathsf f_0+2\pi_d\mathsf g,\qquad w_d^*\cdot\mathsf r_d=0 .
\end{equation}
\emph{Step 2: signs.} Put
\begin{equation}\label{eq:sigmadelta}
 \sigma_d^*:=-w_d^*\cdot b_d,\qquad\delta_d^*:=\mathsf g\cdot b_d .
\end{equation}
We have $v_*=(\ell_*,-1)^\tr/(\ell_*^2-1)$, and for $d=0,1,2$ the vectors $b_d$ are positive multiples of
\[
 (-\lambda_0,\,2-\lambda_0),\qquad(-1,\,1),\qquad(\lambda_0-2,\,\lambda_0),
\]
while $w_d^*$ is a positive multiple of $(\mathsf r_{d,2},-\mathsf r_{d,1})$. Since $(\mathsf g_1+\mathsf g_2)\lambda_0$ is close to $\frac{33}{16}\cdot\frac{101}{102}>2$, it is larger than $2$, and both numbers in \eqref{eq:sigmadelta} are positive for every $d$. The vector
\[
 \eta_d:=\mathsf g+\frac{\delta_d^*}{\sigma_d^*}\,w_d^*
\]
satisfies $\eta_d\cdot b_d=0$ and $\eta_d\cdot\mathsf r_d=\mathsf g\cdot\mathsf r_d>0$. So it is a positive multiple of $(2-\lambda_0,\lambda_0)$, $(1,1)$ or $(\lambda_0,2-\lambda_0)$, respectively, and the quadratic form $\eta_d\cdot\mathsf F$ is positive definite by \eqref{eq:definite}. Hence on every real solution, by \eqref{eq:reducedoval},
\[
 c|a'|^2\le\eta_d\cdot\mathsf F(a')=\eta_d\cdot B_d=\mathsf s-\frac{\delta_d^*\,\mathsf s^2}{\sigma_d^*T_e} .
\]
It follows that
\[
 0\le\mathsf s=O(\tau),\qquad a'=O(\sqrt\tau),\qquad\delta_d^*C_eH=\mathsf s-\mathsf g\cdot\mathsf F(a')=O(\tau).
\]
In particular $|E-c_e|+|H|\le C\sqrt\tau$. Next, the cross term in $\mathsf F(a')$ is $\mathsf w^2\mathsf eH\,D\mathsf F(\mathsf r_d)v_*$, and $w_d^*\cdot\mathsf r_d=0$. So $w_d^*\cdot\mathsf F(a')$ is divisible by $H$, and
\[
 w_d^*\cdot B_d=H\bigl(-C_e\sigma_d^*+O(\sqrt\tau)\bigr).
\]
Since the left side is $-\mathsf s^2/T_e\le0$, the number $H$ is zero or has the sign of $C_e$. At $H=0$ we have $\mathsf s=\mathsf w^2(\mathsf g\cdot\mathsf r_d)\mathsf e^2$, and \eqref{eq:reducedoval} gives $\mathsf s=0$. So the only point with $H=0$ is $\mathsf e=0$.

\emph{Step 3: the contact.} At $(\mathsf e,H)=(0,0)$ the derivative of $\Phi_{de}$ in $H$ is $-T_eC_e\sigma_d^*\ne0$. By the implicit function theorem the curve is a graph $H=H(\mathsf e)$ near this point, and substituting $\mathsf s=\mathsf w^2(\mathsf g\cdot\mathsf r_d)\mathsf e^2+O(|H|)$ we get \eqref{eq:quartic2}.

\emph{Step 4: one regular closed curve.} By Step~2, all points of the curve except the contact lie in the open half plane $\{C_eH>0\}$. Consider a ray from the origin in this half plane. We show that $\Phi_{de}$ has exactly one zero on it. We have
\[
 \mathsf s=\mathsf g\cdot\mathsf F(a')+\delta_d^*C_eH,\qquad w_d^*\cdot B_d=w_d^*\cdot\mathsf F(a')-\sigma_d^*C_eH ,
\]
where $\mathsf F(a')$ is homogeneous of degree $2$ in $(\mathsf e,H)$, and $a'\ne0$ on the ray, since $\mathsf r_d$ and $v_*$ are linearly independent by \eqref{eq:rd}. Near the origin $\Phi_{de}=-T_e\sigma_d^*C_eH+O(\mathsf e^2+H^2)$, so $\Phi_{de}$ is negative at the beginning of the ray. Far away on the ray $\mathsf s\ge\mathsf g\cdot\mathsf F(a')\ge c(\mathsf e^2+H^2)$, so the square dominates and $\Phi_{de}$ tends to infinity. Now we apply the Euler field $\mathsf e\partial_{\mathsf e}+H\partial_H$, which is the derivative along the ray multiplied by the distance from the origin. Euler's identity for the parts of degree $1$ and $2$ gives
\begin{align*}
 (\mathsf e\partial_{\mathsf e}+H\partial_H)\,\mathsf s&=2\,\mathsf g\cdot\mathsf F(a')+\delta_d^*C_eH=\mathsf s+\mathsf g\cdot\mathsf F(a'),\\
 (\mathsf e\partial_{\mathsf e}+H\partial_H)\,(w_d^*\cdot B_d)&=2\,w_d^*\cdot\mathsf F(a')-\sigma_d^*C_eH=2\,w_d^*\cdot B_d+\sigma_d^*C_eH .
\end{align*}
Together with \eqref{eq:reducedoval} we get
\begin{equation}\label{eq:radialslope}
 (\mathsf e\partial_{\mathsf e}+H\partial_H)\Phi_{de}=2\Phi_{de}+2\,\mathsf s\,\mathsf g\cdot\mathsf F(a')+T_e\sigma_d^*C_eH .
\end{equation}
At a zero of $\Phi_{de}$ on the ray we have $\mathsf s\ge0$ by Step~2, $\mathsf g\cdot\mathsf F(a')>0$ and $C_eH>0$. So the right side of \eqref{eq:radialslope} is positive there. Hence $\Phi_{de}$ changes its sign exactly once on the ray, from negative to positive, and with a positive derivative. So the ray meets the curve in exactly one point, and transversally.

By the implicit function theorem the distance of this point from the origin is a smooth function of the direction of the ray. So the curve without the contact is a smooth graph in polar coordinates over an open half circle. In particular it is regular and connected. If the direction of the ray tends to one of the 2 ends of the half circle, then $H$ tends to zero on the curve, since the curve is bounded. The curve is closed, and the contact is its only point with $H=0$. So the point of the curve tends to the contact. Together with Step~3 this shows that the whole curve is one regular closed curve.

\emph{Step 5: the rank.} The 4 equations \eqref{eq:firstfour} have an invertible Jacobian in $(x,y,C,D)$, since the roots $0,1$ and $C_e$ are simple. The coefficient $-\psi$ of $P$ in the first equation of \eqref{eq:shape} is not zero, and the reduced equation \eqref{eq:reducedoval} is regular on the curve by Steps~3 and~4. Thus the 6 equations have rank 6. The bound $|E-c_e|^4\le C|H|$ follows from \eqref{eq:quartic2} near the contact and from compactness away from it.
\end{proof}

By Lemma~\ref{lem:ovals} with $\tau$ small, the curves satisfy $|E-c_e|+|H|<\Delta$, and $\kappa=\varkappa/\tau$ as in \eqref{eq:quartic}. The 12 points of the rows with $H=0$ are
\begin{equation}\label{eq:samples}
 C=C_e,\qquad D=C_e^2,\qquad A=C_e\mathsf r_d,\qquad P=\tau\pi_d(1+C_e^2).
\end{equation}

\subsection{Lifting the 7 variables to 13}\label{subsec:lift}
Write $z=(u,v)$ for the plane clock, and fix $\delta_0$ close to $1/2$ and $0<\nu\ll\tau$. We lift a row to the 13 entries of $U$ as follows:
\begin{equation}\label{eq:lift}
\begin{gathered}
 hx,\qquad hy,\qquad X:=hC-\delta_0ux,\qquad Y:=hD+\delta_0ux,\\
 hA_1,\qquad hA_2,\qquad R:=hP+\nu uy,\qquad Z:=ux+v(C+D),\\
 T_C:=uC,\qquad T_D:=uD,\qquad T_{A_1}:=uA_1,\qquad T_{A_2}:=uA_2,\qquad T_P:=uP .
\end{gathered}
\end{equation}
Thus $(h,u,v,U)$ is a linear image of the Segre coordinates \cite[\S1, (1)]{Segre}, namely of the products of the entries of $(h,u,v)$ with the entries of $(1,x,y,C,D,A_1,A_2,P)$. This explains the minors which are used in Section~\ref{subsec:system}. The observations \eqref{eq:forms} use only the entries $hx,hy,hA_1,hA_2$ and $h$. Let $\cF$ be the linear space of all homogeneous quadratic forms in $(h,u,v,U)$ which vanish on the lifts of the 12 curves of Lemma~\ref{lem:ovals} for $h=1$ and $|z|=1$. We first find 12 elements of $\cF$ with the required real bounds and the prescribed regular zeros.

\subsubsection*{Recovering the row}
We write the equations in the chart $h=1$ and make them homogeneous with $h$ afterwards. So $x,y,A$ in the formulas below stand for the entries $hx,hy,hA$. Put
\[
 T:=T_C+T_D,\qquad\Xi:=uZ-vT,
\]
and use the abbreviations $C:=X+\delta_0ux$, $D:=Y-\delta_0ux$, $P:=R-\nu uy$. The first 9 equations are
\begin{equation}\label{eq:nine}
\begin{gathered}
 x^2=x,\qquad y^2=y,\qquad Z=ux+v(X+Y),\\
 T_C=uX+\delta_0\Xi,\qquad T_D=uY-\delta_0\Xi,\qquad T_{A_1}=uA_1,\qquad T_{A_2}=uA_2,\\
 X^2+2\delta_0xT_C-\delta_0^2\Xi=D,\qquad Y^2-2\delta_0xT_D-\delta_0^2\Xi=a_0+a_1C+a_2D .
\end{gathered}
\end{equation}
For fixed $X,Y$ the linear equations for $Z,T_C,T_D,T_A$ have a unique solution. Indeed we first solve for $Z$ and for $T=u(X+Y)$, which gives $\Xi=u^2x$ on the unit circle. Then $T_C=uC$, $T_D=uD$ and $T_A=uA$. Using $x^2=x$, the last 2 equations become $C^2=D$ and $D^2=a_0+a_1C+a_2D$. The affine change from $(X,Y)$ to $(C,D)$ is invertible for fixed $x$. Thus the 9 equations \eqref{eq:nine} are regular, and they leave the 4 coordinates
\[
 A_1,\qquad A_2,\qquad P,\qquad s_P:=T_P-uP .
\]

\subsubsection*{The 2 shape equations}
We represent the polynomials $\mathsf G_i$ of \eqref{eq:shape}, and also $u^2\mathsf G_i$ up to a multiple of $u\mathsf G_1$, by quadratic forms in the 16 variables. We write the terms of $\mathsf G_i$ which contain $y$ as $y(\hat\alpha_i+\hat\beta_iC+\hat\gamma_iD)$, and we put
\[
 m_i:=\hat\gamma_i-\hat\beta_i,\qquad n_i:=m_i-\hat\alpha_i-\hat\beta_i(C+D).
\]
\emph{The forms $\cL_i$.} The quadratic form $\cL_i$ is obtained from $\mathsf G_i$ if we keep the abbreviations $C,D,P$ in the linear terms and make the replacements
\begin{equation}\label{eq:representatives}
\begin{gathered}
 xC\mapsto xX+\delta_0ux,\qquad xD\mapsto xY-\delta_0ux,\qquad yC\mapsto yX,\qquad yD\mapsto yY,\\
 CA\mapsto XA+\delta_0xT_A,\qquad DP\mapsto YR-\delta_0xT_P-\nu yT_D,\\
 P^2\mapsto R^2-2\nu yT_P-\nu(uR-T_P).
\end{gathered}
\end{equation}
\emph{The form $\mathsf W$.} It represents $u\mathsf G_1$. In $u\mathsf G_1$ we replace
\begin{equation}\label{eq:Wrules}
 u\mathsf F(A)\mapsto\tfrac12D\mathsf F(A)T_A,\qquad uCA\mapsto T_CA,\qquad u(1+D)P\mapsto(1+Y)T_P,
\end{equation}
and in the remaining terms, which are products of affine functions of $(x,y)$ with $1$, $C$ or $D$, we replace $u(1,C,D)$ by $(u,T_C,T_D)$.

\emph{The forms $\cK_i$.} In $u^2\mathsf G_i$ we replace the factors $1,C,D,A,P$ of each product by $u,T_C,T_D,T_A,T_P$. For the terms which contain $x$ or $y$ we use the rules
\begin{equation}\label{eq:Krules}
\begin{aligned}
 u^2x\,(1,C,D)&\mapsto(\Xi,\ \mathsf I,\ \mathsf J-\mathsf I),\qquad\mathsf I:=\frac{T_D-XT_C}{\delta_0},\quad\mathsf J:=\frac{YT_C-XT_D}{\delta_0},\\
 u^2y\,(1,C,D)&\mapsto\frac1\nu\bigl(uR-T_P,\ RT_C-XT_P,\ RT_D-YT_P\bigr).
\end{aligned}
\end{equation}
Then we subtract $(m_i/\nu)\mathsf W$. The result is $\cK_i$. After restoring $h$, all these are homogeneous quadratic forms. Their coefficients are rational functions of $C_0,C_1,C_2,\lambda_0,\mathsf g_2,\tau,\delta_0,\nu$ with rational coefficients.

\begin{lemma}[Exact identities]\label{lem:identities}
On the solutions of the 9 equations \eqref{eq:nine} with $|z|=1$, for all 4 pairs $(x,y)\in\{0,1\}^2$,
\begin{align*}
 \cL_1-\mathsf G_1&=\delta_0xs_P+\delta_0u(m_1-\nu u)xy,\\
 \cL_2-\mathsf G_2&=\nu(1-2y)s_P+\delta_0um_2xy,\\
 \nu\cK_1&=(\nu u^2-m_1u)\,\mathsf G_1+\bigl(n_1-\nu u(1+D)\bigr)s_P,\\
 \nu\cK_2&=\nu u^2\mathsf G_2-m_2u\,\mathsf G_1+(n_2+2\nu uP)s_P+\nu s_P^2 .
\end{align*}
Consequently
\begin{equation}\label{eq:slopes28}
 \nu\cK_1-(\nu u^2-m_1u)\cL_1=\mathsf M_1s_P+\delta_0u^2(m_1-\nu u)^2xy,\qquad\mathsf M_1:=n_1+\delta_0xum_1-\nu u(1+Y).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The forms $\cL_i$.} By \eqref{eq:lift} and $x^2=x$ the replacements for $xC$, $xD$ and $CA$ are exact. Since $yX=yC-\delta_0uxy$ and $yY=yD+\delta_0uxy$, the replacements for $yC$ and $yD$ change the terms with $y$ by $\delta_0u(\hat\gamma_i-\hat\beta_i)xy=\delta_0um_ixy$. Substituting $Y=D+\delta_0ux$, $R=P+\nu uy$ and $T_P=uP+s_P$, we see that the representative of $DP$ differs from $DP$ by $\delta_0\nu u^2xy-\delta_0xs_P$, and the representative of $P^2$ differs from $P^2$ by $\nu(1-2y)s_P$. This gives the first 2 identities.

\emph{The form $\mathsf W$.} The only replacement in \eqref{eq:Wrules} which is not exact is the last one. We have
\[
 (1+Y)T_P=(1+D+\delta_0ux)\,uP+(1+Y)s_P=u(1+D)P+\delta_0u^2xP+(1+Y)s_P .
\]
Since $P$ occurs in $\mathsf G_1$ with the factor $-(1+D)$, we get
\begin{equation}\label{eq:Werror}
 \mathsf W-u\mathsf G_1=-\delta_0u^2xP-(1+Y)s_P .
\end{equation}

\emph{The forms $\cK_i$.} The rule for $x$ in \eqref{eq:Krules} is exact. Indeed $\Xi=u^2x$, and by $C^2=D$ we have
\[
 T_D-XT_C=uC(C-X)=\delta_0u^2xC,\qquad YT_C-XT_D=u(YC-XD)=\delta_0u^2x(C+D).
\]
In the same way
\begin{align*}
 uR-T_P&=\nu u^2y-s_P,\\
 RT_C-XT_P&=\nu u^2yC+\delta_0u^2xP-Xs_P,\\
 RT_D-YT_P&=\nu u^2yD-\delta_0u^2xP-Ys_P .
\end{align*}
So, before $\mathsf W$ is subtracted, the terms with $y$ differ from those of $\nu u^2\mathsf G_i$ by
\[
 -m_i\delta_0u^2xP-(\hat\alpha_i+\hat\beta_iX+\hat\gamma_iY)s_P .
\]
By \eqref{eq:Werror}, subtracting $m_i\mathsf W$ adds $-m_iu\mathsf G_1+m_i\delta_0u^2xP+m_i(1+Y)s_P$. The terms with $u^2xP$ cancel. The sum of the coefficients of $s_P$ is
\[
 m_i(1+Y)-\hat\alpha_i-\hat\beta_iX-\hat\gamma_iY=m_i-\hat\alpha_i-\hat\beta_i(X+Y)=n_i ,
\]
since $X+Y=C+D$. Finally $-(1+D)u^2P$ is represented by $-(u+T_D)T_P=-(1+D)u^2P-u(1+D)s_P$, and $u^2P^2$ by $T_P^2=u^2P^2+2uPs_P+s_P^2$. This gives the third and the fourth identity. The last identity follows from the first and the third by substitution, since $1+D+\delta_0ux=1+Y$.
\end{proof}

On the unit circle
\[
 \mathsf M_1=(\mathsf g_2-\mathsf g_1)(1+\delta_0ux)+O(\tau+\nu),
\]
which is bounded away from zero, since $\mathsf g_2-\mathsf g_1$ is close to $1/16$ and $1+\delta_0ux\ge1-\delta_0>1/3$. Hence for small $\tau$ and $\nu$ the 2 equations
\begin{equation}\label{eq:twoequations}
 \cL_1=0,\qquad\cK_1=0
\end{equation}
can be solved for $s_P$ and $P$ by a regular elimination: \eqref{eq:slopes28} determines $s_P$, and then the first identity determines $P$, which occurs in $\mathsf G_1$ with the coefficient $-(1+D)$. For $xy=0$ we get $s_P=0$ and $\mathsf G_1=0$. For $xy=1$ we get $s_P=O(1)$, hence $\mathsf G_1=O(1)$ and
\begin{equation}\label{eq:Pformula}
 P=\frac{\mathsf g\cdot\mathsf F(A)}{1+D}+O(1+|A|).
\end{equation}

\subsubsection*{Control at infinity}
There are 3 more identities on the lift for $|z|=1$:
\begin{equation}\label{eq:aux28}
 T_C^2=uT_D,\qquad T_D^2=a_0u^2+a_1uT_C+a_2uT_D,\qquad Z^2=\Xi+2H_*+(X+Y)^2-T^2 ,
\end{equation}
where
\begin{gather*}
 U_*:=vZ-(X+Y)+uT,\qquad V_*:=vY-\delta_0U_*,\qquad W_*:=a_0v+a_1(Z-ux-V_*)+a_2V_*,\\
 2\delta_0H_*:=x(T_C-T_D)-2\delta_0\Xi+V_*+Z(Y-X)-W_* .
\end{gather*}
Indeed on the lift $U_*=vux$, $V_*=vD$ and $W_*=vD^2$, and expanding $Z(Y-X)$ gives $H_*=vux(C+D)$. Then $Z^2=u^2x+2H_*+v^2(C+D)^2$, and $(X+Y)^2-T^2=(1-u^2)(C+D)^2$. Let $\mathsf K_0$ be the sum of the 3 left sides minus the right sides in \eqref{eq:aux28}. Our last equation is
\begin{equation}\label{eq:twelfth}
 \cL_2+N_1xy+\mathsf K_0+\sigma_1\cK_2=0
\end{equation}
with a large $N_1$ and a small $\sigma_1>0$. The number $N_1$ is chosen after $\tau,\nu$, and $\sigma_1$ after $N_1$.

\emph{The zeros for $h=1$, $|z|=1$.} The 9 equations \eqref{eq:nine} give $\mathsf K_0=0$. For $xy=0$ we have $s_P=0$ and $\mathsf G_1=0$ by \eqref{eq:twoequations}, and by Lemma~\ref{lem:identities} the equation \eqref{eq:twelfth} becomes $(1+\sigma_1u^2)\mathsf G_2=0$. So we recover exactly the 2 shape equations \eqref{eq:shape}. For $xy=1$ the identities give $\cL_2=\mathsf G_2+O(1)$ and $\cK_2=u^2\mathsf G_2+O(1+|P|)$, hence
\[
 \cL_2+\sigma_1\cK_2=(1+\sigma_1u^2)P^2+O\bigl(1+|P|+|A|^2\bigr)\qquad(0\le\sigma_1\le1),
\]
with constants which may depend on $\tau,\nu$. By \eqref{eq:Pformula}, and since $\mathsf g\cdot\mathsf F$ is positive definite, $P\ge c|A|^2-C$. So the right side is bounded below, uniformly in $0\le\sigma_1\le1$, and one large $N_1$ excludes the pair $x=y=1$.

\emph{Zero clocks.} Now let $h=u=v=0$. We use the following semidefinite case of Finsler's lemma \cite[Satz~1]{Finsler}: if $Q_1\ge0$ and $Q_2$ are quadratic forms and $Q_2$ is positive definite on the kernel of $Q_1$, then $cQ_1+Q_2$ is positive definite for all large $c$. Indeed, on the unit sphere $Q_2$ is positive near the kernel of $Q_1$, and $Q_1$ has a positive minimum on the remaining compact set. Consider the following forms at $h=u=v=0$, each of them on the common kernel of the preceding ones. We write $x,y,A$ for the entries $hx,hy,hA$ also here.
\begin{enumerate}
\item[(i)] The sum of the 2 equations for $x$ and $y$ is $x^2+y^2$.
\item[(ii)] For $x=y=0$, the sum of the last 2 equations of \eqref{eq:nine} is $X^2+Y^2$.
\item[(iii)] For $x=y=X=Y=0$, the form $\cL_1+\cL_2+N_1xy+\mathsf K_0$ is
\[
 (\mathsf g+\tau\mathsf f_0)\cdot\mathsf F(A)+R^2+T_C^2+T_D^2+Z^2+(T_C+T_D)^2 .
\]
\item[(iv)] If also $A=0$ and $R=T_C=T_D=Z=0$, the form $\cK_1+\cK_2$ is $(\mathsf g+\tau\mathsf f_0)\cdot\mathsf F(T_A)+T_P^2$.
\end{enumerate}
For small $\tau$ the form $(\mathsf g+\tau\mathsf f_0)\cdot\mathsf F$ is positive definite. So all 4 forms are nonnegative on the indicated spaces, and the common kernel at the end is zero. We go backwards through the list. On the space in (iii), Finsler's lemma shows that $\cL_1+\cL_2+N_1xy+\mathsf K_0+\sigma_1(\cK_1+\cK_2)$ is positive definite if $\sigma_1>0$ is small. We fix such a $\sigma_1$. Then we add a large multiple of the 2 equations for $X,Y$ and after that a large multiple of the 2 equations for $x,y$. In this way we get a combination $\mathsf Q_+$ of the 12 forms which is positive definite in $U$ at $h=u=v=0$.

\begin{proof}[Proof of Proposition~\ref{prop:quadrics}(1) and (2)]
We replace the last form \eqref{eq:twelfth} by the combination $\mathsf Q_+$. This is an invertible operation, since the last form occurs in $\mathsf Q_+$ with the coefficient $1$. By homogeneity, and since $\mathsf Q_+$ is positive definite at $h=u=v=0$, the zeros of $\mathsf Q_+$ satisfy $|U|\le C(|h|+|z|)$. The form $hZ-u(hx)-v(X+Y)$ did not enter the combination. We add $N_2(h^2-|z|^2)$ to it, with a large number $N_2$. On the common zero set the other terms of this form are bounded by $C(h^2+|z|^2)$, with a constant which does not depend on $N_2$. So at the real zeros of the new system
\[
 \bigl||z|^2-h^2\bigr|\le\varepsilon(h^2+|z|^2),\qquad\varepsilon:=\frac C{N_2} .
\]
For $\varepsilon<1/21$ we have $2\varepsilon/(1-\varepsilon)<1/10$, which gives $\bigl||z|^2-h^2\bigr|\le h^2/10$ and $|U|\le C|h|$, with strict margins away from the origin. Denote the new system by $G^\circ$. All its forms are in $\cF$, since $h^2-|z|^2$ and the product $(hx)(hy)$ vanish on the lifted curves.

For $h=1$ and $|z|=1$ the form $h^2-|z|^2$ vanishes, so the zeros of $G^\circ$ are those found above: the 9 equations \eqref{eq:nine}, $s_P=0$ and the 2 shape equations with $xy=0$. By Lemma~\ref{lem:ovals} these are the lifts of the 12 curves. At each of their points the differentials of the 9 equations, of the equation for $s_P$ and of the 2 shape equations are independent, so $G^\circ_U$ has rank $9+1+2=12$. The statements about $X_0,Y_0,X_1,Y_1$ and $(E,H)$ follow from \eqref{eq:forms} and Lemma~\ref{lem:ovals}. The parts of $X_0,Y_0$ which depend on $U$ are linearly independent, as we have seen in Section~\ref{subsec:coordinates}.

Finally we show that these properties hold for all systems in $\cF^{12}$ which are close to $G^\circ$. The 2 bounds have strict margins, so they persist by compactness on the unit sphere. For $h=1$ and $|z|=1$ there is then a common compact ball in $U$ which contains all zeros. At each point of a lifted curve we restrict the derivative in $U$ to a 12 dimensional space which is normal to the curve. It is invertible for $G^\circ$. In local normal coordinates the implicit function theorem gives a unique nearby zero for every nearby system, uniformly on finitely many charts of the compact family, which includes the direction $z$. This zero is the point of the curve itself, since every form in $\cF$ vanishes on the lifted curves. Away from these charts, $|G^\circ|$ has a positive minimum on the remaining compact set. Thus a nearby system in $\cF^{12}$ has neither an additional component of zeros nor a displacement of the curves, and its derivative in $U$ has rank 12 on them.

The tangent of a lifted curve is annihilated by $\partial_U(Y_0/\ell_{d+1}-X_0/\ell_d)$, since $X_0$ and $Y_0$ are constant on the curve. So for every such system the row $L_{dez}$ of Proposition~\ref{prop:quadrics}(3) exists and is unique.
\end{proof}

\section{Detection of the affine errors and end of the proof}\label{sec:detection}

In this section we fix the coefficients of the system $G$, and we prove Proposition~\ref{prop:quadrics}(3). Then we collect all the parameters and prove Theorem~\ref{thm:main} and Corollary~\ref{cor:ergodic}. We keep the notation of Section~\ref{sec:real}. The main step is part (3a). Let $J\colon\R^{16}\to\R^{12}$ be a linear map such that $\cR_z(J)$ does not depend on $z$. We have to find a vector $c'$ with $J\cA=G_U(\cA)c'$ for all $\cA$.

The proof has 2 steps. We firstly show that for each of the 12 contacts there is one vector $\mathbf v_{de}$ with $J\cA_{dez}=G_U(\cA_{dez})\mathbf v_{de}$ for all directions $z$ (Lemma~\ref{lem:onetranslation}). For this we let the direction of the plane clock take complex values. Then the response of each contact is a rational function. For a generic choice of the coefficients, the poles of 2 different contacts are never at the same point, so they cannot cancel each other in the sum $\cR_z(J)$. In the second step we show that the 12 vectors $\mathbf v_{de}$ are equal (Lemma~\ref{lem:agree}). This is a calculation with polynomials of degree at most $3$ in the digit, which we carry out for one choice of special values of the parameters.

\subsection{The choice of the system}\label{subsec:system}
Let $\mathsf Q=(\mathsf Q_1,\dots,\mathsf Q_{22})$ be the following list of homogeneous quadratic forms in $(h,u,v,U)$: the 9 equations \eqref{eq:nine}, the 4 forms $\cL_1,\cL_2,\cK_1,\cK_2$, the 3 equations \eqref{eq:aux28}, the 2 forms $h^2-u^2-v^2$ and $xy$, the 3 minors of size $2$ of the matrix
\begin{equation}\label{eq:minors}
 \begin{pmatrix}X+Y&A_1&A_2\\ T_C+T_D&T_{A_1}&T_{A_2}\end{pmatrix},
\end{equation}
and the form
\begin{equation}\label{eq:lastform}
 \mathsf Q_{22}:=Z(T_C-T_D)-2\mathsf I+\mathsf J-v\bigl((1-a_2)T_D-a_1T_C-a_0u\bigr).
\end{equation}
For equations we take the left side minus the right side. As in Section~\ref{subsec:lift}, the letters $x,y,A$ in these forms stand for the entries $hx,hy,hA$ of $U$, and all forms are made homogeneous with $h$.

All these forms are in the space $\cF$ of Section~\ref{subsec:lift}. For the first 18 forms this was shown there. On the lift \eqref{eq:lift} the 2 rows of \eqref{eq:minors} are $h(C+D,A_1,A_2)$ and $u(C+D,A_1,A_2)$, so the minors vanish. For the last form recall from the proof of Lemma~\ref{lem:identities} that $\mathsf I=u^2xC$ and $\mathsf J=u^2x(C+D)$ on the lift. Since $C^2=D$ and $D^2=a_0+a_1C+a_2D$, we have
\begin{align*}
 Z(T_C-T_D)&=\bigl(ux+v(C+D)\bigr)\,u(C-D)=u^2x(C-D)+uv(D-D^2)\\
 &=2\mathsf I-\mathsf J+v\bigl((1-a_2)T_D-a_1T_C-a_0u\bigr),
\end{align*}
so $\mathsf Q_{22}$ vanishes on the lift as well.

All forms of the system $G^\circ$ of Section~\ref{sec:real} are linear combinations of these 22 forms. So $G^\circ=\mathsf P^\circ\mathsf Q$, where $\mathsf P^\circ$ is a real matrix with 12 rows and 22 columns. We put
\begin{equation}\label{eq:finalG}
 G:=\mathsf P\,\mathsf Q
\end{equation}
with a matrix $\mathsf P$ close to $\mathsf P^\circ$. By the last part of the proof in Section~\ref{subsec:lift}, the system $G$ has the properties (1) and (2) of Proposition~\ref{prop:quadrics}, with the same curves and the same contacts.

Now we fix the parameters. The numbers $C_0,C_1,C_2,\lambda_0$ were chosen in Section~\ref{sec:digits} algebraically independent over $\Q$. We choose $\mathsf g_2,\tau,\delta_0,\nu$ in this order as in Section~\ref{sec:real}, and each of them outside the algebraic closure of the field generated by the preceding numbers. So these 8 parameters are algebraically independent over $\Q$. Denote by $\K$ the field which they generate. The coefficients of the 22 forms are in $\K$. Finally we choose the $12\cdot22=264$ entries of $\mathsf P$ close to those of $\mathsf P^\circ$ and algebraically independent over $\K$. We use this choice in the following way. A rational function of the 8 parameters with rational coefficients, or a polynomial in the entries of $\mathsf P$ with coefficients in $\K$, has a nonzero value if it is not identically zero.

\subsection{The contacts for complex directions}\label{subsec:conic}
For $\ba=(h,u,v)\in\C^3$ and a pair of indices $i=(d,e)$ let $\cA_i(\ba)\in\C^{16}$ be the point which is given by the lift \eqref{eq:lift} of the row of type $d$ in \eqref{eq:samples}. Thus $x=1$ for $d=1$, $y=1$ for $d=2$, the other values of $x,y$ are zero, and
\[
 C=C_e,\qquad D=C_e^2,\qquad A=C_e\mathsf r_d,\qquad P=\tau\pi_d(1+C_e^2).
\]
The point $\cA_i(\ba)$ is linear in $\ba$. For $\ba=(1,z)$ with a real unit vector $z$ it is the contact $\cA_{dez}$. Put
\[
 \mathsf D_i(\ba):=\mathsf Q_U(\cA_i(\ba)),\qquad\mathsf E_i(\ba):=\im\mathsf D_i(\ba)\subset\C^{22},\qquad\mathbf l_d:=\partial_U\Bigl(\frac{Y_0}{\ell_{d+1}}-\frac{X_0}{\ell_d}\Bigr).
\]
The matrix $\mathsf D_i(\ba)$ has 22 rows and 13 columns, and its entries are linear in $\ba$ with coefficients in $\K$. Since $G_U=\mathsf P\mathsf Q_U$ by \eqref{eq:finalG}, the row $L_{dez}$ of Proposition~\ref{prop:quadrics}(3) satisfies
\begin{equation}\label{eq:rowL}
 L_{dez}\,\mathsf P\,\mathsf D_i(1,z)=\mathbf l_d .
\end{equation}

We consider these matrices on the complex conic
\[
 \cC:=\{[\ba]=[h:u:v]\in\mathbb P^2(\C):\ h^2=u^2+v^2\}.
\]
It is parametrized by
\begin{equation}\label{eq:conicparameter}
 \ba(s):=(1+s^2,\ 1-s^2,\ 2s),\qquad s\in\C\cup\{\infty\},
\end{equation}
where $s=\infty$ stands for the point $[1:-1:0]$. The real unit vectors $z$ correspond to the points $[1:z]$, that is, to the real values of $s$ and $s=\infty$. Denote by $\mathbf b_d$ and $\mathbf b_d'$ the vectors in $\C^{13}$ which have the entries $\mathsf r_d$ in the 2 places $hA$ and in the 2 places $T_A$, respectively, and zero in all other places.

\begin{lemma}[The rank on the conic]\label{lem:conicrank}
The matrices $\mathsf D_i(\ba)$ have the following properties.
\begin{enumerate}
\item[(1)] For every $i=(d,e)$ and every point of $\cC$ the matrix $\mathsf D_i(\ba)$ has rank 12. Its kernel is spanned by $h\mathbf b_d+u\mathbf b_d'$, and $\mathbf l_d$ vanishes on this vector.
\item[(2)] If $i\ne i'$, then $\mathsf E_i(1,0,1)\ne\mathsf E_{i'}(1,0,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write a vector in $\C^{13}$ as
\[
 \mathbf v=(\dot x,\dot y,\dot X,\dot Y,\dot A,\dot R,\dot Z,\dot T_C,\dot T_D,\dot T_A,\dot T_P)
\]
in the order of the entries of $U$ in \eqref{eq:lift}. So $\mathsf D_i(\ba)\mathbf v$ is the derivative of $\mathsf Q$ at $\cA_i(\ba)$ in the direction $\mathbf v$, with fixed $\ba$. The row $\mathbf l_d$ vanishes on $\mathbf b_d$ and $\mathbf b_d'$, since $X_0$ and $Y_0$ depend on $U$ only through $hx,hy$.

\emph{Step 1: the vector is in the kernel.} At $A=C_e\mathsf r_d$ the derivative of $B_d$ in the direction $\mathsf r_d$ is $C_e\bigl(D\mathsf F(\mathsf r_d)-2I\bigr)\mathsf r_d=0$. So by \eqref{eq:shape} the derivative of $P$ along the curve is zero at the contact. Hence the curve has the tangent $\dot A=\mathsf r_d$, $\dot P=0$ at the contact, up to a factor, and the tangent of the lifted curve is $h\mathbf b_d+u\mathbf b_d'$. Since the forms in $\mathsf Q$ vanish on the lifted curves, we have $\mathsf D_i(\ba)(h\mathbf b_d+u\mathbf b_d')=0$ for $h=1$ and all real unit vectors $(u,v)$. The entries of this vector are quadratic forms in $\ba$. So they vanish on $\cC$, and each of them is a multiple of $h^2-u^2-v^2$. But they do not contain $v^2$, since $\mathsf D_i(\ba)$ is linear in $\ba$. It follows that
\begin{equation}\label{eq:kernelidentity}
 \mathsf D_i(\ba)(h\mathbf b_d+u\mathbf b_d')=0\qquad\text{for all }\ba\in\C^3 .
\end{equation}

\emph{Step 2: the points with $h\ne0$.} We may take $h=1$, so $u^2+v^2=1$ with complex numbers $u,v$. Let $\mathbf v$ be in the kernel. The elimination after \eqref{eq:nine} is also valid for complex numbers. So the 9 equations determine $\mathbf v$ by the derivatives $\dot A,\dot P,\dot s$ of the 4 remaining coordinates $A,P,s_P$, where $x,y,C,D$ are fixed. The identities of Lemma~\ref{lem:identities} are polynomial identities, so they also hold for complex numbers with $u^2+v^2=1$. At the contact we have $\mathsf G_1=\mathsf G_2=0$ and $s_P=0$, and $xy=0$. Taking the derivatives of the 4 forms $\cL_1,\cL_2,\nu\cK_1,\nu\cK_2$ we get
\begin{align*}
 0&=\dot{\mathsf G}_1+\delta_0x\,\dot s,&0&=(\nu u^2-m_1u)\,\dot{\mathsf G}_1+\bigl(n_1-\nu u(1+D)\bigr)\dot s,\\
 0&=\dot{\mathsf G}_2+\nu(1-2y)\,\dot s,&0&=\nu u^2\,\dot{\mathsf G}_2-m_2u\,\dot{\mathsf G}_1+(n_2+2\nu uP)\,\dot s .
\end{align*}
We substitute $\dot{\mathsf G}_1$ and $\dot{\mathsf G}_2$ from the left equations into the right ones. This gives $\varphi_1(u)\dot s=\varphi_2(u)\dot s=0$ with
\begin{align*}
 \varphi_1(u)&:=n_1+\bigl(\delta_0xm_1-\nu(1+D)\bigr)u-\nu\delta_0x\,u^2,\\
 \varphi_2(u)&:=n_2+(\delta_0xm_2+2\nu P)\,u-\nu^2(1-2y)\,u^2 .
\end{align*}

We claim that $\varphi_1$ and $\varphi_2$ have no common zero in $\C$. The leading coefficient of $\varphi_2$ is not zero, since $y\in\{0,1\}$. Let $u',u''$ be the 2 zeros of $\varphi_2$. The product $\varphi_1(u')\varphi_1(u'')$ is symmetric in $u',u''$, so it is a rational function of our 8 parameters with rational coefficients. It suffices to show that it is not identically zero. For $\tau=0$ we have $P=0$, and in \eqref{eq:shape} the polynomial $\mathsf G_2=P^2$ has no terms with $y$, while the terms of $\mathsf G_1$ with $y$ are $\mathsf g\cdot(\mathsf r_2-\mathsf r_0)\,yD=(\mathsf g_2-1)\,yD$. Hence $m_1=n_1=\mathsf g_2-1$ and $m_2=n_2=0$. So $\varphi_2(u)=-\nu^2(1-2y)u^2$, both zeros are $u'=u''=0$, and $\varphi_1(0)=\mathsf g_2-1\ne0$. This proves the claim.

Hence $\dot s=0$ and $\dot{\mathsf G}_1=\dot{\mathsf G}_2=0$. By Lemma~\ref{lem:ovals} the 6 equations \eqref{eq:firstfour}--\eqref{eq:shape} have rank 6 at the contact. So the solutions $(\dot A,\dot P)$ of the last 2 equations form a line, and by Step~1 it is spanned by $(\mathsf r_d,0)$. Since $T_A=uA$, $R=P+\nu uy$ and $T_P=uP+s_P$, the vector $\mathbf v$ is a multiple of $\mathbf b_d+u\mathbf b_d'$.

\emph{Step 3: the points with $h=0$.} We may take $u=1$, and then $v=\pm\mathrm i$. By \eqref{eq:lift} the entries of the contact are
\begin{gather*}
 hx=hy=0,\quad hA=0,\quad X=-\delta_0x,\quad Y=\delta_0x,\quad R=\nu y,\quad Z=x+v(C+D),\\
 T_C=C,\quad T_D=D,\quad T_A=C\mathsf r_d,\quad T_P=P,
\end{gather*}
where $x,y$ on the right sides are the values for the type $d$. Let $\mathbf v$ be in the kernel. The first 2 equations in \eqref{eq:aux28} give
\[
 2C\dot T_C=\dot T_D,\qquad(2D-a_2)\dot T_D=a_1\dot T_C,\qquad\text{hence}\qquad(4C^3-2a_2C-a_1)\,\dot T_C=0 .
\]
The factor is the derivative of $C^4-a_2C^2-a_1C-a_0$ at its simple zero $C_e$, so it is not zero, and $\dot T_C=\dot T_D=0$. Then the equations for $T_C,T_D,Z,T_A$ in \eqref{eq:nine}, in their homogeneous form, give
\[
 \dot X=-\delta_0\dot Z,\qquad\dot Y=\delta_0\dot Z,\qquad\dot x=-v(\dot X+\dot Y)=0,\qquad\dot A=0 .
\]
From the equation for $X^2$ in \eqref{eq:nine} we now get $2X\dot X-\delta_0^2\dot Z=\delta_0^2(2x-1)\dot Z=0$. So $\dot Z=0$, and $\dot X=\dot Y=0$.

It remains to consider $\dot y,\dot R,\dot T_A,\dot T_P$. By \eqref{eq:representatives} the derivatives of $\cL_1$ and $\cL_2$ do not contain $\dot T_A,\dot T_P$ at this point, since $h,hx,hy$ are zero, and they are
\[
 \bigl(\delta_0xm_1+\nu(1+D)\bigr)\dot y-\delta_0x\,\dot R\qquad\text{and}\qquad(\delta_0xm_2-2\nu P)\,\dot y+\nu(2y-1)\,\dot R .
\]
For $\tau=0$ we have $m_1=\mathsf g_2-1$ and $m_2=P=0$ as above. So the determinant of these 2 linear forms is then
\[
 \nu(2y-1)\bigl(\delta_0x(\mathsf g_2-1)+\nu(1+D)\bigr),
\]
which is not identically zero. Hence it is not zero for our parameters, and $\dot y=\dot R=0$. Finally we consider $\cK_1$ and $\cK_2$. In the derivative of $\cK_i$, the terms with $\dot T_P$ which come from the second rule in \eqref{eq:Krules} and from $-(m_i/\nu)\mathsf W$ are
\[
 -\frac{\hat\beta_iX+\hat\gamma_iY}\nu\,\dot T_P+\frac{m_iY}\nu\,\dot T_P=\frac{-\delta_0xm_i+\delta_0xm_i}\nu\,\dot T_P=0 ,
\]
and $\mathsf W$ contributes no term with $\dot T_A$, since $hA=0$. So the derivatives of $\cK_1,\cK_2$ are those of $\mathsf G_1,\mathsf G_2$ at the contact in the direction $(\dot A,\dot P)=(\dot T_A,\dot T_P)$. As in Step~2, $(\dot T_A,\dot T_P)$ is a multiple of $(\mathsf r_d,0)$, so $\mathbf v$ is a multiple of $\mathbf b_d'$. This proves (1).

\emph{Step 4: the images are different.} Let $\ba=(1,0,1)$, which is a point of $\cC$. The derivatives of the 3 forms $x^2-hx$, $y^2-hy$ and $xy$ are $(2x-1)\dot x$, $(2y-1)\dot y$ and $y\dot x+x\dot y$. So the projection of $\mathsf E_i(1,0,1)$ to these 3 entries $w_1,w_2,w_3$ is the plane
\[
 \{w_3=0\},\qquad\{w_3=-w_2\},\qquad\{w_3=-w_1\}
\]
for $d=0,1,2$, respectively. These planes are different. So $\mathsf E_i(1,0,1)$ and $\mathsf E_{i'}(1,0,1)$ are different if the types are different. Suppose now that $i$ and $i'$ have the same type $d$ and different digits. We consider the 2 forms $hT_{A_j}-uA_j$, the sum $h(T_C+T_D)-u(X+Y)$ of the 2 forms for $T_C$ and $T_D$, and the 2 minors $(X+Y)T_{A_j}-(T_C+T_D)A_j$, where $j=1,2$. At $u=0$ their derivatives are
\[
 \dot T_{A_j},\qquad\dot T_C+\dot T_D,\qquad(C+D)\,\dot T_{A_j}-C\,\mathsf r_{d,j}\,(\dot T_C+\dot T_D).
\]
So the projection of $\mathsf E_i(1,0,1)$ to these entries is the graph of a linear map, in which $\dot T_A$ is multiplied by $C_e+C_e^2$. These 4 numbers are close to $-0.24$, $-0.20$, $0.10$ and $0.95$. In particular they are different, and so are the graphs. This proves (2).
\end{proof}

\subsection{The poles of different contacts}\label{subsec:poles}
Since $\mathsf P$ has fewer rows than columns, it can happen that $\mathsf P$ is not injective on the space $\mathsf E_i(\ba)$ for some points of $\cC$. We call these points \emph{exceptional} for $i$. At such a point the solution of the equation \eqref{eq:analyticsolution} below may have a pole.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\draw[semithick] (0,0) circle (1.9);
\draw[thick] (-1.9,0) arc[start angle=180,end angle=360,x radius=1.9,y radius=0.52];
\draw[densely dashed,thin] (1.9,0) arc[start angle=0,end angle=180,x radius=1.9,y radius=0.52];
\foreach \x/\y in {-1.00/0.39,-1.00/-1.15,0.25/0.64,0.25/-1.48,1.15/0.31,1.15/-1.04}
  \fill (\x,\y) circle (2.4pt);
\foreach \x/\y in {-0.40/0.95,-0.40/-1.65,0.85/0.83,0.85/-1.48,0.60/0.01,0.60/-0.96}
  \draw[fill=white] (\x,\y) circle (2.4pt);
\draw[->,thin] (2.75,-0.45)--(1.77,-0.23);
\node[right,align=left] at (2.8,-0.45) {real directions $|z|=1$};
\node[left] at (-1.6,1.35) {$\cC$};
\fill (2.95,1.25) circle (2.4pt);
\node[right] at (3.1,1.25) {exceptional for $i$};
\draw[fill=white] (2.95,0.78) circle (2.4pt);
\node[right] at (3.1,0.78) {exceptional for $i'$};
\end{tikzpicture}
\caption{The complex conic $\cC$ is a sphere, and the real directions of the plane clock form a circle on it. For each contact there are only finitely many exceptional points. None of them is on the circle, and they are symmetric with respect to the circle, since the coefficients are real. For our choice of $\mathsf P$ no point is exceptional for 2 different contacts $i,i'$. So the poles which belong to different contacts cannot cancel each other.}
\label{fig:conic}
\end{figure}

\begin{lemma}[No poles]\label{lem:poles}
Let $J\colon\R^{16}\to\R^{12}$ be a linear map such that $\cR_z(J)$ does not depend on the unit vector $z$. Then for each $i=(d,e)$ the equation
\begin{equation}\label{eq:analyticsolution}
 \mathsf P\,\mathsf D_i(\ba)\,\mathbf v_i(\ba)=J\cA_i(\ba)
\end{equation}
has a rational solution $\mathbf v_i(\ba)$ on $\cC$, which is unique modulo $\ker\mathsf D_i(\ba)$ and has no poles. This means that near every point of $\cC$ the class of $\mathbf v_i(\ba)$ modulo $\ker\mathsf D_i(\ba)$ has a rational representative which is regular at this point.
\end{lemma}

\begin{proof}
In this proof we count parameters, as in the usual dimension count for an incidence correspondence, see for example Harris \cite[Example~11.17]{Harris}. We say that finitely many complex numbers \emph{need at most $n$ parameters}, if they are algebraic over a field which is generated over $\K$ by $n$ complex numbers. The $264$ entries of $\mathsf P$ are algebraically independent over $\K$. So it is impossible that they need at most $263$ parameters.

\emph{Step 1: there are finitely many exceptional points.} The point $[1:1:0]$ is the point $s=0$ in \eqref{eq:conicparameter}. The space $\mathsf E_i(1,1,0)$ has a basis with entries in $\K$. The determinant of $\mathsf P$ on this basis is a polynomial in the entries of $\mathsf P$ with coefficients in $\K$, and it is not identically zero. So $\mathsf P$ is injective on $\mathsf E_i(1,1,0)$, and $\mathsf P\mathsf D_i(\ba(0))$ has rank 12. The minors of size 12 of $\mathsf P\mathsf D_i(\ba(s))$ are polynomials in $s$, and one of them is not identically zero. Hence the rank is less than 12 only for finitely many $s$, and these are the exceptional points, together with possibly $s=\infty$.

\emph{Step 2: the kernel at an exceptional point.} Let $[\ba]$ be exceptional for $i$, and let $w\in\mathsf E_i(\ba)$ be a nonzero vector with $\mathsf Pw=0$. We claim that
\begin{equation}\label{eq:notinkernel}
 w\notin\mathsf D_i(\ba)(\ker\mathbf l_d).
\end{equation}
Otherwise we count as follows. The point $[\ba]$ needs at most one parameter by \eqref{eq:conicparameter}. By Lemma~\ref{lem:conicrank}(1) the space $\ker\mathbf l_d$ has dimension 12 and contains $\ker\mathsf D_i(\ba)$. So the space in \eqref{eq:notinkernel} has dimension 11. By row reduction it has a basis which needs no further parameters. We may assume that one of the coordinates of $w$ in this basis is equal to $1$, and the other 10 coordinates need at most 10 more parameters. Now $\mathsf Pw=0$ is one linear equation for the 22 entries in each row of $\mathsf P$. So after $w$ is fixed, each of the 12 rows needs at most 21 parameters. In sum, the entries of $\mathsf P$ need at most
\[
 1+10+12\cdot21=263
\]
parameters. This is impossible.

\emph{Step 3: no point is exceptional for 2 contacts.} Suppose that $[\ba]$ is exceptional for $i$ and for $i'\ne i$, with nonzero vectors $w\in\mathsf E_i(\ba)$ and $w'\in\mathsf E_{i'}(\ba)$ such that $\mathsf Pw=\mathsf Pw'=0$. If $w,w'$ are linearly independent, we have 2 independent equations for each row of $\mathsf P$. Since both spaces have dimension 12, the entries of $\mathsf P$ need at most
\[
 1+11+11+12\cdot20=263
\]
parameters. If $w,w'$ are proportional, then $w\in\mathsf E_i(\ba)\cap\mathsf E_{i'}(\ba)$. If this intersection has dimension at most 11, we need at most $1+10+12\cdot21=263$ parameters as in Step~2. In the last case $\mathsf E_i(\ba)=\mathsf E_{i'}(\ba)$. This means that the matrix $(\mathsf D_i(\ba),\mathsf D_{i'}(\ba))$ with 26 columns has rank 12. By Lemma~\ref{lem:conicrank}(2) this is not the case at $\ba=(1,0,1)$, that is, for $s=1$. So one of its minors of size 13 is a polynomial in $s$ which is not identically zero, and its coefficients are in $\K$. Hence $[\ba]$ needs no parameter, and $\mathsf P$ needs at most
\[
 0+11+12\cdot21=263
\]
parameters. All 3 cases are impossible.

\emph{Step 4: the solution.} Let $\mathbf p_0\in\cC$. We choose a coordinate subspace of $\C^{13}$ of dimension 12 which is complementary to $\ker\mathsf D_i(\mathbf p_0)$. By Lemma~\ref{lem:conicrank}(1) it is also complementary to $\ker\mathsf D_i(\ba)$ for $\ba$ near $\mathbf p_0$. If $[\ba]$ is not exceptional for $i$, the equation \eqref{eq:analyticsolution} has a unique solution in this subspace. Since $\mathsf D_i(\ba)$ and $\cA_i(\ba)$ are linear in $\ba$, it depends only on the point $[\ba]$. By Cramer's rule it is a rational function on $\cC$, and it is regular at $\mathbf p_0$ if $\mathbf p_0$ is not exceptional for $i$. Solutions which we get from different subspaces differ by elements of $\ker\mathsf D_i(\ba)$. Since $\mathbf l_d$ vanishes on this kernel, the function
\[
 \cR(\ba):=\sum_{e=0}^3\alpha_e\sum_{d=0}^2\mathbf l_d\,\mathbf v_{de}(\ba)
\]
is a well defined rational function on $\cC$. For $\ba=(1,z)$ with a real unit vector $z$, the equations \eqref{eq:rowL} and \eqref{eq:analyticsolution} give
\[
 \mathbf l_d\mathbf v_{de}(\ba)=L_{dez}\mathsf P\mathsf D_i(\ba)\mathbf v_{de}(\ba)=L_{dez}J\cA_{dez},\qquad\text{so}\qquad\cR(\ba)=\cR_z(J).
\]
Thus $\cR$ is constant on infinitely many points of $\cC$. So it is constant on $\cC$.

Suppose that the solution $\mathbf v_i$ in the subspace above has a pole of order $m\ge1$ at $\mathbf p_0$. Let $\varsigma$ be a local coordinate on $\cC$ with $\varsigma(\mathbf p_0)=0$. Then $\mathbf v_i=\varsigma^{-m}(\mathbf v^0+O(\varsigma))$ with a vector $\mathbf v^0\ne0$ in the subspace. We multiply \eqref{eq:analyticsolution} by $\varsigma^m$ and let $\varsigma\to0$. This gives
\[
 \mathsf Pw=0\qquad\text{for}\qquad w:=\mathsf D_i(\mathbf p_0)\mathbf v^0 ,
\]
and $w\ne0$ since $\mathbf v^0\notin\ker\mathsf D_i(\mathbf p_0)$. So $\mathbf p_0$ is exceptional for $i$, and $\mathbf l_d\mathbf v^0\ne0$ by \eqref{eq:notinkernel}. Since $\alpha_e\ne0$ by Lemma~\ref{lem:digits}, the term $\alpha_e\mathbf l_d\mathbf v_i$ of $\cR$ has a pole at $\mathbf p_0$. By Step~3 the point $\mathbf p_0$ is not exceptional for the other 11 contacts, so their terms are regular at $\mathbf p_0$. Hence $\cR$ has a pole at $\mathbf p_0$, a contradiction.
\end{proof}

\subsection{One translation at each contact}
Now we use that a rational function without poles on $\cC$ is constant.

\begin{lemma}[One translation at each contact]\label{lem:onetranslation}
Let $J$ be as in Lemma~\ref{lem:poles}. Then for each $i=(d,e)$ there is a vector $\mathbf v_i\in\C^{13}$ with
\begin{equation}\label{eq:rigidity}
 J\cA_i(\ba)=\mathsf P\,\mathsf D_i(\ba)\,\mathbf v_i\qquad\text{for all }\ba\in\C^3 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the solution up to one number.} Comparing the coefficients of $h^2,hu,hv,u^2,uv$ in \eqref{eq:kernelidentity} we get a constant column $\mathbf q_i\in\C^{22}$ with
\begin{equation}\label{eq:columnq}
 \mathsf D_i(\ba)\mathbf b_d=-u\,\mathbf q_i,\qquad\mathsf D_i(\ba)\mathbf b_d'=h\,\mathbf q_i .
\end{equation}
Let $\mathbf v_i(\ba)$ be the solution of Lemma~\ref{lem:poles}. We write it as
\[
 \mathbf v_i(\ba)=\mathbf v'(\ba)+\beta(\ba)\mathbf b_d+\beta'(\ba)\mathbf b_d',
\]
where $\mathbf v'(\ba)$ is in a fixed complement of the plane spanned by $\mathbf b_d,\mathbf b_d'$. The representative $\mathbf v_i(\ba)$ is unique up to multiples of $h\mathbf b_d+u\mathbf b_d'$. So the vector $\mathbf v'(\ba)$ and the number
\[
 \omega_i(\ba):=h\beta'(\ba)-u\beta(\ba)
\]
do not depend on the choice of the representative. By Lemma~\ref{lem:poles}, $\mathbf v'$ is a rational function without poles on $\cC$. Since $\cC$ is a projective line by \eqref{eq:conicparameter}, $\mathbf v'$ is constant. For the second function we use the representative $\ba=\ba(s)$. Then $\omega_i(\ba(s))$ is a rational function of $s$ without poles in $\C$, and $s^{-2}\omega_i(\ba(s))$ is regular at $s=\infty$, since $s^{-2}\ba(s)$ is regular there. So $\omega_i(\ba(s))$ is a polynomial of degree at most $2$ in $s$. The 3 entries $1+s^2$, $1-s^2$, $2s$ of $\ba(s)$ form a basis of these polynomials. Hence
\[
 \omega_i(\ba)=\omega_i^hh+\omega_i^uu+\omega_i^vv
\]
with 3 constants $\omega_i^h,\omega_i^u,\omega_i^v$. Put $\mathbf v_i:=\mathbf v'-\omega_i^u\mathbf b_d+\omega_i^h\mathbf b_d'$. By \eqref{eq:columnq} we have
\begin{align*}
 \mathsf D_i(\ba)\mathbf v_i(\ba)&=\mathsf D_i(\ba)\mathbf v'+\omega_i(\ba)\,\mathbf q_i,\\
 \mathsf D_i(\ba)\mathbf v_i&=\mathsf D_i(\ba)\mathbf v'+(\omega_i^uu+\omega_i^hh)\,\mathbf q_i .
\end{align*}
Together with \eqref{eq:analyticsolution} we get
\begin{equation}\label{eq:onenumber}
 J\cA_i(\ba)=\mathsf P\,\mathsf D_i(\ba)\,\mathbf v_i+\omega_i^v\,v\,\mathsf P\mathbf q_i .
\end{equation}
Both sides are linear in $\ba$, and the points of $\cC$ span $\C^3$. So \eqref{eq:onenumber} holds for all $\ba\in\C^3$.

\emph{Step 2: the number $\omega_i^v$ is zero.} Put $\ba_v:=(0,0,1)$. By \eqref{eq:lift} the only nonzero entries of $\cA_i(\ba_v)$ are $v=1$ and $Z=C_e+C_e^2$. So $\cA_i(\ba_v)$ and the matrix $\mathsf D^{(e)}:=\mathsf D_i(\ba_v)$ depend only on $e$. By \eqref{eq:columnq} with $d=0$ and $d=2$, this matrix vanishes on $\mathbf b_0,\mathbf b_0',\mathbf b_2,\mathbf b_2'$. These vectors span the 4 places $hA,T_A$, so $\mathsf D^{(e)}$ has rank at most 9.

Consider the 2 entries of $\C^{22}$ which belong to the forms $hT_A-uA$. The derivative of these forms in the direction $\mathbf v$ is $h\dot T_A-u\dot A$. So these 2 entries vanish on the image of $\mathsf D^{(e)}$, and on $\mathbf q_{de}=\mathsf D_{de}(1,0,0)\mathbf b_d'$ they are equal to $\mathsf r_d$.

Fix $e$, and let $d\ne d'$. The left side of \eqref{eq:onenumber} at $\ba_v$ is the same for $(d,e)$ and $(d',e)$. Subtracting the 2 equations we get
\[
 \mathsf P\Bigl(\mathsf D^{(e)}(\mathbf v_{de}-\mathbf v_{d'e})+\omega_{de}^v\,\mathbf q_{de}-\omega_{d'e}^v\,\mathbf q_{d'e}\Bigr)=0 .
\]
The vector in the brackets is in the space spanned by the image of $\mathsf D^{(e)}$ and by $\mathbf q_{de},\mathbf q_{d'e}$. This space has dimension at most 11 and a basis with entries in $\K$. So $\mathsf P$ is injective on it by the choice of $\mathsf P$, and the vector in the brackets is zero. Taking the 2 entries above, we get
\[
 \omega_{de}^v\,\mathsf r_d=\omega_{d'e}^v\,\mathsf r_{d'} .
\]
The vectors $\mathsf r_0,\mathsf r_1,\mathsf r_2$ are pairwise linearly independent. Hence $\omega_{de}^v=0$ for all $d$ and $e$, and \eqref{eq:onenumber} is \eqref{eq:rigidity}.
\end{proof}

\subsection{The 12 translations agree}\label{subsec:agree}
Now we compare the vectors $\mathbf v_i$ of Lemma~\ref{lem:onetranslation} for the 12 contacts.

\begin{lemma}[The 12 translations agree]\label{lem:agree}
Let $J\colon\C^{16}\to\C^{12}$ be a linear map, and let $\mathbf v_i\in\C^{13}$ be vectors which satisfy \eqref{eq:rigidity} for the 12 pairs $i=(d,e)$. Then all $\mathbf v_i$ are equal to one vector $\mathbf v_*$, and $J\cA=G_U(\cA)\mathbf v_*$ for all $\cA\in\C^{16}$.
\end{lemma}

The equations \eqref{eq:rigidity} are a homogeneous linear system for $J$ and the 12 vectors $\mathbf v_i$, that is, for $192+156=348$ unknown numbers. For every $\mathbf v_*\in\C^{13}$ it has the solution
\[
 J\cA=\mathsf P\,\mathsf Q_U(\cA)\mathbf v_*,\qquad\mathbf v_i=\mathbf v_* .
\]
We call these solutions the \emph{common translations}. They form a space of dimension 13, and we have to show that there are no other solutions. We firstly add 4 equations for each contact, which follow from \eqref{eq:rigidity}. Then we show that it suffices to consider special values of the parameters.

\emph{Additional equations.} We use the notation $\mathbf v=(\dot x,\dots,\dot T_P)$ of the proof of Lemma~\ref{lem:conicrank}, and we put
\[
 X':=\dot X+\delta_0\dot Z,\qquad Y':=\dot Y-\delta_0\dot Z,\qquad\varsigma_e:=C_e+C_e^2 .
\]
Consider the coefficient of $v$ in $\mathsf D_i(\ba)\mathbf v$. This is the derivative of $\mathsf Q$ at $\cA_i(0,0,1)$, where the only nonzero entries are $v=1$ and $Z=\varsigma_e$. At this point the derivative of $\Xi=uZ-vT$ is $-(\dot T_C+\dot T_D)$, and the derivatives of $\mathsf I,\mathsf J$ vanish. The derivatives of $U_*,V_*,W_*$ in \eqref{eq:aux28} are $\dot Z$, $Y'$ and $(a_2-a_1)Y'$, so
\[
 2\delta_0\dot H_*=-2\delta_0\dot\Xi+Y'+\varsigma_e(\dot Y-\dot X)-(a_2-a_1)Y' .
\]
It follows that the forms for $Z$ and $T_C$ in \eqref{eq:nine}, the last form in \eqref{eq:aux28} and the form \eqref{eq:lastform} have the coefficients
\begin{gather*}
 -(X'+Y'),\qquad\delta_0(\dot T_C+\dot T_D),\\
 -(\dot T_C+\dot T_D)+\delta_0^{-1}\bigl(\varsigma_e(X'-Y')-(1+a_1-a_2)Y'\bigr),\\
 \varsigma_e(\dot T_C-\dot T_D)+a_1\dot T_C-(1-a_2)\dot T_D .
\end{gather*}
In each of the other forms the coefficient of $v$ is a multiple of $\dot T_C+\dot T_D$, which comes from $\Xi$ and does not depend on $i$. Thus the coefficient of $v$ in $\mathsf D_i(\ba)\mathbf v$ is the image of the 4 numbers
\begin{equation}\label{eq:fourfunctions}
\begin{gathered}
 X'+Y',\qquad\varsigma_e(X'-Y')-(1+a_1-a_2)Y',\\
 \dot T_C+\dot T_D,\qquad\varsigma_e(\dot T_C-\dot T_D)+a_1\dot T_C-(1-a_2)\dot T_D
\end{gathered}
\end{equation}
under one fixed linear map $\C^4\to\C^{22}$ with coefficients in $\K$. The 4 coefficients above show that this map is injective. By the choice of $\mathsf P$, the composition of this map with $\mathsf P$ is also injective. On the other hand, the coefficient of $v$ in $J\cA_i(\ba)$ is $J\cA_i(0,0,1)$, which is an affine function of $\varsigma_e$ with coefficients which do not depend on $i$. Hence \eqref{eq:rigidity} implies the following: for each of the 4 expressions in \eqref{eq:fourfunctions}, evaluated at $\mathbf v=\mathbf v_i$, there are 2 constants $\kappa',\kappa''$ such that
\begin{equation}\label{eq:fouraffine}
 \text{the expression is equal to }\kappa'+\kappa''\varsigma_e\text{ for all 12 pairs }i=(d,e).
\end{equation}
We add these equations to the system, with the $8$ constants as new unknowns. The common translations satisfy them.

\emph{Special values are sufficient.} The system \eqref{eq:rigidity}, \eqref{eq:fouraffine} has $348+8=356$ unknowns. Its coefficients are rational functions of the 8 parameters $C_0,C_1,C_2,\lambda_0,\mathsf g_2,\tau,\delta_0,\nu$ and of the entries of $\mathsf P$, with rational coefficients. Suppose that for one choice of complex values of these variables, for which the denominators are not zero, the space of solutions has dimension 13. Then the matrix of the system has a minor of size $343$ which is not zero at these values. So this minor is not identically zero, and it is not zero at our parameters either, since they are algebraically independent. Hence the space of solutions for our parameters has dimension at most 13, so it consists of the common translations. Thus Lemma~\ref{lem:agree} follows from the next lemma.

\begin{lemma}[Special values]\label{lem:special}
Let $C_0,C_1,C_2,C_3$ be the numbers $1,\mathrm i,-1,-\mathrm i$, and let
\begin{equation}\label{eq:specialvalues}
 \lambda_0=0,\qquad\mathsf g_2=1,\qquad\tau=-4,\qquad\delta_0=\nu=1 .
\end{equation}
Let $\mathsf P$ be the matrix for which the entries of $\mathsf P\mathsf Q$ are the 12 forms
\begin{equation}\label{eq:twelverows}
\begin{array}{@{}r@{\quad}l@{\qquad}r@{\quad}l@{}}
 (1)&y^2-hy,&(2)&hZ-ux-v(X+Y)+xy,\\[2pt]
 (3)&Y^2-2xT_D-\Xi-h^2,&(4)&Z^2-\Xi-2H_*-(X+Y)^2+T^2,\\[2pt]
 (5),(6)&hT_{A_j}-uA_j,&(7),(8)&(X+Y)T_{A_j}-(T_C+T_D)A_j,\\[2pt]
 (9),(10)&\cL_1,\ \cL_2,&(11),(12)&\cK_1,\ \cK_2+3\cK_1,
\end{array}
\end{equation}
where $j=1,2$ in the forms (5) to (8). Then every solution of \eqref{eq:rigidity} and \eqref{eq:fouraffine} is a common translation.
\end{lemma}

For these values $\sum_eC_e=0$ and $\prod_e(C-C_e)=C^4-1$, so $a_0=1$ and $a_1=a_2=0$. In particular the form (3) is the last equation of \eqref{eq:nine}. The number $\ell_*=1/\lambda_0$ does not occur in the system. Indeed $\lambda_0$ enters the 22 forms and the contacts only through $\mathsf F$, $\mathsf r_d$ and $\pi_d$, and the denominators $1+\lambda_0$, $\mathsf g\cdot\mathsf r_d$, $\delta_0$ and $\nu$ are not zero for the special values. The real curves and the inequalities of Section~\ref{sec:real} play no role here.

\subsection{The calculation for the special values}\label{subsec:special}
In this subsection we prove Lemma~\ref{lem:special}. From now on all parameters have the special values \eqref{eq:specialvalues}. We solve the equations by comparing coefficients of polynomials in $C$.

\subsubsection*{Functions of the contact}
Let $C$ be one of the 4 numbers $C_e$, and $D=C^2$. A function $f$ of the pair $(d,e)$ has a unique representation
\begin{equation}\label{eq:fourcoefficients}
 f=f_0+f_1C+f_2D+f_3C^3 ,
\end{equation}
where $f_0,\dots,f_3$ are functions of the type $d$. We compute products with $C^4=1$. For instance,
\begin{equation}\label{eq:sigmaproducts}
 \varsigma:=C+D,\qquad\varsigma^2=1+D+2C^3,\qquad\varsigma(1+2\varsigma)=2+C+3D+4C^3 .
\end{equation}
Let $x,y,o$ be the functions of the type which are $1$ for $d=1$, for $d=2$ and for $d=0$, respectively, and zero for the other types. We also write a function of the type as the triple of its values for $d=0,1,2$. Since $\lambda_0=0$ and $\mathsf g=(1,1)$, we have $\mathsf r_0=(1,0)$, $\mathsf r_1=(1,1)$ and $\mathsf r_2=(0,1)$, that is,
\begin{equation}\label{eq:specialtype}
 \mathsf r_d=(1-y,\,1-o),\qquad k:=\tau\pi_d=2-x-2y=(2,1,0).
\end{equation}
By \eqref{eq:specialtype} the entries of the contact $\cA_i(h,u,v)$ are
\begin{equation}\label{eq:specialcontact}
\begin{gathered}
 hx,\quad hy,\quad X=hC-ux,\quad Y=hD+ux,\quad hA=hC\mathsf r_d,\quad R=hk(1+D)+uy,\\
 Z=ux+v\varsigma,\quad T_C=uC,\quad T_D=uD,\quad T_A=uC\mathsf r_d,\quad T_P=uk(1+D).
\end{gathered}
\end{equation}
The functions $1,x,y$ are a basis of the functions of the type. A function $f=(f(0),f(1),f(2))$ is an affine function of $k$ if and only if $f(0)+f(2)=2f(1)$. In particular $x$ is not an affine function of $k$.

\subsubsection*{The rule for one form}
Consider one of the 12 forms in \eqref{eq:twelverows}, and let $\mathbf j=(j_h,j_u,j_v,j_x,\dots)$ be the corresponding row of $J$, where the indices are those of the 16 coordinates. We write the derivative of the form at $\cA_i(\ba)$ in the direction $\mathbf v_i$ as $h\fh+u\fu+v\fv$. So $\fh,\fu,\fv$ are functions of the contact $i$, and \eqref{eq:rigidity} says that $\mathbf j\cdot\cA_i(\ba)=h\fh+u\fu+v\fv$. By \eqref{eq:specialcontact} this means
\begin{equation}\label{eq:rowequations}
\begin{aligned}
 \fh&=j_h+j_xx+j_yy+(j_X+j_A\cdot\mathsf r_d)\,C+j_Y\,D+j_R\,k(1+D),\\
 \fu&=j_u+(j_Y-j_X+j_Z)\,x+j_R\,y+(j_{T_C}+j_{T_A}\cdot\mathsf r_d)\,C+j_{T_D}\,D+j_{T_P}\,k(1+D),\\
 \fv&=j_v+j_Z\,\varsigma .
\end{aligned}
\end{equation}
We use the notation \eqref{eq:fourcoefficients} for the coefficients of $\fh$ and $\fu$, and we draw 3 consequences. Firstly, there are no cubic terms,
\begin{equation}\label{eq:rulecubic}
 \fh_3=\fu_3=0 .
\end{equation}
Secondly, the coefficients of $D$ are affine functions of $k$,
\begin{equation}\label{eq:ruleaffine}
 \fh_2=\alpha_\fh+\beta_\fh k,\qquad\fu_2=\alpha_\fu+\beta_\fu k,
\end{equation}
with the constants $\alpha_\fh=j_Y$, $\beta_\fh=j_R$, $\alpha_\fu=j_{T_D}$, $\beta_\fu=j_{T_P}$. Thirdly, $\mathsf r_0-\mathsf r_1+\mathsf r_2=0$, which gives $j_X=[\fh_1]$, where we put $[f]:=f(0)-f(1)+f(2)$ for a function $f$ of the type. Hence
\begin{equation}\label{eq:rulecoupling}
 \fu_0-\beta_\fu k=j_u+\bigl(\alpha_\fh-[\fh_1]+j_Z\bigr)\,x+\beta_\fh\,y .
\end{equation}
We call the comparison of the coefficients of $x$ and of $y$ in \eqref{eq:rulecoupling} the \emph{$x$-equation} and the \emph{$y$-equation} of the form. Finally, if $\fh=\fu=\fv=0$, then $\mathbf j=0$. Indeed, the functions $1,\mathsf r_{d,1},\mathsf r_{d,2}$ of the type are linearly independent, and so are $1,x,y$. So the coefficients in \eqref{eq:rowequations} vanish one after the other.

\subsubsection*{The forms (1) to (4)}
Subtracting a common translation changes the 13 components of all $\mathbf v_i$ by constants. We use this to normalize the solution. For the special values, the 4 expressions in \eqref{eq:fourfunctions} are
\[
 X'+Y',\qquad\varsigma(X'-Y')-Y',\qquad\dot T_C+\dot T_D,\qquad\varsigma(\dot T_C-\dot T_D)-\dot T_D ,
\]
where $X'=\dot X+\dot Z$ and $Y'=\dot Y-\dot Z$. If $X',Y',\dot T_C,\dot T_D$ are constants, the constant terms of these 4 affine functions of $\varsigma$ are $X'+Y'$, $-Y'$, $\dot T_C+\dot T_D$, $-\dot T_D$. So we may assume that in \eqref{eq:fouraffine} the 4 constant terms $\kappa'$ are zero. We may also assume that $\dot x_0,\dot y_0,\dot Z_0,\dot R_0,(\dot T_P)_0$ vanish for the type $d=0$.

\emph{Solving for $X',Y',\dot T_C,\dot T_D$.} We write $X'+Y'=2p\,\varsigma$ and $Y'=p\,\varsigma+f$, so $X'=p\,\varsigma-f$. The second expression is $-(1+2\varsigma)f-p\,\varsigma$. So $(1+2\varsigma)f$ is a constant multiple of $\varsigma$. We have
\begin{equation}\label{eq:sigmaprime}
 (1+2\varsigma)\,\varsigma'=5\,\varsigma\qquad\text{for}\qquad\varsigma':=2+C-D .
\end{equation}
Indeed $(1+2C+2D)(2+C-D)=2+5C+5D-2D^2$, since the terms with $C^3$ cancel, and $D^2=1$. The numbers $1+2\varsigma=5,\,-1+2\mathrm i,\,1,\,-1-2\mathrm i$ for $C=1,\mathrm i,-1,-\mathrm i$ are not zero. Hence $f=q\,\varsigma'$ with a constant $q$. The same argument applies to $\dot T_C,\dot T_D$. In sum, there are 4 constants $p,q,s,t$ with
\begin{equation}\label{eq:pqst}
 X'=p\,\varsigma-q\,\varsigma',\qquad Y'=p\,\varsigma+q\,\varsigma',\qquad\dot T_C=s\,\varsigma-t\,\varsigma',\qquad\dot T_D=s\,\varsigma+t\,\varsigma' .
\end{equation}
In particular
\begin{equation}\label{eq:Yexpanded}
 Y'=2q+(p+q)C+(p-q)D,\qquad\dot T_D=2t+(s+t)C+(s-t)D .
\end{equation}

\emph{The derivatives.} For the special values we have $V_*=vY-vZ+h(X+Y)-uT$ and $W_*=hv$ in \eqref{eq:aux28}. So the form (4) is
\[
 Z^2+\Xi-x(T_C-T_D)-vY+vZ-h(X+Y)+uT-Z(Y-X)+hv-(X+Y)^2+T^2 .
\]
By \eqref{eq:specialcontact}, at the contact $X+Y=h\varsigma$, $Y-X=h(D-C)+2ux$, $T=u\varsigma$ and $T_C-T_D=u(C-D)$. Moreover $\dot X+\dot Y=X'+Y'$ and $\dot Y-\dot X=Y'-X'+2\dot Z$. So the derivative of the form (4) has the coefficients
\begin{align*}
 \fh&=(C-D)\dot Z-x(\dot T_C-\dot T_D)-(1+2\varsigma)(X'+Y'),\\
 \fu&=(D-C)\dot x-x(Y'-X')+(1-2x)\dot Z+(1+2\varsigma)(\dot T_C+\dot T_D),\\
 \fv&=\varsigma(X'-Y')-Y'-(\dot T_C+\dot T_D).
\end{align*}
We insert \eqref{eq:pqst} and use \eqref{eq:sigmaprime}. Together with the first 3 forms, which are differentiated directly, we get
\begin{equation}\label{eq:firstfourrows}
\begin{array}{@{}c|l|l@{}}
 &\fh&\fu\\ \hline
 (1)&(2y-1)\dot y&0\\
 (2)&\dot Z+x\dot y+y\dot x&-\dot x\\
 (3)&2D(Y'+\dot Z)-2x\dot T_D&2xY'+(2x-1)\dot Z-2D\dot x\\
 (4)&(C-D)\dot Z+2tx\,\varsigma'-2p\,\varsigma(1+2\varsigma)&(D-C)\dot x-2qx\,\varsigma'+(1-2x)\dot Z+2s\,\varsigma(1+2\varsigma)
\end{array}
\end{equation}
and $\fv=0$, $-2p\,\varsigma$, $2s\,\varsigma$, $-(p+5q+2s)\,\varsigma$ for the forms (1), (2), (3), (4). So the numbers $j_Z$ of these forms are $0$, $-2p$, $2s$ and $-(p+5q+2s)$.

\emph{The cubic terms.} We apply \eqref{eq:rulecubic} to the table \eqref{eq:firstfourrows}. The forms (1) and (2) give $\dot y_3=0$, $\dot x_3=0$ and $\dot Z_3=0$. For functions $f$ without cubic term we have
\begin{equation}\label{eq:twoproducts}
 Df=f_2+f_0D+f_1C^3,\qquad(C-D)f=-f_2+f_0C+(f_1-f_0)D+(f_2-f_1)C^3 .
\end{equation}
So by \eqref{eq:Yexpanded} the cubic terms of $\fh$ and $\fu$ for the form (3) are $2(p+q+\dot Z_1)$ and $-2\dot x_1$. By \eqref{eq:sigmaproducts} those for the form (4) are $\dot Z_2-\dot Z_1-8p$ and $-\dot x_2+8s$. Since all of them vanish, we get
\begin{equation}\label{eq:Zandx}
 \dot Z_1=-p-q,\qquad\dot Z_2=7p-q,\qquad\dot x_1=0,\qquad\dot x_2=8s .
\end{equation}

\emph{The coefficients of $D$.} By \eqref{eq:Yexpanded}, \eqref{eq:twoproducts} and \eqref{eq:Zandx}, for the form (3) these are
\[
 \fh_2=4q+2\bigl(\dot Z_0-(s-t)x\bigr),\qquad\fu_2=-(7p-q)-2\bigl(\dot x_0-(8p-2q)x\bigr).
\]
By \eqref{eq:ruleaffine} both are affine functions of $k$. Since $\dot Z_0$ and $\dot x_0$ vanish for $d=0$, where $k=2$ and $x=0$, there are constants $p_1,p_2$ with
\begin{equation}\label{eq:Z0x0}
 \dot Z_0=(s-t)x+p_1(k-2),\qquad\dot x_0=(8p-2q)x+p_2(k-2).
\end{equation}
For the form (4) we have by \eqref{eq:sigmaproducts}, \eqref{eq:twoproducts}, \eqref{eq:Zandx} and \eqref{eq:Z0x0}
\begin{align*}
 \fh_2&=\dot Z_1-\dot Z_0-2tx-6p=-7p-q-p_1(k-2)-(s+t)\,x,\\
 \fu_2&=\dot x_0+2qx+(1-2x)\dot Z_2+6s=7p-q+6s+p_2(k-2)+(2q-6p)\,x .
\end{align*}
Both are affine functions of $k$, but $x$ is not. So
\begin{equation}\label{eq:tandq}
 t=-s,\qquad q=3p .
\end{equation}
For the form (1) we have $\fu=\fv=0$, so \eqref{eq:rulecoupling} gives $\beta_\fh=0$ and $\alpha_\fh=[\fh_1]$. Thus $\fh_2=(2y-1)\dot y_2$ is a constant $p_3$. Since $(2y-1)^2=1$, this means $\dot y_2=(2y-1)p_3$. For the form (2) we now get, since $q=3p$ by \eqref{eq:tandq},
\[
 \fh_2=\dot Z_2+x\dot y_2+y\dot x_2=4p-p_3x+8s\,y .
\]
This is an affine function of $k=2-x-2y$ if and only if $8s=-2p_3$. So
\[
 p_3=-4s,\qquad\fh_2=4p+8s-4s\,k .
\]

\emph{The $y$-equations.} For the form (2) we have $\fu_0=-\dot x_0$, $\beta_\fu=0$ since $\fu_2=-8s$, and $\beta_\fh=-4s$. The coefficient of $y$ in $-\dot x_0$ is $2p_2$. So $2p_2=-4s$. For the form (3) we have $\beta_\fh=2p_1$ and $\beta_\fu=-2p_2$ by the formulas above, and
\[
 \fu_0=4qx+(2x-1)\dot Z_0-2\dot x_2 .
\]
The coefficient of $y$ in $(2x-1)\dot Z_0$ is $2p_1$, and in $-\beta_\fu k=2p_2k$ it is $-4p_2$. So the $y$-equation is $2p_1-4p_2=2p_1$. It follows that $p_2=0$, and hence $s=t=p_3=0$.

\emph{The $x$-equations.} For the form (3) we now have $\fh_1=0$ by \eqref{eq:twoproducts}, $j_Z=2s=0$, $\alpha_\fh=4q-4p_1$, and $\fu_0=4qx+(2x-1)p_1(k-2)$ with $\beta_\fu=0$. Since $(2x-1)(k-2)=(2x-1)(-x-2y)=-x+2y$, the $x$-equation is
\[
 4q-p_1=4q-4p_1,\qquad\text{hence}\qquad p_1=0 .
\]
Therefore $\dot Z=-4pC+4pD$ and $\dot x=(8p-2q)x=2px$. For the form (4) this gives
\[
 \fh_1=-2p,\qquad\fh_2=-10p,\qquad\fu_0=-4qx=-12px,\qquad\fu_2=4p,\qquad j_Z=-(p+5q)=-16p ,
\]
and the $x$-equation is $-12p=-10p+2p-16p$. So $p=0$, and $q=0$. In sum
\[
 \dot x=0,\qquad\dot Z=0,\qquad X'=Y'=0,\qquad\dot T_C=\dot T_D=0,\qquad\text{so also}\qquad\dot X=\dot Y=0 .
\]
Finally, we have $\dot y_2=0$ since $p_3=0$. The form (2) has $\fh=x\dot y$ and $\fu=\fv=0$, so its $x$-equation is $0=-[x\dot y_1]=\dot y_1(1)$. The $x$-equation of the form (1) is $0=-[(2y-1)\dot y_1]=\dot y_1(0)-\dot y_1(1)-\dot y_1(2)$. So $\dot y_1(0)=\dot y_1(2)$. Since $\dot y_0(0)=0$, there are constants $q_1,q_2,q_3$ with
\begin{equation}\label{eq:doty}
 \dot y=q_1x+q_2y+q_3(1-x)\,C .
\end{equation}

\subsubsection*{The forms (5) to (8)}
Fix $j\in\{1,2\}$. The derivatives of the forms $hT_{A_j}-uA_j$ and $(X+Y)T_{A_j}-(T_C+T_D)A_j$ have the coefficients
\[
 (\fh,\fu)=(\dot T_{A_j},\,-\dot A_j)\qquad\text{and}\qquad(\fh,\fu)=(\varsigma\,\dot T_{A_j},\,-\varsigma\,\dot A_j),
\]
and $\fv=0$, since $\dot X+\dot Y=\dot T_C+\dot T_D=0$. Let $f$ be one of the 2 functions $\dot A_j,\dot T_{A_j}$. By \eqref{eq:rulecubic} for the first form, $f$ has no cubic term. Then
\[
 \varsigma f=f_2+f_0C+(f_0+f_1)D+(f_1+f_2)C^3 ,
\]
and \eqref{eq:rulecubic} for the second form gives $f_1=-f_2$. By \eqref{eq:ruleaffine} the functions $f_2$ and $f_0+f_1=f_0-f_2$ are affine functions of $k$, and so is $f_0$. We subtract a common translation such that the constant term of $f_0$ vanishes. So there are constants $\alpha,\beta,\gamma,\alpha',\beta',\gamma'$ with
\[
 \dot A_j=\alpha k+(\beta k+\gamma)(D-C),\qquad\dot T_{A_j}=\alpha'k+(\beta'k+\gamma')(D-C).
\]
For such functions $\varsigma f=f_2+f_0C+(f_0-f_2)D$. We have $[k]=2-1+0=1$ and $[1]=1$. For the first form
\[
 \fh_1=-(\beta'k+\gamma'),\quad\fh_2=\beta'k+\gamma',\quad\fu_0=-\alpha k,\quad\fu_2=-(\beta k+\gamma).
\]
So $\fu_0-\beta_\fu k=(\beta-\alpha)k$. For the second form
\[
 \fh_1=\alpha'k,\quad\fh_2=(\alpha'-\beta')k-\gamma',\quad\fu_0=-(\beta k+\gamma),\quad\fu_2=-(\alpha-\beta)k+\gamma .
\]
So $\fu_0-\beta_\fu k=(\alpha-2\beta)k-\gamma$. Since $k=2-x-2y$, the $x$-equations and the $y$-equations are
\begin{align*}
 \alpha-\beta&=2\gamma'+\beta',&2(\alpha-\beta)&=\beta',\\
 2\beta-\alpha&=-\gamma'-\alpha',&2(2\beta-\alpha)&=\alpha'-\beta' .
\end{align*}
The first line gives $\beta'=2(\alpha-\beta)$ and $\gamma'=-(\alpha-\beta)/2$. The last equation gives $\alpha'=2(2\beta-\alpha)+\beta'=2\beta$. Then the third equation is $2\beta-\alpha=(\alpha-\beta)/2-2\beta$, that is, $\alpha=3\beta$. So $\alpha'=2\beta$, $\beta'=4\beta$, $\gamma'=-\beta$. In sum, for $j=1,2$ there are constants $\beta_j,\gamma_j$ with
\begin{equation}\label{eq:dotA}
 \dot A_j=\beta_j\,k(3+D-C)+\gamma_j(D-C),\qquad\dot T_{A_j}=\beta_j\bigl(2k+(4k-1)(D-C)\bigr).
\end{equation}

\subsubsection*{The forms (9) to (12)}
We write only those terms which contain one of the variables $y,A_1,A_2,R,T_{A_1},T_{A_2},T_P$, since the derivatives of the other variables are zero. By \eqref{eq:shape} the special values give
\begin{align*}
 \mathsf G_1&=A_1^2+A_2^2-2C(A_1+A_2)+(1+x)D+2k(1+D)-(1+D)P,\\
 \mathsf G_2&=P^2-4\bigl(A_1^2-2CA_1+(1-y)D\bigr)-2(4-3x-4y)(1+D).
\end{align*}
Here $4-3x-4y$ is the affine extension of $k^2=(4,1,0)$. So the terms with $y$ are $y(-4-4D)$ in $\mathsf G_1$ and $y(8+12D)$ in $\mathsf G_2$, and $m_1=-4$, $m_2=12$. By \eqref{eq:representatives}--\eqref{eq:Krules} we get
\begin{align*}
 \cL_1&=A_1^2+A_2^2-2X(A_1+A_2)-2x(T_{A_1}+T_{A_2})-4y(h+Y)+y(u+T_D)\\
 &\quad-(h+Y)R+xT_P+\cdots,\\
 \cL_2&=R^2-uR+(h-2y)T_P-4A_1^2+8XA_1+8xT_{A_1}+y(8h+12Y)+\cdots,\\
 \cK_1&=T_{A_1}^2+T_{A_2}^2-2T_C(T_{A_1}+T_{A_2})-(u+T_D)(T_P+4R)\\
 &\quad+4(A_1T_{A_1}+A_2T_{A_2})-8T_C(A_1+A_2)-16y(u+T_D)+\cdots,\\
 \cK_2+3\cK_1&=T_P^2-3(u+T_D)T_P+4hT_P-4uR\\
 &\quad-T_{A_1}^2+3T_{A_2}^2+2T_C(T_{A_1}-3T_{A_2})+\cdots .
\end{align*}
In the last form $\mathsf W$ cancels, since $-m_2-3m_1=0$. In the derivative of the form (11), the factor $h$ occurs only in the term which comes from $4(A_1T_{A_1}+A_2T_{A_2})$. It gives
\[
 \fh=4C\bigl((1-y)\dot T_{A_1}+(1-o)\dot T_{A_2}\bigr).
\]
By \eqref{eq:dotA} its cubic term is $4(4k-1)\bigl((1-y)\beta_1+(1-o)\beta_2\bigr)=0$. For the type $0$ this is $28\beta_1=0$, and for the type $2$ it is $-4\beta_2=0$. Hence
\[
 \dot T_A=0,\qquad\dot A_j=\gamma_j(D-C).
\]
The constants $s,t$ in \eqref{eq:pqst} are zero, so we may write $r:=\dot R$ and $t:=\dot T_P$. The derivatives of the 4 forms at the contact \eqref{eq:specialcontact} are now
\begin{equation}\label{eq:lastfourrows}
\begin{array}{@{}r|l|l@{}}
 &\fh&\fu\\ \hline
 (9)&-2C(y\dot A_1+o\dot A_2)-(1+D)(r+4\dot y)+xt&(1+D-4x)\dot y-xr+2x(\dot A_1+\dot A_2)\\
 (10)&8Cy\dot A_1+(8+12D)\dot y+2k(1+D)r+(1-2y)t&\,\bigl(12x-2k(1+D)\bigr)\dot y+(2y-1)r-8x\dot A_1\\
 (11)&0&-(1+D)(t+4r+16\dot y)+\cdots\\
 (12)&4t&(2k-3)(1+D)t-4r
\end{array}
\end{equation}
where the dots stand for terms with $\dot A_1,\dot A_2$, and $\fv=0$ in all 4 rows.

\emph{The cubic terms.} The cubic term of $(1+D)f$ is $f_1+f_3$. So the form (12) gives $t_3=0$ and $4r_3=(2k-3)t_1$. For $\fu$ in the forms (9) and (10) we get by \eqref{eq:doty}
\[
 q_3(1-x)-xr_3=0,\qquad-2kq_3(1-x)+(2y-1)r_3=0 .
\]
The first equation for the type $0$ gives $q_3=0$, and then the second one gives $r_3=0$. Since $2k-3=(1,-1,-3)$ has no zero, we get $t_1=0$. For $\fh$ in the forms (9) and (10) we use $C(D-C)=C^3-D$, and get
\[
 -2(y\gamma_1+o\gamma_2)-r_1=0,\qquad8y\gamma_1+2kr_1=0 .
\]
For the type $2$, where $k=0$, the second equation gives $\gamma_1=0$. For the type $0$ it gives $r_1=0$, and then the first equation gives $\gamma_2=0$. So $\dot A=0$ and $r_1=0$, and the remaining functions $\dot y,r,t$ contain only $1$ and $D$.

\emph{The remaining linear equations.} We write functions of the type as triples. By \eqref{eq:doty} and by the normalization there are 12 numbers $q_1,q_2,a,b,c,b',c',g_0,g_1,g_2,g_1',g_2'$ with
\[
 \dot y=(0,q_1,q_2),\quad r_2=(a,b,c),\quad r_0+r_2=(a,b',c'),\quad t_2=(g_0,g_1,g_2),\quad t_0+t_2=(g_0,g_1',g_2').
\]
Since $(1+D)(f_0+f_2D)=(f_0+f_2)(1+D)$, the table \eqref{eq:lastfourrows} gives
\begin{equation}\label{eq:lasttriples}
\begin{array}{@{}r|l|l@{}}
 &\fh_2&\fu_2\\ \hline
 (9)&(-a,\ -b'-4q_1+g_1,\ -c'-4q_2)&(0,\ q_1-b,\ q_2)\\
 (10)&(4a+g_0,\ 12q_1+2b'+g_1,\ 12q_2-g_2)&(-a,\ -2q_1-b,\ c)\\
 (12)&(4g_0,\ 4g_1,\ 4g_2)&(g_0-4a,\ -g_1'-4b,\ -3g_2'-4c)
\end{array}
\end{equation}
Moreover $\fu_0$ is equal to $(0,\,-3q_1-b'+b,\,q_2)$ for the form (9), to $(0,\,10q_1-b'+b,\,c'-c)$ for the form (10), and to $\fu_2+4(r_2-r_0)$ for the form (12). For the form (11) we have $\fh=0$ and $\fu_0=\fu_2=-(t_0+t_2)-4(r_0+r_2)-16\dot y$.

In all these rows $\fh_1=0$ and $j_Z=0$. If $\fh_2$ and $\fu_2$ are affine functions of $k=(2,1,0)$, then $\alpha_\fh=\fh_2(2)$, $2\beta_\fh=\fh_2(0)-\fh_2(2)$ and $2\beta_\fu=\fu_2(0)-\fu_2(2)$. So the $x$-equation and the $y$-equation are
\begin{equation}\label{eq:tripleequations}
 \fu_0(1)-\fu_0(0)+\beta_\fu=\fh_2(2),\qquad\fu_0(2)-\fu_0(0)+2\beta_\fu=\beta_\fh .
\end{equation}

\emph{The form (9).} Since $\fu_2$ in \eqref{eq:lasttriples} is affine, we have $q_2=2(q_1-b)$ and $2\beta_\fu=-q_2$. The $y$-equation in \eqref{eq:tripleequations} gives $\beta_\fh=0$, so $\fh_2$ is constant, that is,
\[
 b'=a-4q_1+g_1,\qquad c'=a-4q_2 .
\]
The $x$-equation is $-3q_1-b'+b-(q_1-b)=-a$. Inserting $b'$ we get $g_1=2b$.

\emph{The form (10).} Since $\fh_2$ is affine for the form (12), we have $g_0+g_2=2g_1=4b$. Since $\fu_2$ is affine for the form (10), we have
\[
 c=a-2(2q_1+b)=a-4q_1-2b .
\]
Since $\fh_2$ is affine for the form (10), we have $4a+g_0+12q_2-g_2=24q_1+4b'+2g_1$. With $b'=a-4q_1+2b$ and $q_2=2q_1-2b$ this gives $g_0-g_2=-16q_1+36b$. Together with $g_0+g_2=4b$ we get
\[
 g_0=-8q_1+20b,\qquad g_2=8q_1-16b .
\]
Now $2\beta_\fu=-a-c$ and $2\beta_\fh=4a+g_0-12q_2+g_2=4a+4b-12q_2$. So the $y$-equation is
\[
 c'-c-a-c=2a+2b-6q_2 .
\]
The left side is $-4q_2-2c$, so $q_2=a+b+c$. Inserting $q_2$ and $c$ we get $2a=6q_1-b$. The $x$-equation is
\[
 10q_1-b'+b-\frac{a+c}2=12q_2-g_2 .
\]
The left side is $16q_1-2a$, and the right side is $16q_1-8b$. So $2a=8b$.

\emph{The form (12).} Here $\fu_0-\beta_\fu k=\alpha_\fu+4(r_2-r_0)$. So by \eqref{eq:rulecoupling} the coefficient of $x$ in $4(r_2-r_0)$ is $\alpha_\fh=4g_2$. Since $r_2-r_0=2r_2-(r_0+r_2)=(a,\,2b-b',\,2c-c')$, this means
\[
 2b-b'-a=g_2 .
\]
Inserting $b'$ and $g_2$ we get $2a=16b-4q_1$. In sum $6q_1-b=8b=16b-4q_1$. So $q_1=2b$ and $12b=9b$, which gives $b=0$. Hence $q_1=a=0$, and then $q_2,c,b',c',g_0,g_1,g_2$ vanish as well.

\emph{The numbers $g_1',g_2'$.} The functions $\fu_2$ for the forms (11) and (12) are now $(0,-g_1',-g_2')$ and $(0,-g_1',-3g_2')$. Since they are affine functions of $k$, we have $g_2'=2g_1'$ and $3g_2'=2g_1'$. So $g_1'=g_2'=0$.

\begin{proof}[Proof of Lemma~\ref{lem:special}]
By the calculation above, after subtracting a common translation all 12 vectors $\mathbf v_i$ are zero. Then the derivatives of the 12 forms in the directions $\mathbf v_i$ vanish, and the remark after \eqref{eq:rulecoupling} shows that all rows of $J$ are zero. The constants in \eqref{eq:fouraffine} are zero as well, since $\varsigma$ takes at least 2 different values. So the original solution is a common translation.
\end{proof}

This also proves Lemma~\ref{lem:agree}, since $\mathsf P\mathsf Q_U=G_U$ for our parameters.

\subsection{The detection property}
\begin{proof}[Proof of Proposition~\ref{prop:quadrics}(3)]
For (3a), suppose that $\cR_z(J)$ does not depend on $z$. By Lemmas~\ref{lem:onetranslation} and~\ref{lem:agree} there is $\mathbf v_*\in\C^{13}$ with $J\cA=G_U(\cA)\mathbf v_*$ for all $\cA$. Since $J$ and $G$ are real, the same holds for the real part $c'\in\R^{13}$ of $\mathbf v_*$. Conversely, let $J\cA=G_U(\cA)c'$. At a contact we have
\[
 L_{dez}J\cA_{dez}=L_{dez}G_U(\cA_{dez})c'=\mathbf l_dc' .
\]
This number does not depend on $e$, and $\sum_e\alpha_e=\alpha\cdot\one=0$. So $\cR_z(J)=0$ for every unit vector $z$.

For (3b), let $\mu\in\R^{12}$ with $\sum_e\alpha_e\sum_dL_{dez}\mu=0$ for all unit vectors $z$. Since $h=1$ at the contacts, this is $\cR_z(J)=0$ for the linear map $J\cA:=h\mu$. By (3a) there is $c'$ with $h\mu=G_U(\cA)c'$ for all $\cA$. At $\cA=(0,0,c')$ this gives $2G(0,0,c')=0$, so $c'=0$ by Proposition~\ref{prop:quadrics}(1), and $\mu=0$.

For (3c), Euler's identity $G_hh+G_zz+G_UU=2G$ at a contact, where $G=0$ and $h=1$, gives
\[
 L_{dez}\,G_z(\cA_{dez})z=-L_{dez}\,G_h(\cA_{dez})-\mathbf l_d\,U .
\]
The last term depends only on the entries $hx,hy$ of the contact, hence only on $d$. So it does not contribute after the summation with the weights $\alpha_e$. If the function in (3c) vanished identically, we would have $\cR_z(J)=0$ for the linear map $J\cA:=G_h(\cA)$, and by (3a) there would be $c'$ with $G_h(\cA)=G_U(\cA)c'$ for all $\cA$. At $\cA=(1,0,-c')$ Euler's identity then gives $2G(1,0,-c')=G_h(\cA)-G_U(\cA)c'=0$. This is a real zero of $G$ with $h=1$ and $z=0$, which contradicts Proposition~\ref{prop:quadrics}(1).
\end{proof}

This completes the proof of Proposition~\ref{prop:quadrics}.

\begin{remark}[Rational coefficients]\label{rem:rational}
The coefficients of $G$ can also be chosen rational. Indeed, fix a complement of the space of translations in the space of linear maps $J\colon\R^{16}\to\R^{12}$. By Proposition~\ref{prop:quadrics}(3a), the continuous function
\[
 J\longmapsto\max_{|z|=1}\bigl|\cR_z(J)-\cR_{e_*}(J)\bigr|
\]
has a positive minimum on the unit sphere of this complement. The contacts, the rows $L_{dez}$ and the row $\alpha$ with the normalization $\alpha_0=1$ depend continuously on the parameters, uniformly in $z$. So the minimum stays positive if we change the parameters slightly, and the complement stays transverse to the translations, for which $\cR_z$ always vanishes. Hence (3a) also holds for all nearby parameters, and so do Lemma~\ref{lem:digits} and the properties (1) and (2). In particular we can take the 8 parameters and the entries of $\mathsf P$ rational.
\end{remark}

\subsection{The choice of the parameters}\label{subsec:finalproof}
We collect all the choices in their order. In particular, all of them are made independently of the possible period.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first fix the numbers $C_0,C_1,C_2,\lambda_0$ of Section~\ref{sec:digits}, and with them the 4 digits $c_e$ and the lengths $\ell_e$. We choose the tolerances $\varepsilon_1$ and $\Delta$ as in Section~\ref{subsec:parameters}, using Lemma~\ref{lem:digits}. The subspace $N_0$ in that lemma depends only on the direction of $\kappa$. So we may now choose the quadrics $G$ of Proposition~\ref{prop:quadrics} for this $\Delta$. We use the rotation $O$ of Section~\ref{subsec:clocks} and $b=10^{-5}$. We choose the constants $C_{\rm rec}$ and $C_*$ as in Sections~\ref{sec:recurrence} and~\ref{sec:exclusion}. They depend only on the fixed arcs, on the bounds \eqref{eq:enlarged}, and on products of a fixed number of factors. We fix the radius $R$ of Section~\ref{subsec:fiber} so large that it covers the bounded passages and the construction in Section~\ref{sec:recurrence}. The bounds which determine $R$ are uniform for small $r$.

Next, for each sufficiently small $r$ with $0<r<b^2$ we take $a=b/r>2$. The pairs of indices $(d,e)$ are finite in number and the direction of the plane clock varies in a compact set. By \eqref{eq:regulararc}--\eqref{eq:jetsmooth}, small fixed arcs about $E=c_e$ give regular boxes with the slope bound \eqref{eq:slopes} of Proposition~\ref{prop:round}, and the arguments which are used in Sections~\ref{sec:recurrence} and~\ref{sec:exclusion} lie strictly inside them. We use the scales \eqref{eq:scales} for the links of $f$ and of the perturbed maps, and we choose $\eta$ as in Section~\ref{subsec:tolerances}. Then we take the bounds $\Lambda,\Sigma$ of \eqref{eq:bunching} as small as required in Sections~\ref{subsec:tolerances} and~\ref{subsec:parameters}, and finally we take strong rates $0<\lambda<\sigma<\min\{\Lambda,\Sigma\}$ which are sufficiently small. The compact bounds and the estimates for the solved mark hold uniformly for all $(\xi,\zeta)$ in the rectangle $\cB$ of Section~\ref{subsec:tune}.

With these data, Proposition~\ref{prop:filter} gives the family of maps on $\R^3\times S^{25}$, which extend to $S^3\times S^{25}$ by the identity near the point at infinity of the base. The choice of the mark in Proposition~\ref{prop:mark} fixes a $C^\infty$ diffeomorphism $f$. By Proposition~\ref{prop:recurrent}, $f$ has a recurrent point $x_*$ in the compact set $\cK$, and $\cO$ is an open neighborhood of $\cK$.

We choose the neighborhood $\cV$ of $f$ in $\Diff^2(M)$ last. We require the strict inclusions of Lemmas~\ref{lem:order} and~\ref{lem:cones}, the local estimates of Sections~\ref{sec:passages} and~\ref{sec:links}, and the bounds \eqref{eq:rates30} of Section~\ref{subsec:parameters}. These are finitely many requirements, and none of them depends on a period.

Now let $g\in\cV$, and suppose that $x\in\cO$ and $g^N(x)=x$ for some $N\ge1$. By Lemma~\ref{lem:order} the step at $x$ is a mark. Following all $N$ steps, and counting the first mark only once, we get a nonempty finite cyclic list of bounded visits by Proposition~\ref{prop:filter}. Proposition~\ref{prop:nocycle} excludes every such list if $r$ is sufficiently small, uniformly in $N$ and in the first level which is not good. Hence $\Per(g)\cap\cO=\varnothing$ for every $g\in\cV$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ergodic}]
Let $\mu$ be a weak limit of the measures \eqref{eq:empirical} for $T=f$ and the orbit segments of Lemma~\ref{lem:unfold}. By Lemma~\ref{lem:segments}, $\mu$ is $f$-invariant and $\mu(\cK)\ge3/14$. We use the ergodic decomposition of $\mu$ \cite[Theorem~5.1.3]{VO}. Almost every ergodic component gives full measure to the closed set $\supp\mu$, and the mean value of the measures of $\cK$ over the components is $\mu(\cK)$. So there is an ergodic component $\nu$ with
\[
 \nu(\supp\mu)=1\qquad\text{and}\qquad\nu(\cK)\ge\frac3{14} .
\]
In particular $\supp\nu\subset\supp\mu$, and $\nu(\cO)\ge3/14$ since $\cK\subset\cO$. Proposition~\ref{prop:exponents} gives the Lyapunov exponents of $\nu$.

Since $\nu$ is ergodic and $\nu(\cO)>0$, for $\nu$-almost every $x$ there is an integer $j\ge0$ with $f^j(x)\in\cO$. Fix such $x$ and $j$. Suppose that $g_i\to f$ in $\Diff^2(M)$ and $p_i\to x$ with $p_i\in\Per(g_i)$. Then $g_i^j(p_i)\to f^j(x)$. Since $\cO$ is open, for large $i$ the point $g_i^j(p_i)$ is a periodic point of $g_i$ in $\cO$, and $g_i\in\cV$. This contradicts Theorem~\ref{thm:main}.
\end{proof}

\section*{Acknowledgments and AI disclosure}

On December~24, 2026, Keith Burns suggested that the author use AI to
study the $C^2$ closing problem. In exchanges with the author that day,
ChatGPT Astra~6.3 first produced a counterexample in dimension~$215$
and then reduced the dimension to~$28$. The first proof in
dimension~$28$ required a computer calculation.

In subsequent exchanges, ChatGPT Astra~6.3 produced the paper-and-pencil
proof presented here and generated the Lean formalization. The author
also used ChatGPT Astra~6.3 and Anthropic's Claude to search the
literature, prepare the figures, and revise the exposition.

\begin{samepage}
The author thanks Keith Burns for his suggestion and Amie Wilkinson for
encouraging him to circulate this paper. On December~29, 2026, Amie Wilkinson
also shared with the author an AI-generated manuscript presenting a
proposed proof of a four-dimensional counterexample to the $C^2$ closing
lemma using three saddles.\par
\end{samepage}

\section*{Lean formalization}

Theorem~\ref{thm:main} and Corollary~\ref{cor:ergodic}, including the
multiplicities of the Lyapunov exponents, have been formalized in
Lean~4.37.1. For the source files and build instructions, see
\par\nobreak\noindent\url{https://github.com/dongchen-research/c2-closing-lemma/releases/tag/v1.0.0}.

\end{document}